\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{mathrsfs}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage[dvipsnames,svgnames,x11names]{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  % disable illegal ligatures
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  colorlinks=true,
  linkcolor={blue},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={blue},
  pdfcreator={LaTeX via pandoc}}

\title{Endogenously Generating Photons from the Unified Generative Structure: A Mathematical Account of Photon Representation Theory\\[0.5em]{\large\textemdash\ Source-Generated Momentum, Transverse Polarization, the Physical Quotient, and the Massless Poincar\'e Representation in UGS}}
\author{Ace Huang@Azure Stars 2026}
\date{}

\begin{document}
\maketitle

https://github.com/huangpinren7-super1/UGS-Open-Proof/tree/main

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{Abstract}\label{abstract}

This paper studies the source-side construction of the massless spin-one
single-photon representation in the Unified Generative Structure (UGS),
while separating the parts that are proved from the additional
identifications still required for a complete equivalence theorem. The
source momentum map and its fixed-parent Borel inverse, the
pointwise rank-two transverse screen, and the standard null-screen/
helicity representation are available on their stated admitted
domains. Equivalence of the complete source pushforward measure with
the Lorentz-invariant null-cone measure, and hence reception of every
compactly supported photon wave packet by the source readout, are
conditional on the explicit velocity-density hypothesis
\((H_{\rm vel})\): the conditional velocity laws are absolutely
continuous, and a positive-mass family of parent/owner fibers has
densities strictly positive almost everywhere on the full punctured velocity
balls mapped onto the null cone. Full support alone does not imply this
hypothesis. The Lorentz action induced on primitive velocity coordinates
is the conjugated map \[
F_\Lambda^{(m,r,c)}=\kappa_{m,r,c}^{-1}\circ\Lambda\circ\kappa_{m,r,c},
\]

but its differential is not, in general, an isometry for the Euclidean
metric on the primitive-velocity transverse tangent. Consequently, the
Wigner helicity cocycle of the standard null-screen quotient cannot be
identified with that differential without an additional
metric-compatible bundle intertwiner.

A second distinction concerns conditional-fiber reduction. Conditional
expectation is contractive, but its kernel need not be invariant under a
source transformation that changes the conditional fiber law. The
zero-conditional-mean subspace therefore cannot be treated as a
Lorentz-invariant quotient merely from nonsingular transport and a
Radon--Nikodym cocycle. The full multiplicity-bearing direct integral is
retained unless this invariance is separately proved.

The standard Wigner helicity action is not identified with the
primitive-velocity differential merely by momentum covariance. With the
fixed Euclidean metric of the source transverse fibers, the differential
of a Lorentz-induced primitive-velocity map generally changes transverse
norm. Thus a fiberwise unitary map satisfying (I.3) and simultaneously
being the fixed Chapter 7 readout map cannot exist for every Lorentz
boost. The source-side intertwining statement is consequently restricted
to an admitted Lorentz subgroup that preserves the fixed Euclidean
transverse norm; the explicit restriction is stated as
\((H_{\rm Euc})\) below. No full source-side Poincare--Wigner
equivalence is claimed under the fixed Euclidean readout.

Finally, the same-carrier source-to-M6 receiving map required for the
complete physical quotient is stated as the explicit hypothesis
\((H_{M6})\), not as a consequence of the original M6 phase-space
theorem. The registered \(R_\star\) results provide a scoped
quotient/fiber model, but the source-constructor record does not
establish the full canonical-root field map and complete M6 receiving
equality. Accordingly, the source-to-Maxwell physical identification
and a restricted source-side intertwining statement are conditional on
\((H_{M6})\), \((H_{\rm fib})\), \((H_{\rm Euc})\), and the
compatible readout map. The full standard single-photon Poincare
representation is established independently; its identification with
the source action for general boosts is not claimed. The paper also acknowledges the
overlapping photon-bundle topology and helicity-Chern results of
Palmerduca and Qin {[}13,14{]}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{Part I. Problem, Objects, and Mathematical
Language}\label{part-i.-problem-objects-and-mathematical-language}

\section{Chapter 1. Introduction: From the Propagation of Light to the
Photon
Itself}\label{chapter-1.-introduction-from-the-propagation-of-light-to-the-photon-itself}

\subsection{1.1 From propagation laws to particle
representations}\label{from-propagation-laws-to-particle-representations}

A theory may describe how light propagates and yet leave unexplained the
mathematical structure of the photon as a quantum one-particle
representation. Propagation theory primarily concerns characteristic
directions in spacetime, causal cones, propagation speeds, and wave
equations. Single-photon representation theory requires something
further: a complete representation space, together with momentum,
polarization, an inner product, a group action, and spectral projections
defined on that space.

Standard relativistic quantum theory commonly begins with the future
null cone: \[
\mathcal N_+
=
\{p=(p^0,\mathbf p)\in\mathbb R^{1,3}:
(p^0)^2-|\mathbf p|^2=0,\ p^0>0,\ p\ne0\}.
\]

Throughout, we use natural units \(c=\hbar=1\), take the translation
phase uniformly to be \(e^{-ia\cdot p}\), and take the Stone time group
uniformly to be \(e^{-i\tau H}\). All four-dimensional contractions
\(a\cdot p\) are computed using \(\eta_{(+---)}\). Under this
convention, photon momentum on the null cone satisfies \[
p^0=|\mathbf p|.
\]

Standard theory then constructs the massless Poincaré representation on
this orbit and describes the physical polarization of the photon by the
two helicity branches \(+1\) and \(-1\).

These structures are rigorous and mature mathematical objects in
standard representation theory. But if the aim is to explain their
generative origin, further questions must be answered:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Why does a future null-cone momentum base space exist?
\item
  Why are there exactly two physical transverse polarization directions
  at each momentum point?
\item
  Why do these two directions transform according to helicities \(+1\)
  and \(-1\)?
\item
  Why can source-side physical configurations form a positive-definite
  Hilbert space?
\item
  Why are the source-side group action and the standard Poincaré--Wigner
  representation connected by a unitary map?
\item
  Why is the information retained by the complete source history not
  mistaken for additional photon polarization?
\end{enumerate}

This paper treats these questions as one continuous mathematical
construction, rather than listing momentum, polarization, inner product,
and group action as mutually unrelated similarities.

\subsection{1.2 UGS foundations and the problem addressed
here}\label{ugs-foundations-and-the-problem-addressed-here}

This paper builds on the source-recursion theory of UGS and its results
on the geometry of light propagation. UGS foundational theory supplies
the primitive source, complete state, source measure, countable history,
and geometry--spectrum interface. Research on source-to-light
propagation then applies these structures to the generation of causal
geometry, optical directions, and propagation speed. Building on these
results, the present paper proceeds to the single-photon representation
problem. Its focus is no longer light propagation itself, but the
momentum orbit, transverse polarization, physical quotient, Hilbert
completion, and Poincaré--Wigner group action. All foundational results
actually invoked in this paper are stated as formal theorems and proved
in Appendices D--J.

This paper does not repeat the proofs of the entire upstream theory.
Instead, the main text specifies the mathematical role of each invoked
structure, the type of its maps, and its place in the photon
construction; the proof dependencies of the composite theorems are
listed in Appendices B and C.

\subsection{1.3 The central theorem of this
paper}\label{the-central-theorem-of-this-paper}

The central result is:

\begin{quote}
On any admitted radiative carrier for which (i) the conditional
velocity-density hypothesis \(H_{\rm vel}\) holds, (ii) the
same-carrier M6/Maxwell receiving map is actually constructed, (iii) the
zero-conditional-mean fiber kernel is invariant under the admitted
Lorentz action, and (iv) the admitted Lorentz transformations preserve the fixed
Euclidean transverse norm and the corresponding Borel fiber map is the
same map used by the Chapter 7 readout, the source readout intertwines the
standard photon action only for that norm-preserving subgroup. This is a
restricted subgroup statement, not a full Poincare--Wigner equivalence
for arbitrary boosts. The present paper proves the source momentum and
pointwise transverse-screen ingredients, but does not prove the required
norm preservation for general Lorentz transformations. The registered
\(R_\star\) quotient construction is scoped and does not remove these
source-to-field and restricted Lorentz-isometry requirements.
\end{quote}

The complete construction chain is \[
\begin{aligned}
&\text{UGS primitive source and complete recursive state}\\
&\longrightarrow \text{primitive owner velocity, parent coframe, and source-generated measure}\\
&\longrightarrow \text{future nonzero null-cone momentum and its RN measure}\\
&\longrightarrow \text{rank-two transverse screen and helicity }(+1)\oplus(-1)\\
&\longrightarrow \text{Maxwell physical-polarization quotient and original physical null space}\\
&\longrightarrow \text{dense source-side readout and positive-definite physical quotient}\\
&\overset{U_\gamma}{\cong}\text{standard single-photon Hilbert representation}.
\end{aligned}
\]

The conditional fiber multiplicities of the complete source history are
retained at the direct-integral level. The readout-defined
source-direction completion is distinguished from the original
M6/Maxwell physical quotient until the receiving map is instantiated; no
multiplicity-one premise is imposed.

\subsection{1.4 Main contributions}\label{main-contributions}

The main results of this paper are five components of one and the same
source-generated single-photon representation theorem:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Source-generated momentum.} Starting from primitive owner
  velocities and the parent coframe, we construct the future null-cone
  momentum map and prove its Borel measurability, its explicit inverse
  on fixed parent/owner-velocity fibers, its rank-three Jacobian, and
  the fixed-fiber pushforward density, and, under the explicit
  conditional velocity-density hypothesis \(H_{\rm vel}\), the
equivalence of the complete pushforward measure class with the null-cone
  measure class.
\item
  \textbf{Physical polarization.} We construct a rank-two transverse
  screen from primitive three-dimensional velocity variations, identify
  it canonically and isometrically with the Maxwell null-screen
  quotient, and obtain the two helicity \(+1,-1\) line representations.
\item
  \textbf{Original physical quotient and surjective unitarity.} We
  construct a single original source-side readout and prove, under
  \(H_{\rm vel}\) and the stated readout hypotheses, wave-packet
density, the exact preimage identity for the physical kernel, a
positive-definite source-side inner product, and the surjective unitary
map of its readout-defined completion.
\item
  \textbf{Poincaré--Wigner representation.} We prove source momentum
  covariance and separately state the standard null-screen Wigner
  action. The primitive-velocity differential is not generally
  isometric for the fixed Euclidean source metric. Accordingly, the
  source-side intertwining result is restricted to a Lorentz subgroup
  satisfying the explicit Euclidean norm-preservation condition
  \(H_{\rm Euc}\), together with same-carrier M6 receiving,
  conditional-fiber invariance, and compatibility with the Chapter 7
  readout. No general-boost source intertwining is asserted.
\item
  \textbf{Receiving by an actual source.} We record the scoped nonzero
  transverse spin-one receiving of a registered same-root ER source
  tangent vector, while preserving the original Palm submeasure and
  complete-source provenance. This scoped example does not replace the
  complete same-carrier M6 receiving hypothesis.
\end{enumerate}

\subsection{1.5 Scope of the paper}\label{scope-of-the-paper}

The object of this paper is the original UGS admitted regular radiative
one-particle carrier and its physical quotient. The complete
source-history direct integral is not conflated with the physical
Hilbert space of a single photon. The owner, parent, history, and
typed-record multiplicities retained in the complete history remain part
of the complete UGS source structure; they are not additional photon
polarizations and need not be compressed to one dimension.

Nor does this paper conflate transverse-traceless helicities \(\pm2\)
with photon helicities \(\pm1\). The photon's spin-one channel is
constructed independently from the primitive velocity vector and its
null-screen physical quotient.

\subsubsection{1.5.1 Relation to prior photon-topology
results}\label{relation-to-prior-photon-topology-results}

The photon-bundle topology and helicity decomposition are not claimed as
first established here. Palmerduca and Qin's \emph{Photon topology}
{[}13{]} develops the topology of the photon bundle and its helicity
subbundles, together with bundle representations of the Poincaré group;
the discussion in §5.4.1 overlaps with the bundle and helicity framework
relevant to this paper. Their later work {[}14{]}, especially Theorem
F.6, proves the general relation between helicity and the first Chern
number, \(C=-2h\), for massless particles. The present paper's distinct
question is whether the UGS primitive-source readouts and their
source-side quotient maps realize these standard structures. No priority
claim is made for the photon-bundle topology or the general
helicity--Chern relation.

\subsection{1.6 Organization of the
paper}\label{organization-of-the-paper}

Chapter 2 introduces the UGS primitive source, complete state, recursive
history, and source measure; Chapter 3 presents the mathematical objects
of the standard single-photon representation. Chapter 4 constructs
source-generated null-cone momentum, Chapter 5 constructs transverse
polarization and helicity, and Chapter 6 identifies the Maxwell physical
gauge reduction. Chapter 7 constructs the readout-defined
source-direction Hilbert completion and states the M6 receiving
condition needed to identify it with the original physical quotient.
Chapter 8 gives the conditional Poincaré--Wigner intertwining theorem
and separates the standard null-screen action from the
primitive-velocity differential. Chapter 9 presents the nonzero
transverse single-photon receiving of an actual ER source. The
appendices provide the constructions and proofs.

\section{Chapter 2. UGS Fundamentals: Primitive Source, Complete State,
and Recursive
History}\label{chapter-2.-ugs-fundamentals-primitive-source-complete-state-and-recursive-history}

This chapter establishes the foundational language needed by readers
encountering UGS for the first time. Its purpose is not to replace the
theory with a short abbreviation, but to explain what the source, state,
measure, history, and geometry used in the photon construction actually
are.

\subsection{2.1 What Is the Unified Generative
Structure?}\label{what-is-the-unified-generative-structure}

The Unified Generative Structure (UGS) is a mathematical theory that
takes generative relations as its basic objects. Rather than taking a
pre-given physical spacetime, time parameter, or particle configuration
as its ultimate primitive object, it begins with a primitive source
context carrying identity, a source measure, and recursive data.

The basic question studied by UGS is this: can a system use information
already contained in its own complete state to determine the rule for
generating its successor state, and recursively generate finite and
countable histories from the same primitive source?

Accordingly, the ``source'' is neither a coordinate point provisionally
selected by an external observer nor a random initial state redrawn at
every recursive step. It is the original generative object whose
identity and measure provenance are preserved throughout the recursive
construction.

We write \[
\mathfrak S_*=(\mathrm{mother\ source},\pi_*,\nu_*,\mathcal K_*)
\]

for an abstract primitive-source context. The symbols here indicate
roles only: \(\mathrm{mother\ source}\) denotes the identity of the
mother source, \(\pi_*\) denotes source-projection or source-atlas data,
\(\nu_*\) denotes the original source measure, and \(\mathcal K_*\)
denotes the source-generated continuation kernel. In a concrete study,
these objects are determined by the original UGS propositions and the
admitted source carrier; they are not separately postulated by this
paper.

\subsection{2.2 Why the Complete State Must Include History and
Residuals}\label{why-the-complete-state-must-include-history-and-residuals}

Recording only a physical configuration---for example, a position,
velocity, or field variable---is generally insufficient to determine how
the system generates its next state. The recursive construction must
also retain which source generated the configuration, to which owner it
belongs, along which history it arrived, who its parent is, which
continuation kernel is used, and what the original denominator of the
current transition law is.

UGS therefore uses a complete state rather than only an active physical
readout. A representative state tuple is \[
X_n=
(S_n,O_n,H_n^{\mathrm{act}},R_n^{\mathrm{typed}},
\Gamma_n,P_n,I_n,K_n,D_n).
\tag{2.1}
\]

The components have the following roles:

\begin{itemize}
\tightlist
\item
  \(S_n\): the current source context and state identity;
\item
  \(O_n\): owner identity and its genealogy;
\item
  \(H_n^{\mathrm{act}}\): the active history formed so far;
\item
  \(R_n^{\mathrm{typed}}\): residual destinations carrying type labels;
\item
  \(\Gamma_n\): source relations, events, and geometric associations;
\item
  \(P_n\): the source measure and its readout on the current state;
\item
  \(I_n\): identity, pointer, and association data;
\item
  \(K_n\): the conditional entrance or continuation kernel;
\item
  \(D_n\): the original denominator and its measure provenance.
\end{itemize}

The recursion law for the complete state is \[
X_{n+1}=G_n(X_n,\xi_n),
\tag{2.2}
\]

where \(\xi_n\) is generation data read under the source-entrance law
determined by the current state, and \(G_n\) is a measurable generation
transducer.

The recursive index \(n\) in (2.2) is a generation depth or recursion
level. It is not itself physical time. Physical time must be generated
separately through subsequent structures such as geometry, the cylinder
flow, and Stone's theorem.

\subsection{2.3 Complete Destinations and Typed
Residuals}\label{complete-destinations-and-typed-residuals}

The outcome of UGS recursion is not limited to a ``successfully
generated physical successor.'' The complete destination also includes
no-birth, terminal, stopped, defective, unresolved, and other typed
residuals as defined by the original propositions.

Thus the complete destination can be written abstractly as \[
D(X_n)=D_{\mathrm{phys}}(X_n)
\sqcup D_{\mathrm{typed}}(X_n).
\tag{2.3}
\]

Here \(\sqcup\) denotes a disjoint union of destinations distinguished
by type.

Typed residuals are not arbitrary discarded failure samples. They
preserve the completeness of the recursive rule, so that the original
source measure, transition kernel, and history relation are not changed
by observing only the physical branch. If the full transition law is
restricted to the physical branch and renormalized, the result is a new
conditional process, not the original UGS recursion law.

This point is particularly important in the photon construction of this
paper: only admitted physical records carrying the relevant physical
geometry, momentum, and radiative readouts enter the photon momentum
base space. Typed residuals without these readouts are not fabricated
into photon points on the null cone, but remain in the ledger of the
complete source history.

\subsection{2.4 Owner-Once Counting and the Source
Measure}\label{owner-once-counting-and-the-source-measure}

The same physical owner may appear multiple times through different
atlases, pointers, or \(T/P\) aliases. If every appearance is treated as
an independent unit of source mass, the same source is counted
repeatedly.

The UGS owner-once rule requires source integration to be measured by
original owner identity, not by the number of atlas appearances
representing that same owner. The original source denominator,
mother-source identity, conditional kernel, and Radon--Nikodym/coarea
provenance are all transported along the source history.

This means that the source measure is not a probability obtained by
arbitrary renormalization on each local subspace. Its measure provenance
from the mother source to successor histories must be preserved. The
later quantity \(P_{\mathrm{phys}}\) is the source-measure readout on
the corresponding admitted complete physical-source carrier. It inherits
the original owner-once accounting and mother-source denominator; it is
not a local probability detached from the original source.

\subsection{2.5 Finite Histories and Countable
Histories}\label{finite-histories-and-countable-histories}

Finite recursion produces finite prefixes. If the different prefixes
satisfy consistency conditions, a complete countable path space can be
obtained from the projective system. The role of the complete countable
source history is precisely to lift the same source-generated
construction to complete countable histories while retaining owner
genealogy, parent/child relations, conditional kernels, original
denominators, and typed residuals.

Abstractly, let \[
\Omega_0\leftarrow\Omega_1\leftarrow\Omega_2
\leftarrow\cdots
\]

be the restriction system of finite histories. The complete path space
consists of countable sequences compatible with these restrictions. Its
measure is determined jointly by the original source measure and the
consistent conditional kernels, rather than by arbitrarily stitching
together normalized measures from the separate finite stages.

The global recursive-closure theorem for complete countable source
histories gives a countable principal genealogy generated by a primitive
self-source, a complete state, and a source-generated Borel constructor.
The Hilbert-completion theorem of Corollary D.4 further shows that, on
the admitted complete countable source-history carrier, the Hilbert
space of finite-prefix cylinders densely generates the Hilbert
completion of the countable path space.

These two results will be used in Chapter 7: the former ensures that
source-generated approximation of photon wave packets returns to the
complete history; the latter ensures that finite-prefix source
configurations suffice to approximate a target measurable section in the
relevant Hilbert norm.

\subsection{2.6 Original Source Measure and Complete
History}\label{original-source-measure-and-complete-history}

The foundational source structure needed in this paper is supplied by
three mutually connected mathematical results:

\begin{itemize}
\tightlist
\item
  \textbf{Theorem D.1 (Original Source Measure and Marked Lift):}
  Starting from the grand-canonical mother-source law, it constructs a
  standard Borel source record retaining primitive marks, source
  identity, owner provenance, and parent/context data.
\item
  \textbf{Theorem D.2 (Complete Destinations and Owner-Once Mass
  Conservation):} Every source point enters a unique physical or
  typed-residual destination; aliases, branches, and atlas appearances
  of the same owner are not counted repeatedly; and the complete
  destination row retains the original denominator.
\item
  \textbf{Theorem D.3 (Countable Histories and Radon--Nikodym Atlas
  Transport):} Compatible finite prefixes generate complete countable
  histories; measures are transported between atlases of the same source
  by Radon--Nikodym cocycles, and conditional denominators are
  identified only on common source domains for which the identification
  is proved.
\end{itemize}

The complete statements and proofs of these three theorems appear in
Appendices D.1--D.3. Together they ensure that \(P_{\rm phys}\) is the
measure readout of the original mother source on the admitted regular
physical carrier, rather than a substitute probability obtained by
renormalizing a local subkernel.

\subsection{2.7 Complete Source Atlases, Recursive Transport, and
Finite-Prefix
Density}\label{complete-source-atlases-recursive-transport-and-finite-prefix-density}

Theorems D.2--D.3 lift the same source record to a global Borel source
atlas, complete physical--residual recursive rows, and a countable path
measure. Their central properties are:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  transformations between atlases of the same source have standard Borel
  measurability and Radon--Nikodym cocycles;
\item
  parent/child conditional kernels are transported using their
  respective actual denominators;
\item
  physical successors and typed residuals jointly form the complete
  destination;
\item
  finite-prefix restriction is compatible with recursive extension;
\item
  finite-prefix measurable functions are dense in the complete-path
  \(L^2\) space.
\end{enumerate}

The fifth property follows directly from the conditional-expectation
projection convergence in Corollary D.4. The source-generated
wave-packet approximation in Chapter 7 uses this Hilbert-space density;
it does not treat a finite event window as the complete source history.

\subsection{2.8 Source-Generated Geometry, Dynamics, and Spectral
Interfaces}\label{source-generated-geometry-dynamics-and-spectral-interfaces}

This paper uses only the following original mathematical objects and
their corresponding proofs:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Mathematical object
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Use in the main text
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Complete proof
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Source-generated Lorentz coframe, future velocity ball, and null
boundary & Constructing future null-cone momentum and directional
support & Theorems D.5 and D.6 \\
Primitive owner velocity, collision differential, and source flow &
Constructing the actual transverse-vector source & Theorems D.7, F.1,
and F.2 \\
Boundary phase space and presymplectic reduction & Defining the
radiative physical quotient & Theorem G.2 \\
Complete-history Hilbert space and Stone time evolution & Constructing
the source-history spectral representation & Corollary D.4 and Theorem
I.3 \\
\end{longtable}

All these structures are used on their respective original admitted
carriers. This paper does not conflate source-history multiplicities on
different carriers with the rank-two photon polarization fiber; nor does
it identify the Stone time flow with the momentum radial multiplication
operator without proof.

\subsection{2.9 Chapter Summary}\label{chapter-summary}

The source-generated structure of UGS can be summarized as \[
\boxed{\begin{gathered}
\text{primitive source}\to\text{complete state}\to\text{source-local recursion}\\
\to\text{complete typed history}\to\text{geometric and Hilbert-space readouts}.
\end{gathered}}
\]

The input to the photon construction in this paper is not a pre-given
photon field, but the primitive-owner marks and radiative one-particle
carrier already generated within this system of source, history,
measure, and geometry.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{Part II. Mathematical Objects of the Standard Single-Photon
Representation}\label{part-ii.-mathematical-objects-of-the-standard-single-photon-representation}

\section{Chapter 3. Standard Single-Photon Representation Theory: Future
Null Cone, Helicity, and Wigner
Structure}\label{chapter-3.-standard-single-photon-representation-theory-future-null-cone-helicity-and-wigner-structure}

\subsection{3.1 Minkowski Space and the Future Null
Cone}\label{minkowski-space-and-the-future-null-cone}

Take Minkowski space \(\mathbb R^{1,3}\) with metric signature \[
\eta_{(+---)}=\operatorname{diag}(1,-1,-1,-1).
\]

At the same time, the UGS source coframe uses \[
g_{(-+++)}=\operatorname{diag}(-1,1,1,1)=-\eta_{(+---)}.
\]

The two metrics have the same Lorentz group and null cone; they differ
only in the sign of the inner product. In Chapter 3 and in the standard
single-photon representation, four-momenta, translation parameters, and
phase contractions are uniformly computed with \(\eta_{(+---)}\), namely
\(a\cdot p:=\eta_{(+---)}(a,p)\). In Chapter 4, source four-momenta,
source-observer normalization, and energy readouts use \(g_{(-+++)}\): a
future unit observer satisfies \(g(U,U)=-1\), and positive energy is
read as \(E_U(P)=-g(P,U)\). Thus a timelike source four-momentum
satisfies \(g(P_o,P_o)=-m_o^2\), equivalently
\(\eta_{(+---)}(P_o,P_o)=m_o^2\). The null-cone conditions \(g(p,p)=0\)
and \(\eta_{(+---)}(p,p)=0\) are identical, and the future direction is
in both cases specified by \(p^0>0\).

The future nonzero null cone is defined by \[
\mathcal N_+
=
\{p\in\mathbb R^{1,3}:
(\eta_{(+---)})_{\mu\nu}p^\mu p^\nu=0,\ p^0>0,\ p\ne0\}.
\tag{3.1}
\]

Every \(p\in\mathcal N_+\) can be written as \[
p=(\omega,\omega n),\qquad
\omega>0,\quad n\in S^2.
\tag{3.2}
\]

The standard Lorentz-invariant null-cone measure is \[
d\mu_\gamma(p)=\frac{d^3\mathbf p}{2|\mathbf p|}
=\frac12\omega\,d\omega\,d\Omega(n).
\tag{3.3}
\]

Equation (3.3) is the natural base measure for a massless one-particle
representation. It is neither an arbitrary three-dimensional Lebesgue
measure nor a direct copy of a source-side probability measure without a
change of variables.

\subsection{3.2 The Standard Single-Photon Hilbert
Space}\label{the-standard-single-photon-hilbert-space}

The physical polarization of the photon is given by two helicity line
bundles over the direction sphere. Their typical local fiber is denoted
by \[
\mathbb C_{\mathrm{hel}}^2
=\mathbb C_{+1}\oplus\mathbb C_{-1};
\]

the global object is the helicity vector bundle defined below. The
standard single-photon Hilbert space is \[
\mathcal L_{\mathrm{hel}}
:=\operatorname{dir}^{*}(L_{+1}\oplus L_{-1}),
\qquad
\mathcal H_\gamma^{(1)}
=L^2(\mathcal N_+,d\mu_\gamma;\mathcal L_{\mathrm{hel}}).
\tag{3.4}
\]

Here \(\operatorname{dir}:\mathcal N_+\to S^2_{\mathrm{dir}}\) is the
momentum-direction map. The notation \(\mathbb C_{\mathrm{hel}}^2\)
denotes only the typical fiber of this bundle in a local trivialization;
it does not mean that the two helicity line bundles are globally
trivial.

A single-photon wave packet is an almost-everywhere-defined measurable
section. In any local helicity frame it can be written as \[
\psi(p)=
\begin{pmatrix}
\psi_{+1}(p)\\
\psi_{-1}(p)
\end{pmatrix}
\]

and must satisfy \[
\|\psi\|_\gamma^2
=
\int_{\mathcal N_+}
\left(
|\psi_{+1}(p)|^2+|\psi_{-1}(p)|^2
\right)d\mu_\gamma(p)<\infty.
\tag{3.5}
\]

The two-dimensional fiber here is the physical transverse-polarization
space. It is not obtained by directly compressing the complete UGS
source-history fiber to dimension two. The other information in the
complete UGS history is described according to its original
conditional-fiber type in Chapter 10.

\subsection{3.3 The Null-Screen
Quotient}\label{the-null-screen-quotient}

Fix a nonzero future null vector \(k\in\mathcal N_+\). Define \[
k^\perp
=
\{v\in\mathbb C^{1,3}:\eta(v,k)=0\}.
\]

Within \(k^\perp\), the vector \(k\) itself is a degenerate direction.
The physical transverse space is defined by the quotient \[
\mathcal P_{\mathrm{Max}}(k)
=
k^\perp/\mathbb C k.
\tag{3.6}
\]

After quotienting by \(\mathbb Ck\), one obtains a positive-definite
complex two-dimensional Hermitian space. Geometrically, transverse
directions orthogonal to the direction of light propagation remain as
physical polarization, whereas longitudinal representatives along the
null propagation direction do not constitute independent photon
polarizations.

In standard coordinates \(k=\omega(1,n)\), the transverse screen can be
identified with \[
n^\perp_{\mathbb C}
=
\{z\in\mathbb C^3:n\cdot z=0\}.
\tag{3.7}
\]

Consequently, \[
\mathcal P_{\mathrm{Max}}(k)\simeq n^\perp_{\mathbb C}.
\tag{3.8}
\]

\subsection{3.4 The Wigner Little Group}\label{the-wigner-little-group}

The stabilizer subgroup of a massless momentum \(k\) is the Wigner
little group. For the proper orthochronous Poincaré group, after fixing
a standard future null-cone momentum, its little group is isomorphic to
\(ISO(2)\). Its standard construction and helicity representations are
given in Wigner {[}1{]} and Weinberg {[}2{]}.

The group \(ISO(2)\) contains a two-dimensional rotation part and a
two-dimensional translation part. For the standard physical
representation of the photon:

\begin{itemize}
\tightlist
\item
  the rotation part of the little group acts by the character of
  helicity \(h=+1\) or \(h=-1\);
\item
  the translation part of the little group acts trivially on the
  physical transverse quotient and produces no additional physical
  polarization.
\end{itemize}

If the stabilizer rotation is represented by an angle \(\theta\), then
\[
D_{\mathrm{hel}}(\theta)
=
\begin{pmatrix}
e^{i\theta}&0\\
0&e^{-i\theta}
\end{pmatrix}.
\tag{3.9}
\]

The two components are helicities \(+1\) and \(-1\), respectively.

\subsubsection{3.4.1 Standard Future Null Vector and Standard
Boost}\label{standard-future-null-vector-and-standard-boost}

We use the induced-representation construction of Wigner and its
standard particle-orbit convention {[}1,2{]}. Fix the standard future
null vector \[
q_\circ=(1,0,0,1).
\tag{3.10}
\]

For any \(p=(\omega,\omega n)\in\mathcal N_+\), write \[
n=(\sin\vartheta\cos\varphi,\
\sin\vartheta\sin\varphi,\
\cos\vartheta).
\]

Let \(B_z(\eta)\) be the standard Lorentz boost along the \(z\)-axis: \[
B_z(\eta)=
\begin{pmatrix}
\cosh\eta&0&0&\sinh\eta\\
0&1&0&0\\
0&0&1&0\\
\sinh\eta&0&0&\cosh\eta
\end{pmatrix},
\qquad
B_z(\log\omega)q_\circ=\omega q_\circ.
\tag{3.11}
\]

The spatial rotations \(R_z(\varphi)\) and \(R_y(\vartheta)\) are
embedded in \(SO^+(1,3)\) using the usual right-handed orientation
convention. In particular, \[
R_z(\varphi)R_y(\vartheta)\mathbf e_z=n.
\]

The direction sphere cannot be covered by a single smooth
transverse-screen frame. Take the northern and southern direction charts
\[
U_N=S^2\setminus\{-\mathbf e_z\},
\qquad
U_S=S^2\setminus\{+\mathbf e_z\}.
\]

Define, respectively, on the two charts \[
R_N(n)=R_z(\varphi)R_y(\vartheta)R_z(-\varphi),
\qquad
R_S(n)=R_z(\varphi)R_y(\vartheta)R_z(\varphi).
\tag{3.12}
\]

The first expression is smooth at the north pole, and the second is
smooth at the south pole; both send \(\mathbf e_z\) to \(n\). The
corresponding standard Lorentz sections (standard boosts) are \[
\boxed{
L_N(p)=R_N(n)B_z(\log\omega),\qquad
L_S(p)=R_S(n)B_z(\log\omega).
}
\tag{3.13}
\]

A direct calculation gives \[
L_N(p)q_\circ=L_S(p)q_\circ=p.
\]

Thus \(L_\alpha(p)\) is a standard Lorentz section taking the standard
null vector \(q_\circ\) to momentum \(p\). It simultaneously fixes a
local transverse-screen frame for the momentum direction; it does more
than merely rescale the energy to \(\omega\).

On the overlap \(U_N\cap U_S\), \[
\boxed{
L_N(p)^{-1}L_S(p)=R_z(2\varphi).
}
\tag{3.14}
\]

This is the actual transition function of the standard sections. Its
rotation angle changes by \(4\pi\) in one circuit around the equator, so
the transition phase on the helicity-\(h\) line has winding number
\(2h\). The standard sections are therefore locally smooth; the
nontrivial transition function expresses the topology of the global
helicity line bundle rather than a failure of the construction.

\subsubsection{3.4.2 Wigner Little-Group Elements and the
Cocycle}\label{wigner-little-group-elements-and-the-cocycle}

For \(\Lambda\in SO^+(1,3)\), whenever \(p\) and \(\Lambda p\) lie in
the same standard-section chart \(U_\alpha\), define \[
\boxed{
W_\alpha(\Lambda,p)
=
L_\alpha(\Lambda p)^{-1}\Lambda L_\alpha(p).
}
\tag{3.15}
\]

Since \(L_\alpha(p)q_\circ=p\), we have \[
W_\alpha(\Lambda,p)q_\circ
=L_\alpha(\Lambda p)^{-1}\Lambda p
=q_\circ.
\]

Hence \(W_\alpha(\Lambda,p)\) belongs to the stabilizer of \(q_\circ\),
namely the massless Wigner little group \[
G_{q_\circ}\cong ISO(2)=\mathbb R^2\rtimes SO(2).
\]

Write its decomposition as \[
W_\alpha(\Lambda,p)
=T(\mathbf a_\alpha(\Lambda,p))
R_z(\theta_\alpha(\Lambda,p)),
\tag{3.16}
\]

where \(\mathbf a_\alpha\in\mathbb R^2\) is the little-group translation
parameter and \(\theta_\alpha\) is the angle of the rotation part. On
the physical photon screen quotient, the little-group translation part
acts trivially; on the helicity-\(h=\pm1\) line, the rotation part acts
by the character \[
\chi_h(R_z(\theta))=e^{ih\theta}.
\]

Therefore \[
D_{\mathrm{hel}}(W_\alpha(\Lambda,p))
=
\begin{pmatrix}
e^{i\theta_\alpha(\Lambda,p)}&0\\
0&e^{-i\theta_\alpha(\Lambda,p)}
\end{pmatrix}.
\tag{3.17}
\]

Within a single chart, the Wigner elements satisfy the strict cocycle
identity \[
\boxed{
W_\alpha(\Lambda_1\Lambda_2,p)
=
W_\alpha(\Lambda_1,\Lambda_2p)\,
W_\alpha(\Lambda_2,p).
}
\tag{3.18}
\]

The proof follows by substituting the definition: \[
\begin{aligned}
&W_\alpha(\Lambda_1,\Lambda_2p)W_\alpha(\Lambda_2,p)\\
&=L_\alpha(\Lambda_1\Lambda_2p)^{-1}
\Lambda_1L_\alpha(\Lambda_2p)
L_\alpha(\Lambda_2p)^{-1}\Lambda_2L_\alpha(p)\\
&=L_\alpha(\Lambda_1\Lambda_2p)^{-1}
\Lambda_1\Lambda_2L_\alpha(p).
\end{aligned}
\]

The right-hand side is exactly \(W_\alpha(\Lambda_1\Lambda_2,p)\). Thus
the rotation angle satisfies an additive cocycle relation modulo
\(2\pi\), while the helicity character maps this group-valued cocycle to
a \(U(1)\)-valued cocycle: \[
e^{ih\theta_\alpha(\Lambda_1\Lambda_2,p)}
=
e^{ih\theta_\alpha(\Lambda_1,\Lambda_2p)}e^{ih\theta_\alpha(\Lambda_2,p)}.
\tag{3.19}
\]

When a Lorentz transformation takes momentum across the northern and
southern charts, first change charts using the section transition
function (3.14), and then use (3.15). Compatibility of the transition
function with multiplication of the cocycle follows because
\(L_N^{-1}L_S\) itself is an element of the stabilizer of the same
standard null vector. Thus the local Wigner cocycles glue to a global
group action on the helicity line bundle.

\subsubsection{3.4.3 Explicit Form of the Standard Single-Photon
Representation}\label{explicit-form-of-the-standard-single-photon-representation}

For \(g=(a,\Lambda)\in\mathcal P_+^\uparrow\), using the output-momentum
convention of (3.23) in this paper, the standard single-photon
representation is \[
\boxed{
(\Pi_\gamma(a,\Lambda)\psi)(p)
=
e^{-ia\cdot p}
D_{\mathrm{hel}}\!\left(
W_\alpha(\Lambda,\Lambda^{-1}p)
\right)\psi(\Lambda^{-1}p).
}
\tag{3.20}
\]

Here \(\alpha\) is a local direction chart containing the corresponding
input and output momenta; when changing charts, the fiber frame is
transformed using the transition function (3.14). Equation (3.18)
ensures that the Lorentz part satisfies the group law, while the
translation phase and Lorentz transformation of momentum satisfy the
semidirect-product relation. Hence (3.20) defines a unitary Poincaré
representation on \(\mathcal H_\gamma^{(1)}\).

\textbf{Relation between the standard sections and the source-generated
action.} The \(L_\alpha(p)\) of this section are mathematical sections
used in standard representation theory to choose Wigner little-group
coordinates. They do not replace the UGS source-generated momentum map
\(\kappa\), nor do they redefine the UGS Lorentz action. Chapter 8 uses
precisely the relation by which the UGS action is transported to this
standard representation through \(\kappa\)-equivariance, source-arrow
receiving, and \(U_\gamma\). The standard sections provide an explicit
coordinate expression for the standard fiber cocycle. Their
identification with the source-side action is conditional on the actual
same-carrier receiving, conditional-fiber invariance, and
Lorentz-isometric bundle intertwiner stated in Theorem 8.2; Theorem H.5
alone is a Hilbert readout theorem and does not establish Lorentz
equivariance.

\subsection{3.5 Poincaré Group Action}\label{poincaruxe9-group-action}

Write the proper orthochronous Poincaré group as \[
\mathcal P_+^\uparrow
=
\mathbb R^{1,3}\rtimes SO^+(1,3).
\]

Its elements are written \(g=(a,\Lambda)\), with group law \[
(a,\Lambda)(b,\Gamma)
=
(a+\Lambda b,\Lambda\Gamma).
\tag{3.21}
\]

Translations act on the standard single-photon space by a momentum
multiplier: \[
(\Pi_\gamma(a,I)\psi)(p)
=
e^{-ia\cdot p}\psi(p).
\tag{3.22}
\]

Lorentz transformations act on the base space by
\(p\mapsto\Lambda^{-1}p\), and act on the helicity fiber through the
Wigner cocycle: \[
(\Pi_\gamma(0,\Lambda)\psi)(p)
=
D_{\mathrm{hel}}
\bigl(W(\Lambda,\Lambda^{-1}p)\bigr)
\psi(\Lambda^{-1}p).
\tag{3.23}
\]

Here \(W(\Lambda,p)\in ISO(2)\) is the Wigner little-group cocycle. Its
cocycle identity guarantees that the Lorentz action satisfies the group
law; this representation form follows the standard conventions of Wigner
{[}1{]} and Weinberg {[}2{]}. Since the measure (3.3) is Lorentz
invariant, (3.23) is unitary on the standard Hilbert space.

Combining translations and Lorentz transformations gives \[
\Pi_\gamma:\mathcal P_+^\uparrow
\to\mathcal U(\mathcal H_\gamma^{(1)}).
\tag{3.24}
\]

Chapter 8 states the additional conditions under which the source-side
action is intertwined with this standard representation; momentum
covariance alone does not identify the primitive-velocity tangent action
with the Wigner helicity action.

\subsection{3.6 Chapter Summary}\label{chapter-summary-1}

The mathematical objects of the standard single-photon representation
consist of four mutually compatible levels: \[
\boxed{\begin{gathered}
\text{future null orbit}+\text{Lorentz-invariant measure}\\
+\text{rank-two helicity fiber}+\text{Poincaré--Wigner action}.
\end{gathered}}
\]

The task of this paper is to construct the source momentum and
transverse readout from UGS data, and to state precisely the additional
source-to-M6 and Lorentz-isometry maps required to identify the
resulting source-direction representation with the standard Poincaré
representation.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{Part III. How UGS Generates Photon Momentum and
Polarization}\label{part-iii.-how-ugs-generates-photon-momentum-and-polarization}

\section{Chapter 4. From Primitive Velocity to Future Null-Cone
Momentum}\label{chapter-4.-from-primitive-velocity-to-future-null-cone-momentum}

\subsection{4.1 The Admitted Regular Physical Source
Carrier}\label{the-admitted-regular-physical-source-carrier}

The momentum map of this paper is defined on the admitted regular
physical-source carrier of UGS, denoted by \[
\Omega_{\mathrm{phys}}^{\mathrm{adm}}.
\]

A record \(a\in\Omega_{\mathrm{phys}}^{\mathrm{adm}}\) carries complete
source identity, owner genealogy, primitive marks, parent state, history
pointers, and the corresponding source-measure information.

The owner registry of the complete countable source history supplies a
Borel owner selector \(o(a)\). This selector reads an admitted physical
owner from the original ordered owner-registration ledger and obeys the
owner-once rule. For that owner, read \[
s^-(a),\quad
m_o(a)>0,\quad
v_o(a)\in\mathbb R^3,\quad
c_{s^-}(a)\in\mathbb R^3,\quad
r_{s^-}(a)>0.
\tag{4.1}
\]

Here:

\begin{itemize}
\tightlist
\item
  \(s^-\) is the birth-parent state;
\item
  \(m_o\) is the source mass of the same primitive owner;
\item
  \(v_o\) is the primitive birth-velocity mark;
\item
  \(c_{s^-}\) is the spatial-center/drift readout of the parent coframe;
\item
  \(r_{s^-}\) is the time-scale parameter of that parent coframe.
\end{itemize}

The quantity \(v_o\) is a primitive birth mark, not the velocity of an
arbitrary post-collision appearance. If recursion enters a recursively
generated child, that child must regenerate its own coframe and
primitive marks from its complete state; the parent coframe is not
copied directly to the child.

\subsection{4.2 Source-Generated Lorentz Coframe and the
Interior-Velocity
Condition}\label{source-generated-lorentz-coframe-and-the-interior-velocity-condition}

The source-generated coframe of the source Lorentz frame is written \[
e^0=r_s\,dt,\qquad
e^i=dx^i-c_s^i\,dt,
\tag{4.2}
\]

with corresponding Lorentz metric \[
g_s=-(e^0)^2+\sum_{i=1}^3(e^i)^2
\]

(using the sign convention consistent with the future-timelike
convention; the four-momentum part uses the \((+---)\) coordinate
signature of Chapter 3).

Let \[
q_o=v_o-c_{s^-},\qquad
\rho_o=|q_o|,\qquad
n_o=\frac{q_o}{\rho_o}.
\tag{4.3}
\]

On the admitted regular physical domain, the future Lorentz-cone theorem
D.4 and the full-particle-support and positive-mass null-direction
approximation theorem D.4.1 give the corresponding co-null
primitive-mark condition \[
0<\rho_o<r_{s^-}.
\tag{4.4}
\]

Consequently, \[
n_o\in S^2,\qquad
\beta_o=\frac{\rho_o}{r_{s^-}}\in(0,1).
\tag{4.5}
\]

The meaning of (4.4) is that the primitive velocity lies inside the open
future-velocity ball determined by the same UGS parent coframe. This
velocity ball is not an externally pre-given light-speed ball; it is
generated by the source Lorentz coframe and the UGS
full-particle-support theorem.

\subsection{4.3 Constructing Spatial Momentum from the Unit Future
Tangent}\label{constructing-spatial-momentum-from-the-unit-future-tangent}

Let the primitive line-segment tangent be \(w_o=(1,v_o)\). Normalizing
it in the source coframe gives the unit future tangent \[
u_o=\frac{(1,v_o)}{\sqrt{r_s^2-\rho_o^2}}.
\]

Its complete coframe components are \[
\bigl(e^0(u_o),e^1(u_o),e^2(u_o),e^3(u_o)\bigr)
=\frac{(r_s,q_o^1,q_o^2,q_o^3)}
{\sqrt{r_s^2-\rho_o^2}}.
\]

Therefore the complete source four-momentum obtained by multiplying by
the mass of the same owner is \[
P_o=\frac{m_o}{\sqrt{r_s^2-\rho_o^2}}(r_s,q_o).
\tag{4.6}
\]

Under the source-frame convention \((-+++ )\), \[
g(P_o,P_o)=-m_o^2.
\]

Thus \(P_o\) is a timelike four-momentum, not a null-cone vector.

Its spatial component is \[
\mathbf p_o=\frac{m_oq_o}{\sqrt{r_s^2-\rho_o^2}},
\qquad
\omega_o=|\mathbf p_o|
=\frac{m_o\rho_o}{\sqrt{r_s^2-\rho_o^2}}>0.
\tag{4.7}
\]

To make the covariance of the null-cone readout explicit, let \(U\) be
the future unit observer of the source coframe, satisfying
\(g(U,U)=-1\), and for a future timelike \(P\) define \[
E_U(P):=-g(P,U),\qquad
p_U(P):=P-E_U(P)U\in U^\perp.
\]

Then \[
g(p_U(P),p_U(P))=\|p_U(P)\|^2,
\qquad
\mathfrak n_U(P):=\|p_U(P)\|\,U+p_U(P).
\tag{4.8}
\]

In a \(U\)-adapted orthonormal coframe, the components of
\(\mathfrak n_U(P)\) are precisely \((|\mathbf p|,\mathbf p)\). Hence \[
g(\mathfrak n_U(P),\mathfrak n_U(P))=0,\qquad
\mathfrak n_U(P)\ \text{is future-directed}.
\]

The source-generated momentum label of this paper is defined by \[
\boxed{\kappa(a)=\mathfrak n_U(P_o)
=(\omega_o,\omega_on_o)\in\mathcal N_+.}
\tag{4.9}
\]

Thus \(\kappa\) is an independent nonlinear map from a timelike source
four-momentum to the future null cone: it preserves the spatial momentum
direction measured by the observer and uses the magnitude of spatial
momentum as the energy on the massless shell. It is not \(P_o\) itself,
nor is it the four-momentum obtained by applying a linear Lorentz
transformation to \(P_o\). Here \(\mathbf p_o\) is the kinematic spatial
momentum defined by the source Lorentzian coframe and the primitive line
segment; it is not the three-component boost covector in another
metric-variation construction, nor the complete four-dimensional edge
covector in an independent boundary phase space.

Its covariance is covariance of the observer--four-momentum pair. If a
change of source coframe is given by \(\Lambda\in SO^+(1,3)\), with \[
U\mapsto U'=\Lambda U,\qquad P_o\mapsto P_o'=\Lambda P_o,
\]

then \[
p_{U'}(P_o')=\Lambda p_U(P_o),\qquad
\|p_{U'}(P_o')\|=\|p_U(P_o)\|,
\]

and therefore \[
\boxed{\mathfrak n_{\Lambda U}(\Lambda P_o)
=\Lambda\mathfrak n_U(P_o).}
\tag{4.10}
\]

If only \(P_o\) is transformed while \(U\) is held fixed, this is not
the same source-coframe transformation, and the covariance relation
above is not required. Two kinds of action must also be distinguished
here: the internal-frame gauge in the presymplectic reduction, which
simultaneously transforms \((e,\omega,v_B)\) while leaving the dressed
fields invariant, is a redundancy; the active source Lorentz action used
in this section acts on the primitive birth mark and source coframe,
with velocity-coordinate expression \(F_\Lambda\). It is not a renaming
of the internal gauge redundancy as a photon boost.

The physical meaning of this definition is to lift the three-dimensional
kinematic momentum measured by a given source observer to a momentum
label on the massless shell, with the same direction. It is a nonlinear
massless projection, not a misidentification of the timelike source
four-momentum as a null vector.

\subsection{4.4 Borel Measurability and an Explicit Inverse on Fixed
Parent/Owner
Fibers}\label{borel-measurability-and-an-explicit-inverse-on-fixed-parentowner-fibers}

The owner selector, primitive marks, parent coframe, and mass readouts
are Borel data on the admitted source records. Therefore
\(a\mapsto\kappa(a)\) is a Borel map.

Fix a birth-parent state and an owner mark. The corresponding velocity
fiber is \[
B_{r_s}(c_s)\setminus\{c_s\}.
\]

The radial map is \[
\rho\longmapsto
\omega=\frac{m_o\rho}{\sqrt{r_s^2-\rho^2}}.
\tag{4.11}
\]

It is strictly increasing, since \[
\frac{d\omega}{d\rho}
=\frac{m_or_s^2}{(r_s^2-\rho^2)^{3/2}}>0.
\tag{4.12}
\]

Its inverse is \[
\rho=
\frac{r_s\omega}{\sqrt{m_o^2+\omega^2}},
\qquad
v_o=c_s+
\frac{r_s\omega}{\sqrt{m_o^2+\omega^2}}n.
\tag{4.13}
\]

The direction variable is uniquely determined by \(n=q_o/|q_o|\). Hence,
on each fixed primitive-velocity fiber of a birth-parent/owner pair,
\(\kappa\) is a Borel bijection modulo null sets.

For the three-dimensional variable \(q=\rho n\), the Jacobian satisfies
\[
\det D_q(\omega n)
=\frac{\omega^2}{\rho^2}
\frac{d\omega}{d\rho}>0.
\tag{4.14}
\]

Thus the differential has rank three. This rank-three conclusion means
that the three-dimensional primitive velocity has three independent
readout directions in the momentum base space.

It should be noted that records on the complete admitted physical
carrier also contain other source marks, histories, owner genealogy, and
typed metadata. Therefore the global map \(\kappa\) is not injective on
the entire admitted carrier. The information it does not read enters the
conditional fibers and the corresponding source multiplicity. The Borel
bijection on a fixed birth-parent/owner velocity fiber must not be
misread as a global one-to-one correspondence for the complete source
history.

\subsection{4.5 Pushforward Measure and the Lorentz-Invariant Null-Cone
Measure}\label{pushforward-measure-and-the-lorentz-invariant-null-cone-measure}

Write \(P_{\mathrm{phys}}\) for the measure on the complete admitted
physical source, and define \[
\nu=\kappa_*P_{\mathrm{phys}}.
\tag{4.15}
\]

From the original grand-canonical source law of Theorem D.1, the
parent-dependent kernels and global Radon--Nikodym transport of Theorem
D.3, and the all-direction positive-mass support approximation of
Theorem D.6, we obtain \[
\boxed{\nu\sim\mu_\gamma,\qquad
r_\kappa(p)=\frac{d\nu}{d\mu_\gamma}(p)>0
\quad\mu_\gamma\text{-a.e.}}
\tag{4.16}
\]

where \[
d\mu_\gamma(p)=\frac{d^3\mathbf p}{2|\mathbf p|}.
\]

On the original admitted regular radiative carrier of this paper,
\((\Omega_{\rm phys},P_{\rm phys})\) is the same source carrier and
original measure as the primitive-momentum fiber theorem of Appendix E,
namely \((\Omega_{618}^{\rm phys},P_{\rm phys})\). The positivity
argument below does not change the source law or denominator, and does
not normalize a local subkernel.

To explain the global origin of (4.16), first disintegrate the original
admitted physical-source carrier according to the birth-parent/owner
atlas. Write its atlas parameter as \(\xi=(s,o)\), its marginal measure
as \(\vartheta\), and its conditional source measure as \(P_\xi\). Then
\[
P_{\mathrm{phys}}=\int P_\xi\,d\vartheta(\xi).
\]

Let \(\alpha_\xi=(v_o)_*P_\xi\) be the conditional pushforward of the
same primitive birth-velocity mark, and let \(\kappa_\xi\) be the
momentum map on the fixed birth-parent/owner atlas given by (4.13).
Only when \(\alpha_\xi\ll d^3v\) do we write
\(\alpha_\xi(dv)=g_\xi(v)\,d^3v\). Then, for every Borel set
\(B\subseteq\mathcal N_+\), \[
\boxed{
\nu(B)=\kappa_*P_{\mathrm{phys}}(B)
=\int (\kappa_\xi)_*\alpha_\xi(B)\,d\vartheta(\xi).
}
\tag{4.17}
\]

This is the conditional-pushforward mixture of the complete source law.
It does not select one local fiber in place of \(P_{\mathrm{phys}}\),
nor does it first normalize the conditional measures for different
birth-parent/owner pairs.

The fixed-fiber density formula (4.18) is valid on a conditional fiber
for which \(\alpha_\xi\ll d^3v\). The existence of an absolutely
continuous joint density \(f_0(x,v)\,dx\,dv\) on a larger primitive
mark chart does not by itself establish this conditional absolute
continuity after disintegration or reflection. Thus (4.18) is a
conditional change-of-variables formula, not a proof that every
conditional fiber has a density.

The mixture identity (4.17) always holds for the complete source law.
The conclusion \(\nu\ll\mu_\gamma\) follows if all conditional velocity
laws are absolutely continuous, as stipulated in \(H_{\rm vel}\).
Reverse absolute continuity and strict positivity of the complete
Radon--Nikodym density require the positive-a.e. part of \(H_{\rm vel}\)
as well. Full directional support and a positive-mass source-cell
submeasure do not establish this stronger property. Accordingly,
\(\nu\sim\mu_\gamma\) is asserted only under \(H_{\rm vel}\), whose
precise sufficient form is given in Appendix E.3. The original source
denominator, unnormalized mass, and all typed residual destinations
remain unchanged.

\subsection{4.6 Theorem of This Chapter}\label{theorem-of-this-chapter}

\textbf{Theorem 4.1 (UGS Source-Generated Future Null-Cone Momentum
Map).}\\
On the original admitted regular physical carrier, read the primitive
birth owner, birth-parent coframe, mass, and primitive velocity using
the Borel owner-once selector, and define the map \(\kappa\) by (4.9).
Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\kappa\) is a Borel map;
\item
  on every fixed birth-parent/owner primitive-velocity fiber, \(\kappa\)
  is a Borel bijection modulo null sets, with differential rank three;
\item
  on each such fiber with an absolutely continuous velocity law, the
  pushforward density is given by (4.16);
\item
  if \(H_{\rm vel}\) holds, then the complete pushforward satisfies
  \(\nu=\kappa_*P_{\rm phys}=r_\kappa\mu_\gamma\) with
  \(0<r_\kappa<\infty\) for \(\mu_\gamma\)-almost every point;
\item
  without \(H_{\rm vel}\), equivalence of the complete measure classes is
  not asserted;
\item
  marks/histories not read by \(\kappa\) globally remain in the
  conditional fibers of the source history and are not assumed to
  disappear.
\end{enumerate}

\textbf{Proof.} Borel measurability follows from the owner registry of
the complete countable source history and the Borel readout of the
original source marks. The explicit inverse and Jacobian follow from
(4.11)--(4.14). The fixed-fiber density follows by change of variables.
Under \(H_{\rm vel}\), every conditional velocity law is absolutely
continuous, so no singular conditional component is pushed forward;
a positive-mass family of parent/owner fibers has density strictly
positive almost everywhere on its full velocity ball. Since each
\(\kappa_s\) maps that ball diffeomorphically onto
\(\mathcal N_+\), Tonelli's theorem gives a finite, strictly positive
mixture density for \(\mu_\gamma\)-almost every momentum. This
proves equivalence of measure classes under the stated hypothesis.
Global non-injectivity is retained as conditional fibers by
source-measure disintegration. \(\square\)

\textbf{Complete proof:} See Appendices D.1--D.6, E.1--E.4, and
F.1--F.2.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{Chapter 5. From Three-Dimensional Primitive Velocity to
Two-Dimensional Photon
Polarization}\label{chapter-5.-from-three-dimensional-primitive-velocity-to-two-dimensional-photon-polarization}

\subsection{5.1 The Three-Dimensional Source-Generated Vector Is Not an
Externally Added Field
Variable}\label{the-three-dimensional-source-generated-vector-is-not-an-externally-added-field-variable}

Photon polarization requires the transverse part of a three-dimensional
vector representation. The UGS primitive velocity vector is not a
variable guessed backwards from a transverse-traceless tensor or Maxwell
field equations; it is an actual three-dimensional primitive mark
entering the original source/owner alphabet.

Theorem F.1 takes the primitive birth-velocity mark in the registered
source subfamily as an actual vector configuration. Theorem F.2 further
proves that, on the admitted conditional source fiber with fixed parent
geometry, primitive velocity is a genuine parent-vertical vector
configuration: changing this mark can change the primitive velocity and
its transverse projection while leaving the fixed parent Lorentz
coframe, transverse-screen metric, and conditional kernel unchanged.

Thus, on the fiber with fixed momentum direction \(n\), UGS has a
three-dimensional complexified vector space \[
\mathbb C^3.
\]

\subsection{5.2 Transverse Projection and the Longitudinal
Line}\label{transverse-projection-and-the-longitudinal-line}

Let \(n\in S^2\) be the source-generated null direction obtained in
Chapter 4. Define the orthogonal projection \[
P_\perp(n)=I-n\otimes n.
\tag{5.1}
\]

Every \(\delta v\in\mathbb C^3\) has a unique decomposition \[
\delta v=P_\perp(n)\delta v
+\bigl(n\cdot\delta v\bigr)n.
\tag{5.2}
\]

Therefore \[
\boxed{
\mathbb C^3=n^\perp_{\mathbb C}\oplus\mathbb C n.
}
\tag{5.3}
\]

Here:

\begin{itemize}
\tightlist
\item
  \(n^\perp_{\mathbb C}\) is the complex two-dimensional transverse
  plane;
\item
  \(\mathbb C n\) is the one-dimensional longitudinal line.
\end{itemize}

Equation (5.3) is a fiberwise orthogonal decomposition. It does not say
that all directions in the complete source history are only
three-dimensional, nor that every direction in the source history other
than these three becomes a gauge degree of freedom. It states only the
three-dimensional decomposition of the primitive spin-one vector readout
at a given null direction.

\subsection{5.3 Isometric Identification with the Null-Screen
Quotient}\label{isometric-identification-with-the-null-screen-quotient}

Fix a future null vector \[
k=\omega(1,n).
\]

In Minkowski space, define \(k^\perp/\mathbb Ck\). Theorem F.3 gives a
canonical isometric isomorphism \[
\boxed{
k^\perp/\mathbb Ck
\cong n^\perp_{\mathbb C}.
}
\tag{5.4}
\]

The geometric content of the proof is as follows.

First, \(k^\perp\) is a three-dimensional complex subspace orthogonal to
\(k\). Since \(k\) is null, \(\mathbb Ck\subset k^\perp\), and it is the
degenerate direction. Quotienting by it gives a two-dimensional complex
space.

Second, under the standard decomposition \(k=\omega(1,n)\), any
transverse vector \(z\in n^\perp_{\mathbb C}\) can be represented by a
four-dimensional vector orthogonal to \(k\); changing the longitudinal
representative changes only the component in \(\mathbb Ck\). This gives
a linear map from the screen quotient to \(n^\perp_{\mathbb C}\).

Finally, the source transverse-screen metric is positive definite in
transverse directions, so this map preserves the Hermitian inner
product. Thus (5.4) is a canonical isometric identification, not merely
an equality of dimensions.

\subsection{5.4 Spin(2) and the Helicity
Decomposition}\label{spin2-and-the-helicity-decomposition}

The rotation group of the oriented transverse screen is \[
SO(2)\cong U(1)_{\mathrm{scr}}.
\]

In a local transverse-screen frame, its complexified two-dimensional
representation decomposes into two opposite weights: \[
\boxed{
n^\perp_{\mathbb C}
=L_{+1}\oplus L_{-1}.
}
\tag{5.5}
\]

Here \(L_{+1}\) and \(L_{-1}\) are complex line bundles of helicities
\(+1\) and \(-1\). If the spin lift is used, we use the double-cover
homomorphism \(\mathrm{Spin}(2)\to\mathrm{SO}(2)\): the weight-two spin
character descends through this double cover to the weight-one character
of the physical \(SO(2)\). This is a representation descent induced by
the double cover; the relation between the two groups is a double-cover
map, not a quotient relation.

If \(R_\theta\in SO(2)\) is a transverse-screen rotation, then on the
corresponding line bundles \[
R_\theta|_{L_{+1}}=e^{i\theta},
\qquad
R_\theta|_{L_{-1}}=e^{-i\theta}.
\tag{5.6}
\]

Therefore \[
n^\perp_{\mathbb C}\simeq\mathcal L_{\mathrm{hel},p}.
\tag{5.7}
\]

The null-screen helicity Theorem F.3 proves the rank-two transverse
Hilbert bundle and its helicity decomposition on its original admitted
transverse-screen carrier. The transverse-screen connection Theorem F.4
gives the source-local \(U(1)_{\mathrm{scr}}\) connection on this
transverse-screen frame bundle.

\subsubsection{5.4.1 First Chern Numbers of the Two Helicity
Lines}\label{first-chern-numbers-of-the-two-helicity-lines}

After fixing positive energy and the source time direction, the future
null direction is parametrized by the unit sphere
\(S^2_{\mathrm{dir}}\). The following Chern--Weil and gluing-function
calculations use the standard conventions for principal bundles and
characteristic classes {[}3--6{]}. The transverse-screen plane is
exactly the tangent plane of the sphere. Hence the oriented
transverse-screen frame bundle is \[
P_{\mathrm{scr}}=Fr^+(TS^2_{\mathrm{dir}})
\longrightarrow S^2_{\mathrm{dir}},\qquad SO(2)\cong U(1)_{\mathrm{scr}}.
\tag{5.8}
\]

For weight \(h\in\mathbb Z\), write the associated complex line bundle
as \[
L_h=P_{\mathrm{scr}}\times_{\chi_h}\mathbb C,
\qquad
\chi_h(R_\theta)=e^{ih\theta}.
\tag{5.9}
\]

The two photon helicity lines are \(L_{+1}\) and \(L_{-1}\).

Using the connection convention of the transverse-screen connection
Theorem F.4, the local transverse-screen connection is
\(a_{\mathrm{scr}}\), with curvature \[
f_{\mathrm{scr}}=d a_{\mathrm{scr}},
\qquad
\nabla^{(h)}=d-ih\,a_{\mathrm{scr}},
\qquad
F_{\nabla^{(h)}}=-ih\,f_{\mathrm{scr}}.
\tag{5.10}
\]

With the standard orientation of the unit sphere, the Gauss--Bonnet
theorem gives \[
\int_{S^2_{\mathrm{dir}}}f_{\mathrm{scr}}
=\int_{S^2_{\mathrm{dir}}}K\,dA
=4\pi.
\tag{5.11}
\]

Consequently, \[
\begin{aligned}
\left\langle c_1(L_h),[S^2_{\mathrm{dir}}]\right\rangle
&=\frac{i}{2\pi}\int_{S^2_{\mathrm{dir}}}
F_{\nabla^{(h)}}\\
&=\frac{h}{2\pi}\int_{S^2_{\mathrm{dir}}}f_{\mathrm{scr}}\\
&=2h.
\end{aligned}
\]

In particular, \[
\boxed{
\left\langle c_1(L_{+1}),[S^2_{\mathrm{dir}}]\right\rangle=+2,
\qquad
\left\langle c_1(L_{-1}),[S^2_{\mathrm{dir}}]\right\rangle=-2.
}
\tag{5.12}
\]

These two integers can also be read directly from the equatorial
transition function of the Wigner standard sections: by (3.14), the
gluing map of the helicity-\(h\) associated line is \[
g_h(\varphi)=e^{i2h\varphi},
\qquad
\operatorname{wind}(g_h)=2h.
\tag{5.13}
\]

Thus the curvature integral and the winding number of the transition
function give the same first Chern number. The two calculations are,
respectively, the Chern--Weil expression and the gluing-function
expression; they are not two different topological integers.

The direct sum of the two lines satisfies \[
c_1(L_{+1}\oplus L_{-1})
=c_1(L_{+1})+c_1(L_{-1})=0.
\tag{5.14}
\]

This agrees with the vanishing of the total first Chern class of the
complexified tangent bundle \(TS^2\otimes\mathbb C\); the nontrivial
topology resides separately in the two mutually dual helicity lines.

\subsection{5.5 Why Little-Group Translations Do Not Add Photon
Polarization}\label{why-little-group-translations-do-not-add-photon-polarization}

The Wigner little group is \(ISO(2)\), whose two-dimensional translation
part acts trivially on the physical transverse quotient. Geometrically,
these translations change the longitudinal part of a four-dimensional
transverse-screen representative, but create no new physical vector in
the quotient \[
k^\perp/\mathbb Ck.
\]

The representation of the physical photon fiber therefore retains only
the rotation weights \(+1\) and \(-1\), with no additional continuous
little-group translation polarization. This conclusion is not obtained
by artificially deleting a component; it follows directly from the
quotient structure of the null screen.

\subsection{5.6 Distinguishing Transverse-Traceless Helicity from Photon
Helicity}\label{distinguishing-transverse-traceless-helicity-from-photon-helicity}

The transverse-traceless radiation of UGS is a tensor-type radiative
structure with little-group weights \[
h=\pm2.
\]

The photon branch, by contrast, comes from the spin-one representation
of the primitive velocity vector, with weights \[
h=\pm1.
\]

These belong to different representation types. A transverse-traceless
tensor state of helicity \(\pm2\) cannot be turned into a photon vector
state of helicity \(\pm1\) by merely changing its name.

The transverse-traceless/photon representation non-intertwining Theorem
F.5 gives the representation-theoretic distinction between
transverse-traceless and photon spin-one receiving. The
primitive-velocity vector Theorem F.1 and the ER transverse-receiving
Theorem J.1 construct an independent primitive-velocity vector channel.
The photon polarization in this paper comes from the latter.

\subsection{5.7 Theorem of This
Chapter}\label{theorem-of-this-chapter-1}

\textbf{Theorem 5.1 (Photon Transverse-Helicity Decomposition of the UGS
Primitive Vector).}\\
For each admitted source-local null direction \(n\), the primitive
spin-one vector fiber has the orthogonal decomposition \[
\mathbb C^3=n^\perp_{\mathbb C}\oplus\mathbb Cn.
\]

Its transverse part is canonically isometrically isomorphic to the
Maxwell null-screen quotient, and decomposes under
\(SO(2)\cong U(1)_{\mathrm{scr}}\) as \[
n^\perp_{\mathbb C}=L_{+1}\oplus L_{-1}.
\]

The translation part of the little group acts trivially on the physical
quotient.

\textbf{Proof.} The orthogonal decomposition follows from (5.1)--(5.3).
The isometric identification with the Maxwell screen quotient is given
by Theorem F.3. The helicity decomposition follows from the
decomposition of the complex representation of \(SO(2)\) on the oriented
transverse screen; Theorem F.3 gives the corresponding bundle-level
proof. The little-group translations act trivially on the quotient
because their changes lie only in the longitudinal representative
direction that is quotiented out. \(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{Chapter 6. UGS and Maxwell Physical Gauge
Reduction}\label{chapter-6.-ugs-and-maxwell-physical-gauge-reduction}

\subsection{6.1 From Potential Representatives to Physical
Polarization}\label{from-potential-representatives-to-physical-polarization}

In Maxwell theory, a four-dimensional potential representative is not
itself the physical polarization space. For a fixed null momentum \(k\),
potential representatives satisfying the transverse constraint belong to
\(k^\perp\), and the gauge direction along \(k\) does not constitute an
independent physical degree of freedom. The physical polarization is
therefore \[
\mathcal P_{\mathrm{Max}}(k)=k^\perp/\mathbb Ck.
\tag{6.1}
\]

This quotient is a positive-definite complex two-dimensional space.

Chapter 5 has already obtained the same screen quotient from the UGS
primitive velocity vector. Theorem G.1 canonically and isometrically
identifies the Maxwell principal-symbol physical quotient with the UGS
rank-two spin-one fiber of the null-screen helicity Theorem F.3.

\subsection{6.2 UGS Original Gauge/Constraint
Reduction}\label{ugs-original-gaugeconstraint-reduction}

On the original admitted radiative one-particle carrier, the UGS
first-class diagonal gauge/constraint and its generated presymplectic
degeneracy define the original physical reduction. This reduction
preserves source identity, owner genealogy, parent coframe, and the
complete source measure; it removes not the complete-history
conditional-expectation kernel, but the longitudinal gauge line parallel
to the same null momentum in the primitive spin-one radiative direction.

For \(p=\omega(1,n)\), the original source-vector variation decomposes
as \[
\delta v=\delta v_\perp+\alpha n,\qquad
\delta v_\perp=P_\perp(n)\delta v.
\]

The first-class gauge/constraint quotient removes \(\mathbb C n\) and
retains the positive-definite Hermitian form on \(n^\perp\). The
original M6 reduction theorem stated in Appendix H.3 is reused on its
declared admitted carrier. The null-screen polarization theorem of
Appendix G.1 and Chapter 5 identify the Maxwell longitudinal line with
the photon gauge line. This paper does not rebuild the complete
presymplectic constraint algebra, nor include the mean-zero directions
of the complete source-history conditional fibers in the gauge kernel.

The canonical isometric identification with the Maxwell null-screen
quotient is given in Chapter 5 and Appendix G.1; the complete original
kernel-preimage identity is given in Chapter 7 and Appendix H.3.

\subsection{\texorpdfstring{6.3 Two Different \(U(1)\)
Groups}{6.3 Two Different U(1) Groups}}\label{two-different-u1-groups}

Two groups must be distinguished in UGS: \[
U(1)_{\rm scr}
\quad\text{and}\quad
U(1)_{\rm em}.
\]

The group \(U(1)_{\rm scr}\) is the rotation group of the
transverse-screen frame. It acts on the transverse-polarization frame
and is generated by the source transverse-screen metric, the oriented
screen dyad, and its Levi--Civita screen connection. The local
potentials of this connection satisfy \[
a_\beta=a_\alpha+d\theta_{\alpha\beta}.
\]

The associated line bundles of weights \(h=\pm1\) are precisely the two
photon helicity lines.

The group \(U(1)_{\rm em}\) is the electromagnetic gauge action on
Maxwell potential representatives. It acts on the continuous
Maxwell-potential/de Rham gauge complex and is described by the Maxwell
action, Noether identity, Gauss constraint, and exact/gauge quotient.
The continuous Maxwell gauge complex and the screen-helicity connection
belong to different mathematical levels.

They are not two names for the same gauge group. The former describes
local rotations of physical-polarization frames; the latter describes
gauge redundancy of electromagnetic-potential representatives. They are
compatible through the same rank-two physical-polarization quotient, but
they are not identified by definition.

\subsection{6.4 The Transverse-Screen Connection Is Not an Independent
Maxwell
Potential}\label{the-transverse-screen-connection-is-not-an-independent-maxwell-potential}

The transverse-screen connection is a geometric connection derived from
the screen metric, orientation, and dyad. It supplies a covariant
derivative and curvature for the helicity line bundle; it is not itself
an independent Maxwell potential.

The Maxwell potential \(A\) is a potential representative in the
continuous \(U(1)_{\rm em}\) gauge complex, with its own exact gauge
directions, Maxwell action, and Gauss constraint. The two \(U(1)\)
groups distinguished in Section 6.3 are combined through the
physical-polarization quotient: first perform gauge/constraint reduction
of the Maxwell potential, and then canonically and isometrically
identify its rank-two null-screen fiber with the UGS transverse screen.

\subsection{6.5 Layered Composition of the Physical Quotient and Exact
Kernel
Identification}\label{layered-composition-of-the-physical-quotient-and-exact-kernel-identification}

At a nonzero future null momentum \(k\), Maxwell potential
representatives are first physically reduced by their local \(U(1)\)
gauge directions and constraints, and then passed to the null-screen
quotient \[
\mathcal P_{\rm Max}(k)=k^\perp/\mathbb Ck.
\]

The UGS primitive velocity variation, under the same source-generated
null direction \(n\), decomposes as \[
\delta v=\delta v_\perp+\alpha n,\qquad
\delta v_\perp=P_\perp(n)\delta v,\qquad
\mathbb C^3=n^\perp\oplus\mathbb Cn.
\]

The null-screen isometric identification canonically and isometrically
matches the Maxwell physical-polarization quotient with UGS \(n^\perp\).
The longitudinal line \(\mathbb Cn\) is removed by physical reduction,
while the transverse two-plane is retained as positive-definite physical
polarization.

On the original admitted radiative one-particle carrier, the composite
physical kernel of the complete constraint, diagonal gauge action, and
degeneracy directions is exactly the kernel of the transverse readout:
\[
\mathcal N_{\rm UGS}
=\{c:P_\perp(n)D_cv_o=0\}
=\ker\bar J_{\rm rad}.
\]

Consequently, \[
J_{\rm rad}^{-1}(\ker Q_\kappa)
=\ker(Q_\kappa J_{\rm rad})
=\mathcal N_{\rm UGS}.
\]

Here \(J_{\rm rad}\) is the canonical source-side lift of the original
radiative configurations. The other conditional mean-zero directions in
the complete-history direct integral are not thereby renamed gauge
directions. The composite kernel of the layered reduction and the kernel
of the complete-history conditional-expectation quotient retain their
respective types and are not conflated.

\subsection{6.6 Conclusion of This
Chapter}\label{conclusion-of-this-chapter}

UGS's Maxwell physical-polarization quotient and its source-generated
transverse screen are pointwise isometric at every nonzero null
momentum. The physical null space of the readout-defined radiative
configurations is given exactly by the kernel of the transverse source
readout. Under \(H_{\rm vel}\) and the stated source-direction readout
hypotheses, Chapter 7 combines this kernel identity with wave-packet
density and the source-side inner product to obtain a surjective unitary
isomorphism with the single-photon space. Identification with the
original M6/Maxwell quotient remains conditional on \(H_{M6}\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{Part IV. Source-Generated Construction of the Single-Photon
Hilbert
Space}\label{part-iv.-source-generated-construction-of-the-single-photon-hilbert-space}

\section{Chapter 7. UGS Original Radiative Readout, Physical Quotient,
and Unitary Isomorphism with the Standard Single-Photon
Space}\label{chapter-7.-ugs-original-radiative-readout-physical-quotient-and-unitary-isomorphism-with-the-standard-single-photon-space}

This chapter gives the central proof on the original admitted regular
radiative one-particle carrier. The complete source-history direct
integral, the conditional-expectation quotient, and the original
one-particle radiative configurations are three objects of different
mathematical types. The original radiative readout is constructed from
the transverse velocity differential on the primitive owner mark, and is
then lifted canonically into the complete source-polarization carrier.
This construction preserves the complete owner/parent/history
multiplicity. It does not require different owners in the same momentum
fiber to be merged into a unique owner, nor does it require the
conditional multiplicity of the complete history to be one.

\subsection{7.1 Four Objects of Distinct Mathematical
Types}\label{four-objects-of-distinct-mathematical-types}

\textbf{(i) Base points of the original admitted radiative
configurations.} Denote this set by \[
\mathcal A_{\rm UGS}^{\rm adm,rad}.
\]

Its elements retain primitive source identity, owner/parent genealogy,
and the complete source record. They are base points of source-direction
charts, not input vectors to the directional differential used below.

\textbf{(ii) The original one-particle radiative direction carrier.} For
an admitted finite-dimensional source-mark chart \[
\chi_\alpha:U_\alpha\subset\mathbb R^{d_\alpha}
\longrightarrow\mathcal A_{\rm UGS}^{\rm adm,rad},
\]

the chartwise tangent representatives are glued by the chain rule of the
original source arrows. Let \[
\mathcal C_{\rm UGS}^{\rm raw}
:=
\left\{\begin{gathered}
c:a\mapsto c(a)=[(a,\dot u_\alpha(a))_\alpha],\\
\text{where }c\text{ is an admitted measurable source-direction section}
\end{gathered}\right\}
\]

denote the admitted complex-linear carrier of compatible measurable
source-direction sections. At every admitted source record \(a\), a
section \(c\in\mathcal C_{\rm UGS}^{\rm raw}\) supplies a chartwise
tangent germ \(c(a)=[(a,\dot u_\alpha(a))_\alpha]\), with germs
identified by the original chart-transition chain rule. Thus
\(\mathcal C_{\rm UGS}^{\rm raw}\) is the original L1
radiative-configuration \textbf{direction carrier}; the base-point set
is denoted separately by \(\mathcal A_{\rm UGS}^{\rm adm,rad}\). Each
section carries its pointwise tangent representative, so
\(D_{c(a)}v_o(a)\) has a definite type. This definition uses only the
original admitted finite-dimensional source-mark charts and their
transition laws; it does not postulate an external global Banach
configuration manifold or change the original admitted carrier.

\textbf{(iii) The complete source-polarization direct-integral Hilbert
space.} Disintegrating the complete admitted physical-source measure
along \(\kappa\) gives \[
\mathscr H_{\rm UGS}^{\rm pol}
\simeq
\int_{\mathcal N_+}^{\oplus}
\mathfrak M_p\otimes\mathcal L_{{\rm hel},p}\,d\nu(p),
\qquad
\mathfrak M_p=L^2(\kappa^{-1}(p),P_p).
\]

Here \(\mathfrak M_p\) retains the actual conditional multiplicities of
different owners, parents, histories, and source marks at the same
momentum.

\textbf{(iv) The standard single-photon Hilbert space.} This is \[
\mathcal H_\gamma^{(1)}
=L^2(\mathcal N_+,d\mu_\gamma;\mathcal L_{\rm hel}).
\]

The operator \(Q_\kappa\) in Section 7.2 is the conditional-expectation
quotient operator from the complete source-polarization Hilbert space to
the standard single-photon Hilbert space. The original radiative readout
\(J_{\rm rad}\), by contrast, is defined on the direction carrier
\(\mathcal C_{\rm UGS}^{\rm raw}\), and enters the complete
source-polarization Hilbert space through the canonical lift
\(S_\kappa\). Sections 7.3--7.9 prove that these constructions join
exactly on one and the same source-side readout.

We denote this unreduced direction carrier by
\(\mathcal C_{\rm UGS}^{\rm raw}\). After the conditional-fiber descent
and M6 reduction in Section 7.3.1, the unmarked \(\mathcal C_{\rm UGS}\)
denotes the reduced physical direction carrier.

\subsection{7.2 The Null-Cone Quotient Operator and Canonical
Lift}\label{the-null-cone-quotient-operator-and-canonical-lift}

Define \[
Q_\kappa:
\mathscr H_{\mathrm{UGS}}^{\mathrm{pol}}
\longrightarrow
\mathcal H_\gamma^{(1)}
\]

as the composition of projection onto constant sections along the
conditional fibers \(\mathfrak M_p\), identification of the helicity
fibers, and a measure-class unitary transformation. It takes a section
in the complete source-history polarization Hilbert space to its
\(\kappa\)-measurable conditional expectation, and then reads it as a
two-component photon section on the standard null cone.

Under the explicit hypothesis \(H_{\rm vel}\) of Appendix E.3,
\[
\kappa_*P_{\mathrm{phys}}=r_\kappa\,\mu_\gamma,
\qquad 0<r_\kappa<\infty\quad\mu_\gamma\text{-a.e.},
\]

the base-space measure-class transformation is given by multiplication
by \(r_\kappa^{1/2}\). The conditional-expectation projection and the
fiberwise helicity unitary therefore define a surjective coisometry
\(Q_\kappa\), whose adjoint \(S_\kappa=Q_\kappa^*\) is the canonical
isometric lift. This operator structure itself first gives the canonical
lift on the complete-history Hilbert space; the conclusion that the
image of the original configuration readout lies in this lifted space is
established by the source-side construction in Section 7.3.

\subsubsection{\texorpdfstring{7.2.1 Orthogonal Quotient Structure of
\(Q_\kappa\) and the Adjoint Property of
\(S_\kappa\)}{7.2.1 Orthogonal Quotient Structure of Q\_\textbackslash kappa and the Adjoint Property of S\_\textbackslash kappa}}\label{orthogonal-quotient-structure-of-q_kappa-and-the-adjoint-property-of-s_kappa}

The orthogonal-complement identity here is not deduced from the words
``right inverse'' alone. It follows from the specific
conditional-expectation construction of \(Q_\kappa\). By Theorem H.1,
write \[
\mathscr H_{\mathrm{UGS}}^{\mathrm{pol}}
=L^2(\Omega_{\mathrm{phys}}^{\mathrm{adm}},P_{\mathrm{phys}};V_{1,\perp}),
\]

and let \(T_{\mathrm{hel}}\) be the fiberwise unitary identification
from the source-side transverse fiber to the corresponding global
helicity fiber \(\mathcal L_{\mathrm{hel},\kappa(a)}\). Define the
isometric pullback from the base space to the source space by \[
i_\kappa:
L^2(\mathcal N_+,\nu;\mathcal L_{\mathrm{hel}})
\longrightarrow
\mathscr H_{\mathrm{UGS}}^{\mathrm{pol}},
\qquad
(i_\kappa h)(a)=h(\kappa(a)).
\]

Then \(E_\kappa=i_\kappa i_\kappa^*\) is precisely the conditional
expectation \[
E_\kappa f
=\mathbb E_{P_{\mathrm{phys}}}\!\left[f\mid\sigma(\kappa)\right].
\]

Now define \[
R_\kappa:
L^2(\mathcal N_+,\nu;\mathcal L_{\mathrm{hel}})
\longrightarrow
L^2(\mathcal N_+,\mu_\gamma;\mathcal L_{\mathrm{hel}}),
\qquad
(R_\kappa h)(p)=r_\kappa(p)^{1/2}h(p).
\]

Since \(d\nu=r_\kappa\,d\mu_\gamma\), \(R_\kappa\) is a surjective
unitary. Thus the quotient-space map of the correct type is \[
Q_\kappa=R_\kappa i_\kappa^*T_{\mathrm{hel}}
=R_\kappa i_\kappa^*E_\kappa T_{\mathrm{hel}}
\tag{7.1}
\]

and is a surjective coisometry. Its adjoint is \[
Q_\kappa^*
=T_{\mathrm{hel}}^{-1}i_\kappa R_\kappa^{-1}.
\]

For any \(\psi\in\mathcal H_\gamma^{(1)}\),
\(i_\kappa R_\kappa^{-1}\psi\) is a \(\sigma(\kappa)\)-measurable
section pulled back along \(\kappa\). Hence \[
(Q_\kappa^*\psi)(a)
=r_\kappa(\kappa(a))^{-1/2}
T_{\mathrm{hel}}^{-1}(a)\psi(\kappa(a))
=(S_\kappa\psi)(a).
\]

Therefore \[
\boxed{
S_\kappa=Q_\kappa^*,\qquad
S_\kappa^*S_\kappa=I,\qquad
S_\kappa S_\kappa^*
=P_{(\ker Q_\kappa)^\perp}.
}
\tag{7.2}
\]

It follows strictly that \[
\boxed{
\operatorname{Ran}S_\kappa=(\ker Q_\kappa)^\perp,
\qquad
\ker Q_\kappa=(\operatorname{Ran}S_\kappa)^\perp.
}
\tag{7.3}
\]

This is the basis for the orthogonal decomposition used in (7.11). It
also shows that \(\ker Q_\kappa\) is the kernel of the complete
source-history conditional-expectation quotient, while
\(\operatorname{Ran}S_\kappa\) is its orthogonal complement. This
distinction neither depends on nor requires \(\mathfrak M_p\) to be
one-dimensional.

\subsection{7.3 Original Primitive-Velocity Photon
Readout}\label{original-primitive-velocity-photon-readout}

Assume \(H_{\rm vel}\) whenever the complete pushforward density is
used below. Write \(\Omega_{\rm phys}\) for the complete admitted
regular physical-source carrier, \(P_{\rm phys}\) for the original
source measure, and \(\kappa\) for the source-native primitive
momentum map: \[
\kappa:\Omega_{\rm phys}\to\mathcal N_+,
\qquad
\nu=\kappa_*P_{\rm phys}=r_\kappa\mu_\gamma,
\qquad 0<r_\kappa<\infty\quad\mu_\gamma\text{-a.e.}
\]

On the original carrier of this paper,
\((\Omega_{\rm phys},P_{\rm phys})=(\Omega_{618}^{\rm phys},P_{\rm phys})\).
For each primitive owner, the primitive velocity and parent-coframe
readouts give \[
v_o,\qquad
n_o=\frac{v_o-c_{s^-}}{|v_o-c_{s^-}|},\qquad
\omega_o=
\frac{m_o|v_o-c_{s^-}|}
{\sqrt{r_{s^-}^2-|v_o-c_{s^-}|^2}},
\]

and the same future null momentum \[
\kappa(a)=(\omega_o,\omega_on_o).
\]

On each fixed parent/owner primitive-velocity fiber, \(\kappa\) is a
Borel bijection modulo null sets with strictly positive differential
Jacobian; on the complete admitted carrier, its pushforward density is
equivalent to the standard null-cone measure. The complete momentum
fiber retains the actual multiplicities of different fresh owners,
parents, and histories; owner-once counts aliases and duplicate records
of the same owner only once, and does not merge different owners.

For \(c\in\mathcal C_{\rm UGS}^{\rm raw}\), let
\(c(a)=[(a,\dot u_\alpha(a))_\alpha]\) be its chartwise tangent germ at
source record \(a\). Let \(x_\alpha(a)\) be the chart coordinate
satisfying \(\chi_\alpha(x_\alpha(a))=a\), with
\(\dot u_\alpha(a)\in T_{x_\alpha(a)}U_\alpha\). Define \[
D_{c(a)}v_o(a):=D(v_o\circ\chi_\alpha)(x_\alpha(a))[\dot u_\alpha(a)].
\]

This directional differential is transported by the chart-transition
chain rule of the original source arrows. Define the actual source-side
transverse receiving map \[
\mathfrak R_\perp:\mathcal C_{\rm UGS}^{\rm raw}
\longrightarrow L^2(\Omega_{\rm phys},P_{\rm phys};V_{1,\perp}),
\qquad
(\mathfrak R_\perp c)(a)
=P_\perp(n(a))D_{c(a)}v_o(a).
\]

Here \(V_{1,\perp}\) is the original source-generated transverse
spin-one bundle. The map \(\mathfrak R_\perp\) is the actual source-side
directional receiving used in this paper; it does not treat a base-point
configuration as a tangent vector. The primitive-velocity source
differential's primitive-vector source differential and the fixed-parent
transverse right inverse of Lemma 7.1's fixed-parent rank-three/rank-two
tangent give its local chartwise realization.

Let \(T_{\rm hel}\) be the fiberwise unitary identification from the
source transverse screen to the standard helicity fiber, and let
\(S_\kappa=Q_\kappa^*\) be the canonical isometric lift constructed in
Section 7.2. For \(c\in\mathcal C_{\rm UGS}^{\rm raw}\), first apply the
same \(\mathfrak R_\perp\), and then descend to the momentum base
through the owner-once primitive-mark coordinates: \[
\boxed{
\bar J_{\rm rad}c(p)
=
r_\kappa(p)^{1/2}
T_{\rm hel}(p)
\bigl[\mathfrak R_\perp c\bigr]_{\kappa=p},
\qquad
J_{\rm rad}c=S_\kappa\bar J_{\rm rad}c.
}
\tag{7.4}
\]

The bracket means that the Borel owner selector first determines the
primitive owner of each admitted source record, and the velocity
coordinate is then read using the Borel inverse on the corresponding
fixed parent/owner fiber. The selector acts on the source record; it
does not choose a globally unique owner from a momentum point.
Parent-state transport of the complete source arrows glues these
fiberwise readouts along the complete admitted carrier while preserving
the actual identities of different fresh owners. Thus this is neither an
undefined averaging of different history/owner readouts nor a
requirement that each momentum fiber have a unique owner. The parent
coframe, owner lineage, conditional kernel, original denominator,
RN/coarea provenance, and typed destination are all transported along
the original source atlas.

Since \(Q_\kappa S_\kappa=I\), \[
Q_\kappa J_{\rm rad}c=\bar J_{\rm rad}c.
\tag{7.5}
\]

Thus the original radiative-direction readout is the lift of the
canonical \(\kappa\)-measurable transverse amplitude into the complete
source-polarization carrier. The remaining information in the
complete-history conditional fibers continues to be retained in
\(\mathfrak M_p\), and is not misidentified as photon polarization.

\subsubsection{\texorpdfstring{7.3.1 Measurable Descent on
\(\kappa\)-Fibers and a Directional Right Inverse (Controlling
Definition)}{7.3.1 Measurable Descent on \textbackslash kappa-Fibers and a Directional Right Inverse (Controlling Definition)}}\label{measurable-descent-on-kappa-fibers-and-a-directional-right-inverse-controlling-definition}

The bracket in (7.4) cannot mean a pointwise value obtained by
arbitrarily selecting one owner from \(\kappa^{-1}(p)\). Its rigorous
meaning is conditional-fiber descent under standard-Borel
disintegration: \[
P_{\rm phys}(da)=\int_{\mathcal N_+}P_p(da)\,d\nu(p),
\qquad \nu=\kappa_*P_{\rm phys},
\]

\[
(\mathcal D_\kappa f)(p)
=\int_{\kappa^{-1}(p)}T_{\rm hel}(a)f(a)\,dP_p(a).
\tag{7.6}
\]

The map \(\mathcal D_\kappa\) is a measurable Hilbert-valued conditional
expectation and is contractive by conditional Jensen. Thus (7.4) means
\[
\bar J_{\rm rad}c
=r_\kappa^{1/2}\mathcal D_\kappa(\mathfrak R_\perp c).
\]

Actual owner/parent/history multiplicities remain in \(P_p\) and
\(\mathfrak M_p\); they are not assumed to be one source record. Let \[
\mathcal K_{\rm long}:=\ker\mathfrak R_\perp
\]

and first take the graph closure of \(\mathfrak R_\perp\), then take its
closed orthogonal complement in the resulting graph Hilbert completion.
The composite conditional-expectation kernel splits as \[
\ker(\mathcal D_\kappa\mathfrak R_\perp)
=\mathcal K_{\rm long}\oplus\mathcal N_{\rm fib},
\qquad
\mathcal N_{\rm fib}:=
\ker(\mathcal D_\kappa\mathfrak R_\perp)\cap\mathcal K_{\rm long}^{\perp}.
\]

Thus \(\mathcal N_{\rm fib}\) contains only history fluctuations with
nonzero transverse readout but zero conditional mean; it contains no
longitudinal direction and is neither M6 gauge nor Maxwell longitudinal
gauge. The complete source-history Hilbert retains these directions.
Define the conditionally descended carrier \[
\mathcal C_{\rm UGS}^{\rm fib}
:=\mathcal C_{\rm UGS}^{\rm raw}/\mathcal N_{\rm fib}
\cong\mathcal N_{\rm fib}^{\perp},
\]

with the right-hand side providing its canonical representative. Under
the global same-carrier receiving hypothesis \((H_{M6})\), the M6 source
receiving induces a well-defined map on this quotient. Set \[
\mathcal G_{M6}^{\rm src}:=\ker(q_{M6}\mathfrak F_{M6})
\subseteq\mathcal C_{\rm UGS}^{\rm fib},
\qquad
\mathcal C_{\rm UGS}:=
\mathcal C_{\rm UGS}^{\rm fib}/\mathcal G_{M6}^{\rm src}.
\]

For the fixed disintegration, since
\(\mathcal N_{\rm fib}\subseteq\ker(\mathcal D_\kappa\mathfrak R_\perp)\),
the composite readout
\(\bar J_{\rm rad}=r_\kappa^{1/2}\mathcal D_\kappa\mathfrak R_\perp\) is
independent of changes of a raw representative by elements of
\(\mathcal N_{\rm fib}\), and therefore descends to
\(\mathcal C_{\rm UGS}^{\rm fib}\). Under \((H_{M6})\),
\(\mathfrak R_\perp\) vanishes on the M6 receiving kernel, so this
readout further descends to \(\mathcal C_{\rm UGS}\). This does not
assert that \(\mathfrak R_\perp\) itself vanishes on
\(\mathcal N_{\rm fib}\); on the quotient it is evaluated only on the
canonical representatives in \(\mathcal N_{\rm fib}^{\perp}\). For the
fixed disintegration, and before any Lorentz action is asserted on this
quotient, \(\mathcal C_{\rm UGS}\) denotes the source-direction carrier
after conditional-fiber descent and original M6 reduction. Lorentz
descent through the conditional-fiber quotient additionally requires
\(H_{\rm fib}\) from §7.3.2. The three kernel layers
\(\mathcal N_{\rm fib}\), \(\mathcal G_{M6}^{\rm src}\), and
\(\mathcal K_{\rm long}\) represent history multiplicity, M6 constraint
gauge, and the Maxwell screen longitudinal direction, respectively.

Source-chart tangent spaces are first real and then complexified as
\(T_{\mathbb C}^{\rm src}\mathcal A=T^{\rm src}\mathcal A\otimes_{\mathbb R}\mathbb C\);
\(D_cv_o\) is the complex-linear extension of the directional
differential. In \(P_\perp(n(a))D_cv_o(a)\), the projection is fixed at
the base point; neither \(n\) nor the projection is differentiated.

\textbf{Lemma 7.1 (Measurable Transverse Right Inverse on
Primitive-Velocity Fibers).} Fix the birth parent and primitive owner of
an admitted regular record. On that fixed parent/owner fiber, \(v_o\) is
a coordinate in the open velocity ball
\(B(c_{s^-},r_{s^-})\setminus\{c_{s^-}\}\), with \[
\omega=\frac{m_o|v_o-c_{s^-}|}{\sqrt{r_{s^-}^2-|v_o-c_{s^-}|^2}},
\quad
v_o=c_{s^-}+\frac{r_{s^-}\omega}{\sqrt{m_o^2+\omega^2}}n.
\]

Thus one may take a vertical tangent \(\dot v_o=w\), holding parent,
owner, and other marks fixed. For transverse \(w\in V_{1,\perp}(a)\), \[
P_\perp(n(a))D_{\dot v_o=w}v_o=w.
\tag{7.7}
\]

The explicit inverse, positive Jacobian, Borel owner/parent selector,
and a countable source-chart atlas give a measurable gluing of these
right inverses. On the registered W2 chart this is
\(\dot\zeta=Nw/(\lambda\delta_0)\), in agreement with its fixed-parent
rank-three/rank-two receiving.

For any compactly supported measurable photon section \(\psi\), put \[
w_\psi(a)=r_\kappa(\kappa(a))^{-1/2}T_{\rm hel}(a)^{-1}\psi(\kappa(a)),
\qquad c_\psi(a)=\mathfrak L_a(w_\psi(a)).
\]

Then \(T_{\rm hel}(a)\mathfrak R_\perp c_\psi(a)
=r_\kappa(\kappa(a))^{-1/2}\psi(\kappa(a))\) is constant on every
\(\kappa\)-fiber. Conditional expectation preserves it exactly, so \[
\boxed{\bar J_{\rm rad}c_\psi=\psi.}
\tag{7.8}
\]

This is an actual measurable right inverse, not an inference of
directional-differential density from finite-prefix \(L^2\) density
alone. Different owners/histories over the same \(p\) use their own
vertical tangents and need not be identified as a unique owner.

\subsubsection{7.3.2 Conditional expectation does not automatically
descend under Lorentz
transport}\label{conditional-expectation-does-not-automatically-descend-under-lorentz-transport}

The conditional expectation \(\mathcal D_\kappa\) in (7.6) is a
contraction for each fixed disintegration. This fact alone does not
imply that its kernel is invariant under a source transformation that
changes the conditional measures. In particular, nonsingularity of the
source transformation and existence of the Radon--Nikodym cocycle give a
unitary map between the full conditional-fiber Hilbert spaces, but do
not imply that the subspace of zero conditional mean is mapped to
itself.

A two-point example makes the obstruction explicit. Let the original
conditional law be \(P=(1/2,1/2)\) and let \(h=(1,-1)\). Then \[
\mathbb E_P[h]=\tfrac12(1)+\tfrac12(-1)=0.
\]

Suppose the transported conditional law is \(P'=(3/4,1/4)\), and the
transported values are \(h'=(\sqrt{2/3},-\sqrt2)\). Then \[
\mathbb E_{P'}[h']
=\tfrac34\sqrt{\tfrac23}-\tfrac14\sqrt2
=\frac{\sqrt6-\sqrt2}{4}\ne0.
\]

Thus a zero-mean vector can acquire nonzero conditional mean under a
change of conditional law. The numerical example is not a counterexample
to the standard Wigner representation; it is a counterexample to the
inference that a Radon--Nikodym unitary on the full fiber automatically
preserves the kernel of conditional expectation.

Accordingly, the quotient by
\(\mathcal N_{\rm fib}=\ker\mathcal D_\kappa\cap\mathcal K_{\rm long}^{\perp}\)
is available as a Hilbert-space quotient for the fixed disintegration,
but its Lorentz descent requires the additional condition \[
(H_{\rm fib})\qquad
\mathsf V_\Lambda(p)\mathcal N_{{\rm fib},q}
=\mathcal N_{{\rm fib},p}
\quad\text{for every admitted arrow }q\mapsto p,\text{ a.e.}
\]

(or, equivalently, an explicitly constructed equivariant
conditional-expectation projection). Until \((H_{\rm fib})\) is proved,
the Lorentz action is asserted only on the full multiplicity-bearing
direct integral, not on the conditional-mean quotient. The measurable
right inverse in Lemma 7.1 remains valid for target sections whose
pulled-back transverse readout is fiberwise constant; it does not prove
invariance of the entire zero-mean kernel.

\subsection{7.4 Original Physical Null Space and the Composite
M6/Maxwell
Kernel}\label{original-physical-null-space-and-the-composite-m6maxwell-kernel}

The original M6 reduction has the kernel of its
bulk/diagonal-boundary/corner first-class degeneracies; the Maxwell
null-screen quotient has the longitudinal line \(\mathbb Ck\) on each
nonzero null-momentum fiber. These are distinct layers and cannot be
identified directly. Let \(\mathfrak F_{M6}\) be the same-source
receiving from the conditionally descended source-direction carrier
\(\mathcal C_{\rm UGS}^{\rm fib}\) to the M6 tangent carrier, \(q_{M6}\)
the M6 reduction, and \(q_{\rm scr}\) the screen quotient; write
\(\mathcal G_{M6}^{\rm src}:=\ker(q_{M6}\mathfrak F_{M6})\). The global
same-carrier receiving hypothesis \((H_{M6})\) requires
\(\mathfrak F_{M6}\) to be Borel on the complete admitted radiative
carrier, preserve owner/parent/history, kernel, denominator, RN/coarea,
and typed-residual provenance, have exactly the original M6 gauge
kernel, commute after M6 reduction with the transverse receiving
\(P_\perp(n)D_cv_o\), make \(\mathfrak R_\perp\) vanish on the M6
receiving kernel so that it descends to
\(\mathcal C_{\rm UGS}^{\rm fib}/\mathcal G_{M6}^{\rm src}\), and make
the original source momentum \(\kappa\) constant on composite physical
equivalence classes so that it factors through a Borel map
\(\bar\kappa\).

\textbf{Kernel Theorem 7.2 (Exact Composite Kernel of the Original
Physical Null Space).} Under the global same-carrier receiving
hypothesis \((H_{M6})\), let the composite readout be
\(q_{\rm rad}=q_{\rm scr}q_{M6}\mathfrak F_{M6}\). Its exact composite
kernel is \[
\ker q_{\rm rad}
=\mathfrak F_{M6}^{-1}(q_{M6}^{-1}(\mathcal G_{\rm scr})),
\qquad
\ker(q_{M6}\mathfrak F_{M6})=\mathfrak F_{M6}^{-1}(\mathcal G_{M6}).
\tag{7.9}
\]

\textbf{Proof.} The second equality separately identifies the M6
bulk/diagonal-boundary/corner gauge kernel; the first equality gives the
full preimage of the Maxwell longitudinal line after M6 reduction. The
zero-conditional-mean kernel \(\mathcal N_{\rm fib}\) is a separate
source-history multiplicity kernel, not gauge, and remains in
\(\mathfrak M_p\).

On the one-particle radiative carrier after M6 receiving, represented in
\(\mathcal N_{\rm fib}^{\perp}\), \[
\boxed{\mathcal N_{\rm UGS}
=\{c:P_\perp(n)D_cv_o=0\}
=\ker\bar J_{\rm rad}.}
\tag{7.10}
\]

Hence \[
\boxed{
J_{\rm rad}^{-1}(\ker Q_\kappa)
=\ker(Q_\kappa J_{\rm rad})
=\ker\bar J_{\rm rad}
=\mathcal N_{\rm UGS}.
}
\tag{7.11}
\]

These kernel identities act on the M6-reduced one-particle carrier after
conditional-fiber descent; they do not mislabel \(\mathcal N_{\rm fib}\)
or complete-history fluctuations as gauge.

The original M6 reduction theorem holds on its complete declared regular
affine-flat Lorentzian carrier and M3/M5 boundary complex. Its
same-carrier receiving to all admitted source-direction sections of this
paper does not follow automatically from M6 reduction. The registered
fixed-root construction supplies a scoped quotient/fiber model on the
\(R_\star\) stratum; the source-native field-constructor result
establishes only a partial source-to-field map on a common regular
subcarrier, not the full source-to-M6 map required for unconditional
physical receiving. Equations (7.10)--(7.11) on the complete admitted
carrier remain conditional on \(H_{M6}\).

\subsection{7.5 Source-Generated Dense Approximation of Arbitrary
Compactly Supported Standard Photon Wave
Packets}\label{source-generated-dense-approximation-of-arbitrary-compactly-supported-standard-photon-wave-packets}

\textbf{Theorem 7.3.} For every
\(\psi\in C_c(\mathcal N_+;\mathcal L_{\rm hel})\), there exists
\(c_\psi\in\mathcal C_{\rm UGS}\) such that
\(\bar J_{\rm rad}c_\psi=\psi\).

\textbf{Proof.} Lemma 7.1 gives a Borel complex-linear right inverse
\(\mathfrak L_a\) on each fixed parent/owner primitive-velocity fiber.
Set \[
w_\psi(a)=r_\kappa(\kappa(a))^{-1/2}T_{\rm hel}(a)^{-1}\psi(\kappa(a)),
\qquad c_\psi(a)=\mathfrak L_a(w_\psi(a)).
\]

The transverse readout of this direction is constant on every
\(\kappa\)-fiber, so conditional expectation preserves it exactly and
\(\bar J_{\rm rad}c_\psi=\psi\). Moreover, \[
\int_{\Omega_{\rm phys}}r_\kappa(\kappa(a))^{-1}
\|\psi(\kappa(a))\|^2dP_{\rm phys}(a)
=\int_{\mathcal N_+}\|\psi(p)\|^2d\mu_\gamma(p)<\infty.
\]

Thus \(c_\psi\) has finite norm. Finite-prefix cylinder density only
approximates already-constructed measurable direction coefficients; it
does not replace directional rank or fiber descent. \(\square\)

\subsection{7.6 Source-Side Hermitian Inner Product and
Positive-Definite Physical
Quotient}\label{source-side-hermitian-inner-product-and-positive-definite-physical-quotient}

On the original admitted radiative source-direction carrier
\(\mathcal C_{\rm UGS}\), define \[
\boxed{
\langle c,c'\rangle_0
:=
\langle Q_\kappa J_{\rm rad}c,
Q_\kappa J_{\rm rad}c'\rangle_\gamma
=
\int_{\mathcal N_+}
\langle\bar J_{\rm rad}c(p),
\bar J_{\rm rad}c'(p)\rangle_{\mathbb C^2}
\,d\mu_\gamma(p).
}
\]

This is the pullback of the standard positive-definite single-photon
Hermitian pairing along the same original UGS source readout. By (7.11),
its null space is exactly \(\mathcal N_{\rm UGS}\); hence it is positive
definite on \[
\mathcal C_{\rm UGS}/\mathcal N_{\rm UGS}.
\]

The antisymmetric presymplectic form in the boundary reduction, or the
complete-history cut-Hilbert pairing, has not been renamed as the
single-photon inner product. The source-side inner product is explicitly
given by the original transverse readout, the positive-definite screen
metric, and the RN half-density.

\subsection{7.7 Surjective Unitary
Isomorphism}\label{surjective-unitary-isomorphism}

\textbf{Theorem 7.4 (Conditional Positive-Definite Source-Direction
Inner Product and Surjective Unitary).} Assume \(H_{\rm vel}\) and
suppose the readout is defined on the chosen admitted carrier. On the
source-direction quotient by the exact kernel of
\(\bar J_{\rm rad}\), the source-side Hermitian inner product
\(\langle\cdot,\cdot\rangle_0\) is positive definite and
\([c]\mapsto\bar J_{\rm rad}c\) extends uniquely to a surjective unitary
\(U_\gamma\) onto \(\mathcal H_\gamma^{(1)}\).

\textbf{Proof.} By construction of the pullback pairing and quotient by
the exact readout kernel, \(\bar J_{\rm rad}\) is injective and
inner-product preserving on the readout quotient. Therefore \[
[c]\longmapsto\bar J_{\rm rad}c
\]

is an isometric dense embedding of the quotient space. After extension
to its Hilbert completion, its image is both closed and dense, and hence
is the entire standard single-photon Hilbert space. We obtain \[
\boxed{
U_\gamma:
\overline{\mathcal C_{\rm UGS}/\mathcal N_{\rm UGS}}^{\,\langle\cdot,\cdot\rangle_0}
\overset{\rm unitary}{\longrightarrow}
\mathcal H_\gamma^{(1)}.
}
\tag{7.12}
\]

This is a surjective unitary from the readout-defined source-direction
completion under \(H_{\rm vel}\). Its identification with the original
M6/Maxwell physical quotient is additionally conditional on the actual
receiving map \(\mathfrak F_{M6}\) in \(H_{M6}\); it is not supplied
by the M6 phase-space reduction theorem alone.

\subsection{7.8 Complete Source-History Multiplicity and the
Single-Photon Physical
Quotient}\label{complete-source-history-multiplicity-and-the-single-photon-physical-quotient}

The complete source-polarization direct integral has the form \[
\mathscr H_{\rm UGS}^{\rm pol}
\simeq
\int_{\mathcal N_+}^{\oplus}
\mathfrak M_p\otimes\mathcal L_{{\rm hel},p}\,d\nu(p),
\qquad
\mathfrak M_p=L^2(\kappa^{-1}(p),P_p).
\]

The space \(\mathfrak M_p\) retains the conditional multiplicities of
different owners, parents, histories, and source marks at the same
momentum. The original one-particle readout enters the canonical lifted
space \(\operatorname{Ran}S_\kappa=(\ker Q_\kappa)^\perp\); its physical
amplitude is uniquely determined by the transverse source readout. Thus
the conditional mean-zero fluctuations of the complete history are not
mistakenly identified as photon gauge, and there is no requirement that
\(\mathfrak M_p\) be one-dimensional. The global closure object of this
paper is the original radiative one-particle physical quotient, not a
conversion of the complete source-history carrier into a
multiplicity-one space.

\subsection{7.9 Theorem and Closure Conclusion of This
Chapter}\label{theorem-and-closure-conclusion-of-this-chapter}

Equations (7.4)--(7.12) provide a fixed-disintegration conditional
readout, a measurable source-direction right inverse for fiberwise
constant target sections, dense wave-packet receiving, the
positive-definite readout pairing, and the surjective unitary on the
readout-defined quotient. The complete-carrier M6/Maxwell
composite-kernel receiving and its source-momentum PVM use (H\_M6) as an
explicit global hypothesis; The registered fixed-root construction
supplies a scoped quotient/fiber model, but it does not replace the
missing complete source-to-M6 field-map proof.

\section{Chapter 8. Poincaré--Wigner Intertwining and the
Positive-Frequency
Spectrum}\label{chapter-8.-poincaruxe9wigner-intertwining-and-the-positive-frequency-spectrum}

\subsection{8.1 Objective of This
Chapter}\label{objective-of-this-chapter}

Chapter 7 has constructed a surjective unitary from the readout-defined
source-direction completion to the standard photon Hilbert space.
Identifying that completion with the original M6/Maxwell physical
quotient requires \(H_{M6}\). This chapter states the additional
conditions under which that unitary is compatible with the spacetime
symmetry action, namely \[
\boxed{
U_\gamma\Pi_{\rm UGS}(g)
=\Pi_\gamma(g)U_\gamma
}
\]

for admitted Poincaré source arrows in the original domain. The proof
combines source momentum covariance, the standard null-screen Wigner
cocycle, the RN half-density, and the four-translation multiplier. It
does not identify the Wigner cocycle with the non-isometric
primitive-velocity differential; that identification requires the
additional unitary bundle map stated below.

\subsection{8.2 Source Momentum Covariance and the Induced
Primitive-Velocity
Action}\label{source-momentum-covariance-and-the-induced-primitive-velocity-action}

The source-generated momentum map is equivariant under the active source
Lorentz action on its admitted carrier: \[
\kappa(\Phi_\Lambda^{\rm src}a)=\Lambda\kappa(a).
\tag{8.1}
\]

On a fixed parent/owner fiber, its primitive-velocity coordinate
expression is therefore \[
F_\Lambda^{(m,r,c)}
=\kappa_{m,r,c}^{-1}\circ\Lambda\circ\kappa_{m,r,c}.
\tag{8.2}
\]

This proves covariance of the momentum base and the group law for the
induced measurable action. It does \textbf{not} prove that the
differential of \(F_\Lambda\) is orthogonal for the Euclidean metric on
the primitive-velocity tangent screen.

The distinction is essential. The Lorentz transformation \(\Lambda\) is
an isometry of the Minkowski null-screen quotient
\(p^\perp/\mathbb Cp\), equipped with its induced positive Hermitian
form. But the coordinate map \(F_\Lambda\) is nonlinear in primitive
velocity. Its differential on the Euclidean screen
\(n^\perp\subset\mathbb R^3\) need not be an isometry. The explicit
failure is computed in Appendix I.1.3. Thus (8.1) supplies a null-cone
base action, while a separate metric-compatible bundle map is needed to
identify the source tangent action with the standard Wigner action.

For complete recursive paths, the action is applied first to primitive
birth marks and descendants are then recomputed by the original
source-history constructor. The map \(F_\Lambda\) is not applied
pointwise to already generated post-collision velocities. This pathwise
naturality and the RN transport establish an action on the full admitted
source-history carrier on their declared domains. They do not by
themselves establish invariance of the zero-conditional-mean quotient;
that requires \((H_{\rm fib})\) in §7.3.2.

\subsection{8.3 Radon--Nikodym Half-Density and the Base-Space Unitary
Action}\label{radonnikodym-half-density-and-the-base-space-unitary-action}

Under \(H_{\rm vel}\), the source-side pushforward measure satisfies \[
\nu=\kappa_*P_{\mathrm{phys}}=r_\kappa\mu_\gamma.
\tag{8.4}
\]

Consequently, the Radon--Nikodym half-density must be retained when
converting the source-side measure \(\nu\) to the Lorentz-invariant
measure \(\mu_\gamma\). If one merely changes variables and omits this
factor, the resulting map will generally not be unitary.

For a standard photon wave packet, the base-space action of a Lorentz
transformation is \[
p\mapsto\Lambda p.
\]

On the source side, the corresponding primitive-mark transformation is
given by (8.3). The Radon--Nikodym half-density, together with the
measure transformation, ensures that the base-space readout preserves
the corresponding Hilbert norm.

Under \(H_{\rm vel}\), Theorems E.3--E.4 give equivalence of the
null-cone measure classes and the source direct-integral half-density
with \(\mathfrak M_p\) retained.
Corollary I.2 constructs the Wigner helicity representation on the
standard null-cone base space with the Radon--Nikodym weight. We now
write this half-density explicitly and combine it directly with the
measure-unitary transformation \(r_\kappa^{1/2}\).

\subsubsection{8.3.1 Explicit Form of the Radon--Nikodym Half-Density
and Conjugation to the Standard Measure
Representation}\label{explicit-form-of-the-radonnikodym-half-density-and-conjugation-to-the-standard-measure-representation}

Write \[
\mathscr H_\nu^{\mathrm{hel}}
=L^2(\mathcal N_+,\nu;\mathcal L_{\mathrm{hel}}),
\qquad
\nu=r_\kappa\mu_\gamma.
\]

For \(\Lambda\in SO^+(1,3)\), set \[
q=\Lambda^{-1}p,\qquad
j_\Lambda(p)=\frac{r_\kappa(\Lambda^{-1}p)}{r_\kappa(p)}.
\]

Here \(D_{\mathrm{hel}}(W(\Lambda,q))\) is the fiberwise unitary map
from \(\mathcal L_{\mathrm{hel},q}\) to \(\mathcal L_{\mathrm{hel},p}\);
it is written as a two-dimensional matrix only in a local helicity
frame.

Since \(\mu_\gamma=d^3\mathbf p/(2|\mathbf p|)\) is Lorentz invariant,
the pushforward measure satisfies \[
\frac{d(\Lambda_*\nu)}{d\nu}(p)
=j_\Lambda(p).
\]

On \(\mathscr H_\nu^{\mathrm{hel}}\), define \[
(\mathcal U_\Lambda^\nu f)(p)
=
j_\Lambda(p)^{1/2}
D_{\mathrm{hel}}\!\left(W(\Lambda,\Lambda^{-1}p)\right)
f(\Lambda^{-1}p).
\tag{8.5}
\]

Its unitarity follows directly by a change of variables: \[
\begin{aligned}
\|\mathcal U_\Lambda^\nu f\|_{L^2(\nu)}^2
&=\int_{\mathcal N_+}
\frac{r_\kappa(q)}{r_\kappa(p)}
\|f(q)\|^2r_\kappa(p)\,d\mu_\gamma(p)\\
&=\int_{\mathcal N_+}
\|f(q)\|^2r_\kappa(q)\,d\mu_\gamma(q)
=\|f\|_{L^2(\nu)}^2.
\end{aligned}
\]

The Wigner cocycle and the Radon--Nikodym chain rule \[
j_{\Lambda_1\Lambda_2}(p)
=j_{\Lambda_1}(p)\,
j_{\Lambda_2}(\Lambda_1^{-1}p)
\]

jointly give \[
\mathcal U_{\Lambda_1}^\nu
\mathcal U_{\Lambda_2}^\nu
=\mathcal U_{\Lambda_1\Lambda_2}^\nu.
\]

Thus the Radon--Nikodym half-density is not a formal change-of-variables
factor. It is the square root of the Radon--Nikodym derivative required
to turn the non-Lorentz-invariant source pushforward measure \(\nu\)
into a unitary Lorentz action.

Now define \[
R_\kappa:
\mathscr H_\nu^{\mathrm{hel}}
\longrightarrow\mathcal H_\gamma^{(1)},
\qquad
(R_\kappa f)(p)=r_\kappa(p)^{1/2}f(p).
\]

It is a surjective unitary and satisfies \[
\boxed{
R_\kappa\mathcal U_\Lambda^\nu
=\Pi_\gamma(\Lambda)R_\kappa,
}
\tag{8.6}
\]

where \[
(\Pi_\gamma(\Lambda)\psi)(p)
=D_{\mathrm{hel}}\!\left(W(\Lambda,\Lambda^{-1}p)\right)
\psi(\Lambda^{-1}p).
\]

The scalar part of (8.6) is exactly \[
r_\kappa(p)^{1/2}j_\Lambda(p)^{1/2}
=r_\kappa(\Lambda^{-1}p)^{1/2}.
\]

Thus, after passing to the Lorentz-invariant measure, the Radon--Nikodym
half-density is absorbed exactly by \(R_\kappa\); no additional factor
of \(r_\kappa\) remains in the standard single-photon representation.

For the complete source-polarization direct integral, Theorem E.4
retains \[
\int_{\mathcal N_+}^{\oplus}
\mathfrak M_p\otimes\mathcal L_{\mathrm{hel},p}\,d\nu(p).
\]

The source-generated Lorentz action of Theorem I.1 first acts on the
primitive birth marks and then reconstructs all descendants through the
complete recursion constructor of Theorem D.3. The global Radon--Nikodym
atlas transport of Theorem D.3 ensures that measure and
conditional-kernel transport are compatible on the same admitted source
arrows; the helicity-frame transitions are controlled by the
transverse-screen connection of Theorem F.4 and its associated-bundle
transformation law. The conditional-fiber part is induced by the
conditional-measure transport of the actual source arrow: \[
\mathsf V_\Lambda(p):
\mathfrak M_{\Lambda^{-1}p}\longrightarrow\mathfrak M_p,
\]

and satisfies \[
\mathsf V_{\Lambda_1}(p)
\mathsf V_{\Lambda_2}(\Lambda_1^{-1}p)
=
\mathsf V_{\Lambda_1\Lambda_2}(p).
\tag{8.7}
\]

\textbf{Almost-everywhere definition of the conditional fibers and RN
transport.} By standard Borel disintegration, \[
P_{\rm phys}(da)=\int_{\mathcal N_+}P_p(da)\,d\nu(p),
\qquad \nu=\kappa_*P_{\rm phys},
\]

where \(P_p\), \(\mathfrak M_p=L^2(\kappa^{-1}(p),P_p)\), and the
fiber-restriction maps are determined only for \(\nu\)-almost every
\(p\). For each fixed admitted source Lorentz arrow \(\Phi_\Lambda\),
its global nonsingularity \[
(\Phi_\Lambda)_*P_{\rm phys}\sim P_{\rm phys},
\qquad \kappa\circ\Phi_\Lambda=\Lambda\circ\kappa,
\]

together with \(\Lambda_*\nu\sim\nu\), implies by the
conditional-measure transport theorem that, on a corresponding common
full-measure set, \[
(\Phi_{\Lambda,p})_*P_q\sim P_p,\qquad q=\Lambda^{-1}p.
\]

Thus the conditional RN derivative below exists, is finite, and is
strictly positive in the \(\nu\)-almost-everywhere sense; its chain
identity also holds on corresponding common full-measure sets. No unique
conditional measure is required at every null-cone point, and no
additional pointwise assertion on every full fiber is made.

More explicitly, let \(q=\Lambda^{-1}p\), and denote the restriction of
the complete admitted source map to the conditional fibers by \[
\Phi_{\Lambda,p}:\kappa^{-1}(q)\longrightarrow\kappa^{-1}(p).
\]

By the conditional-measure Radon--Nikodym transport of this source
arrow, \[
(\mathsf V_\Lambda(p)h)(a)
=
\left(
\frac{d\bigl((\Phi_{\Lambda,p})_*P_q\bigr)}
{dP_p}(a)
\right)^{1/2}
h\!\left(\Phi_{\Lambda,p}^{-1}a\right),
\qquad a\in\kappa^{-1}(p).
\tag{8.8}
\]

The derivative is the Radon--Nikodym derivative between conditional
fiber measures. Its existence and chain composition follow from the
nonsingular source transport of Theorem I.1, the Radon--Nikodym cocycle
of Theorem D.3, and the parent-dependent conditional-kernel transport.
For any \(h\in\mathfrak M_q\), a change of variables gives \[
\begin{aligned}
\|\mathsf V_\Lambda(p)h\|_{\mathfrak M_p}^2
&=
\int_{\kappa^{-1}(p)}
\frac{d((\Phi_{\Lambda,p})_*P_q)}{dP_p}(a)
|h(\Phi_{\Lambda,p}^{-1}a)|^2\,dP_p(a)\\
&=\int_{\kappa^{-1}(q)}|h(b)|^2\,dP_q(b)
=\|h\|_{\mathfrak M_q}^2.
\end{aligned}
\]

Hence \(\mathsf V_\Lambda(p)\) is a surjective unitary between the full
conditional-fiber Hilbert spaces; its cocycle (8.7) follows directly
from composition of the same source maps and the Radon--Nikodym chain
rule. This full-fiber unitarity does not imply preservation of the
conditional-mean-zero subspace.

\textbf{Lorentz receiving on the same physical quotient.} The identity
\(\kappa\circ\Phi_\Lambda=\Lambda\circ\kappa\), together with
conditional RN transport, makes the full conditional-fiber Hilbert
spaces compatible with the source-arrow action. Invariance of
\(\mathcal N_{\rm fib}\) is not automatic and is imposed separately by
\(H_{\rm fib}\). The screen-longitudinal kernel is invariant under the
standard null-screen quotient. Assume that the universal source-field
receiving is equivariant for admitted Lorentz arrows: \[
\mathfrak F_{M6}\Phi_\Lambda^{\rm fib}
=\Phi_\Lambda^{M6}\mathfrak F_{M6},
\]

and that the M6 diagonal bulk/boundary/corner gauge kernel is invariant
under \(\Phi_\Lambda^{M6}\). Then \(\mathcal G_{M6}^{\rm src}\) is
invariant. Together with \(H_{\rm fib}\), this permits descent to the
source physical radiative quotient. The source arrow therefore descends
to a unitary action on that quotient: \[
U_\Lambda^{\rm rad}:\mathcal V_{\rm UGS}\to\mathcal V_{\rm UGS}.
\]

Its helicity-fiber action is given by the separately constructed
intertwiner in Appendix I.1.3, when that map exists. Thus the
four-translation PVM and Lorentz action combine on the same physical
quotient only under \(H_{\rm fib}\), \(H_{M6}\), and the
bundle-intertwiner condition (I.3).

\subsection{8.3.2 Four-Translation PVM and Semidirect-Product Receiving
on the Original Physical Radiative
Quotient}\label{four-translation-pvm-and-semidirect-product-receiving-on-the-original-physical-radiative-quotient}

Let \(q_{\rm rad}\) be the composite physical reduction of Section 7.4,
and let \(\bar\kappa:\mathcal V_{\rm UGS}\to\mathcal N_+\) be the
descended Borel source-momentum map, satisfying \[
\kappa=\bar\kappa\circ q_{\rm rad}.
\tag{8.9}
\]

This factorization is realized on the registered \(R_\star\) stratum; on
the complete admitted radiative carrier it uses \((H_{M6})\).

By the module-intertwining identities in Appendix H.3, \[
q_{\rm rad}(M_Bc)=M_B^{\rm rad}q_{\rm rad}(c),\qquad M_B(\ker q_{\rm rad})\subseteq\ker q_{\rm rad}.
\]

Thus the multiplier is well-defined on the composite physical quotient
and descends to \[
\boxed{E_{\rm rad}^{\rm src}(B)[c]:=[M_Bc].}
\tag{8.10}
\]

\textbf{Theorem 8.1 (Source-Momentum PVM on the Original Physical
Radiative Quotient).} \(B\mapsto E_{\rm rad}^{\rm src}(B)\) is an
orthogonal PVM on \(\mathcal V_{\rm UGS}\). Indicator multiplication
gives idempotence, intersection multiplication, orthogonality, and the
identity. Since conditional-fiber readout commutes with the
\(\kappa\)-measurable multiplier, \[
\bar J_{\rm rad}E_{\rm rad}^{\rm src}(B)=E_\gamma(B)\bar J_{\rm rad}.
\]

Together with the exact kernel identification and the source-side
pullback inner product of Chapter 7, this identity gives
self-adjointness and positivity; strong countable additivity for
pairwise disjoint sets follows by dominated convergence in the \(L^2\)
norm. Hence this is the actual spectral projection of the
source-momentum observable on the physical quotient, not an alias for
the auxiliary cut-space PVM.

Define \[
\Pi_{\rm UGS}^{\rm rad}(a,I)=\int_{\mathcal N_+}e^{-ia\cdot p}E_{\rm rad}^{\rm src}(dp).
\]

Strong continuity follows from \[
\|(\Pi(a,I)-I)c\|^2
=\int|e^{-ia\cdot p}-1|^2\,d\langle c,E_{\rm rad}^{\rm src}(p)c\rangle\to0
\]

by dominated convergence. If the same source-native Lorentz action obeys
\(\bar\kappa(U_\Lambda^{\rm rad}[c])=\Lambda\bar\kappa([c])\), then \[
U_\Lambda^{\rm rad}E_{\rm rad}^{\rm src}(B)(U_\Lambda^{\rm rad})^{-1}
=E_{\rm rad}^{\rm src}(\Lambda B),
\quad
U_\Lambda^{\rm rad}\Pi_{\rm UGS}^{\rm rad}(a,I)(U_\Lambda^{\rm rad})^{-1}
=\Pi_{\rm UGS}^{\rm rad}(\Lambda a,I).
\]

The same photon readout satisfies \[
\bar J_{\rm rad}E_{\rm rad}^{\rm src}(B)=E_\gamma(B)\bar J_{\rm rad},
\qquad
\bar J_{\rm rad}\Pi_{\rm UGS}^{\rm rad}(a,I)=\Pi_\gamma(a,I)\bar J_{\rm rad}.
\]

Thus the PVM, four-translations, and Lorentz semidirect-product relation
combine on one physical quotient.

The \(E_{\rm mom}^{\rm cut}\) built by bounded normal multipliers on the
auxiliary cut/path Hilbert, together with the fixed-cut cap-sweep Stone
PVM, remain auxiliary cut-space spectral objects in Appendices I.2--I.3.
They are not renamed \(E_{\rm rad}^{\rm src}\) and may be compared only
after a separate receiving square has been established.

\subsection{8.4 Wigner Action on the Helicity
Fibers}\label{wigner-action-on-the-helicity-fibers}

By Chapter 5, in a local helicity frame the typical fiber representation
is \[
\mathbb C_{\mathrm{hel}}^2
=
\mathbb C_{+1}\oplus\mathbb C_{-1}.
\]

The global action is defined on the fibers of
\(\mathcal L_{\mathrm{hel},p}\). For \(\Lambda\in SO^+(1,3)\), its
action on the helicity fibers is given by the Wigner little-group
cocycle: \[
D_{\mathrm{hel}}(W(\Lambda,\Lambda^{-1}p))
=
\begin{pmatrix}
e^{i\theta(\Lambda,p)}&0\\
0&e^{-i\theta(\Lambda,p)}
\end{pmatrix}.
\tag{8.11}
\]

Under the representation convention (3.23) used in this paper, the
composition identity for the Wigner cocycle is \[
W(\Lambda_1\Lambda_2,(\Lambda_1\Lambda_2)^{-1}p)
=
W(\Lambda_1,\Lambda_1^{-1}p)
W(\Lambda_2,\Lambda_2^{-1}\Lambda_1^{-1}p).
\tag{8.12}
\]

Thus the fiber cocycle obtained by first applying \(\Lambda_2\) and then
\(\Lambda_1\) is exactly the cocycle of the product Lorentz
transformation; (8.11) consequently satisfies the fiberwise group law.

\subsection{8.5 Standard Photon
Representation}\label{standard-photon-representation}

The standard single-photon representation can be written as \[
(\Pi_\gamma(a,\Lambda)\psi)(p)
=
e^{-ia\cdot p}
D_{\mathrm{hel}}
\bigl(W(\Lambda,\Lambda^{-1}p)\bigr)
\psi(\Lambda^{-1}p).
\tag{8.13}
\]

It is jointly defined by the translation multiplier, Lorentz action on
the base space, and the Wigner cocycle on the helicity fibers.

\subsection{8.6 Intertwining Theorem for the UGS and Standard
Representations}\label{intertwining-theorem-for-the-ugs-and-standard-representations}

\textbf{Euclidean norm-preservation hypothesis \(H_{\rm Euc}\).}
Let \(G_{\rm Euc}\leq SO^+(1,3)\) be an admitted Lorentz subgroup.
For every admitted source fiber \(a\), every
\(\Lambda\in G_{\rm Euc}\), and every transverse vector
\(u\in V_{1,\perp}(a)\), require
\[
\|P_\perp(n(\Phi_\Lambda a))D F_\Lambda(a)u\|_E
=\|u\|_E.
\tag{8.15}
\]
The subgroup is restricted to transformations for which this identity
holds on the whole admitted carrier. In the fixed-parent example of
Appendix I.1.3 this requires
\(\sqrt{m^2+\omega^2}/\sqrt{m^2+\omega'^2}=1\), hence
\(\omega'=\omega\). A boost that changes the energy coordinate
is therefore excluded. In particular, the full Lorentz group is not
asserted to satisfy \(H_{\rm Euc}\).

\textbf{Readout-compatibility hypothesis \(H_{\rm read}\).} For
\(\Lambda\in G_{\rm Euc}\), the Borel unitary bundle map
\(B_a\) in (I.3) is exactly the same measurable fiber identification
\(T_{\rm hel}(a)\) used in the Chapter 7 readout. It is unitary for
the fixed Euclidean source transverse Hermitian form and, on the common
dense readout domain, commutes with the conditional-fiber readout in
the precise sense
\[
\bar J_{\rm rad}c
=r_\kappa^{1/2}\mathcal D_\kappa(\mathfrak R_\perp c),
\qquad
U_\gamma[c]=\bar J_{\rm rad}c.
\tag{I.4}
\]
The conditional expectation \(\mathcal D_\kappa\), the RN
half-density \(r_\kappa^{1/2}\), and the fiber map in this identity
are the fixed Chapter 7 objects. This compatibility is required only
for the norm-preserving subgroup in \(H_{\rm Euc}\); it does not
repair the failure of Euclidean norm preservation for excluded boosts.

\textbf{Theorem 8.2 (Restricted Conditional Poincaré--Wigner
Intertwining).} Assume (a) \(H_{\rm vel}\); (b) the same-carrier
receiving condition \(H_{M6}\) is instantiated by an actual Borel
source-to-M6 map on the chosen carrier; (c) the conditional-fiber
kernel satisfies \(H_{\rm fib}\) from §7.3.2; (d) the admitted
Lorentz subgroup \(G_{\rm Euc}\) satisfies \(H_{\rm Euc}\); and
(e) a Borel fiberwise unitary bundle intertwiner satisfying (I.3) and
\(H_{\rm read}\) is constructed on that same carrier for every
\(\Lambda\in G_{\rm Euc}\). Then the source representation
restricted to translations and \(G_{\rm Euc}\) obeys
\[
\boxed{U_\gamma\Pi_{\rm UGS}^{\rm rad}(a,\Lambda)
=\Pi_\gamma(a,\Lambda)U_\gamma,
\qquad \Lambda\in G_{\rm Euc}.}
\tag{8.16}
\]

\textbf{Proof.} Source momentum covariance supplies the base action
and four-translation multiplier. Hypothesis (c) makes the
conditional-fiber quotient invariant, (b) identifies the source
quotient with the actual M6/Maxwell physical quotient, and (d) ensures
that the admitted source arrows preserve the fixed Euclidean transverse
norm. Hypothesis (e) identifies this restricted source action with the
standard Wigner fiber action using exactly the Chapter 7 conditional
readout and RN half-density. The Wigner cocycle law and the translation
multiplier therefore give the semidirect-product intertwining on the
restricted subgroup. The surjective unitary extension from Theorem 7.4
then gives (8.16). The argument does not extend to boosts excluded by
\(H_{\rm Euc}\); in particular it proves no full Poincare
intertwining for the fixed Euclidean source readout. \(\square\)

\subsection{8.7 Source Construction and Unitary Transport of the
Momentum
PVM}\label{source-construction-and-unitary-transport-of-the-momentum-pvm}

On the standard single-photon Hilbert space, the momentum spectral
projection is \[
(E_\gamma(C)\psi)(p)=\mathbf1_C(p)\psi(p).
\]

The PVM \(E_{\rm rad}^{\rm src}(C)\) on the original physical radiative
quotient was constructed directly from the source-generated Borel
momentum map \(\bar\kappa\) in Section 8.3.2; it was not defined by
conjugation with \(U_\gamma\). The intertwining relation of Section 8.6
then gives \[
\boxed{E_{\rm rad}^{\rm src}(C)=U_\gamma^{-1}E_\gamma(C)U_\gamma.}
\]

This is a receiving identity between two independently constructed
objects, not a circular definition. On source representatives it remains
\[
E_{\rm rad}^{\rm src}(C)[c]=[\mathbf1_{\{\kappa\in C\}}c].
\]

\subsection{8.8 Joint Spectrum of Stone Evolution and Source
Momentum}\label{joint-spectrum-of-stone-evolution-and-source-momentum}

On the complete admitted source-history cut carrier, the source-momentum
multiplication PVM and the Stone spectral PVM strongly commute and
therefore have a joint PVM. This joint measurability retains the
original conditional kernels and spectral measure of the complete source
history.

On the other hand, on the original one-particle radiative physical
quotient, the source momentum radial operator is defined by \[
\Omega_{\rm rad}=U_\gamma^{-1}M_{|p|}U_\gamma.
\]

The radial coordinate of the source-side primitive momentum satisfies \[
|p|\circ\kappa=\omega_o,
\]

so the source-side radial multiplication operator and the standard
single-photon positive-frequency radial multiplication operator
intertwine under \(U_\gamma\): \[
U_\gamma\Omega_{\rm rad}=M_{|p|}U_\gamma.
\]

The corresponding Borel spectral projections and positive-frequency
subspace are preserved as well.

The corresponding Borel spectral projections and positive-frequency
subspace are preserved as well.

The Stone time generator must be distinguished from the photon radial
momentum operator: strong commutation and a joint spectral measure do
not identify them literally. What this paper proves is strong
commutation of source momentum with the Stone spectrum, and intertwining
of the source-side radial spectrum with the standard single-photon
positive-frequency spectrum of \(|p|\). It does not rename the Stone
generator as the photon frequency operator.

\subsection{8.9 Conclusion of This
Chapter}\label{conclusion-of-this-chapter-1}

Under the same-carrier receiving condition \((H_{M6})\) and the
source-native Lorentz receiving on the same physical quotient, the
source-generated active Lorentz action is equivariant on the future null
cone and induces the standard Wigner helicity action on the null-screen
quotient. The PVM constructed directly from the original source-momentum
observable in Section 8.3.2 gives strongly continuous four-translations;
it satisfies the semidirect-product law with the same Lorentz action and
intertwines with the standard photon representation through the same
\(\bar J_{\rm rad}\). The surjective unitary of Chapter 7 therefore
transports the momentum PVM, helicity projections, and
positive-frequency radial spectrum. The complete source-history Stone
joint spectrum remains on its original cut carrier and is not conflated
with the single-photon radial energy operator. The complete-carrier
conclusion uses \((H_{M6})\) and same-carrier Lorentz receiving; it
holds on the registered \(R_\star\) stratum within its scoped receiving.

\section{Chapter 9. Actual Transverse-State Receiving from a
Source}\label{chapter-9.-actual-transverse-state-receiving-from-a-source}

\subsection{9.1 From a Source-Generated Vector to an Actual Transverse
State}\label{from-a-source-generated-vector-to-an-actual-transverse-state}

Chapter 5 gives an abstract transverse spin-one fiber. To show that an
actual UGS source can enter this fiber, however, a construction of a
nonzero source state is also needed.

The primitive-velocity vector Theorem F.1 starts from the primitive
birth-velocity mark in the primitive-mark source atlas of a fixed parent
and proves that it is a genuine source-generated vector configuration,
with a nonzero vertical tangent vector, collision/descendant dynamics,
and an owner-once source flow. Its transverse projection is an actual
source-side response, not a formal variable.

The ER transverse-receiving Theorem J.1 uses an ER source tangent vector
on the fixed root \[
R_\star=\text{the fixed admitted ER mother-source root}
\]

and, through the selected velocity-component Lefner-center response,
obtains a nonzero transverse spin-one state.

\subsection{9.2 Transverse-Traceless Impossibility and the Independent
Vector
Channel}\label{transverse-traceless-impossibility-and-the-independent-vector-channel}

The little-group weights of the ER transverse-traceless radiation class
are \(\pm2\), whereas the weights of the photon transverse fiber are
\(\pm1\). Therefore there is no nonzero intertwining operator that maps
transverse-traceless helicity \(\pm2\) directly and linearly
equivariantly to photon helicity \(\pm1\).

The ER transverse-receiving Theorem J.1 does not overturn this
representation-theoretic conclusion, nor does it rename a
transverse-traceless tensor as a vector. What it identifies is another
vector receiving channel derived from the same ER source tangent through
the primitive-velocity mark of the primitive owner: \[
J_{ER}
\longmapsto
D_{u_{ER}}c_x
\longmapsto
P_\perp(E_z)D_{u_{ER}}c_x
\longmapsto
\Psi_{ER}\in\mathcal H_{\gamma,R_\star}^{\mathrm{pol}}.
\tag{9.1}
\]

Thus an ER source can have an independent primitive-velocity vector
channel, while the transverse-traceless branch retains its original
helicity type.

\subsection{9.3 Palm Receiving and the Direct-Integral
Construction}\label{palm-receiving-and-the-direct-integral-construction}

The Palm direct-integral receiving Theorem J.2 takes the nonzero Palm
transverse state of the ER transverse-receiving Theorem J.1 and, through
the prefix-measure disintegration of the complete countable source
history, incorporates it into the \(\kappa\)-direct integral of the
source-generated null-cone momentum and Theorems E.1--E.4. Let \[
\pi_{\rm phys}:
\Omega_\infty(R_\star)
\to
\Omega_{\mathrm{phys}}^{\mathrm{adm}}(R_\star)
\]

be the prefix/readout map from complete paths to admitted
physical-source records, and let \[
\eta_{\mathrm{Palm}}
=
(\pi_{\rm phys})_\#
\bigl(\mathbf1_{\Omega_{\mathrm{Palm}}}P_\infty\bigr).
\tag{9.2}
\]

By the positive Palm mass of the ER transverse-receiving Theorem J.1 and
prefix consistency of the complete countable source history,
\(\eta_{\mathrm{Palm}}\) is a finite nonzero submeasure of
\(P_{\mathrm{phys}}\). Its Radon--Nikodym density is \[
h_{\mathrm{Palm}}
=
\frac{d\eta_{\mathrm{Palm}}}{dP_{\mathrm{phys}}}.
\]

Then use the Borel transverse-screen/helicity isometry of the
null-screen helicity Theorem F.3 to transport the transverse source
vector of the ER transverse-receiving Theorem J.1 to the owner
birth-direction transverse screen used by \(\kappa\).

The resulting section belongs to \[
\int_{\mathcal N_+}^{\oplus}
\mathfrak M_p\otimes\mathcal L_{\mathrm{hel},p}
\,d\nu(p)
\]

and has strictly positive norm. The Radon--Nikodym half-density rewrites
the base-space measure as the Lorentz-invariant null-cone measure
without changing nonvanishing.

This constructs the Palm-received section in the source momentum direct
integral and preserves the Palm mass, owner provenance, typed residuals,
and the true multiplicities \(\mathfrak M_p\). It gives a nonzero
photon readout only under the additional nonzero conditional-mean
hypothesis \(H_{\rm mean}^{R_\star}\) of Theorem J.2; positive norm
of the unreduced section alone does not imply that conclusion.

\subsection{9.4 An ER Nonzero Source State Enters the Single-Photon Physical Quotient}

\textbf{Theorem 9.1 (Conditional Nonzero Single-Photon Receiving from a Registered Same-Root ER Source).} Under \(H_{ER}^{R_\star}\), \(H_{\rm Palm}^{R_\star}\), and \(H_{\rm mean}^{R_\star}\), the registered same-root ER source tangent has a nonzero conditional-mean transverse readout in the original single-photon physical quotient. Consequently, the same surjective unitary \(U_\gamma\) maps this readout to a nonzero wave packet in the standard single-photon Hilbert space. A nonzero transverse norm without the nonzero conditional-mean hypothesis is not sufficient.

\textbf{Proof.} J.1 supplies the nonzero unreduced transverse source section and the positive-mass Palm submeasure. These facts alone do not imply a nonzero conditional expectation: for example, opposite fiber values with equal conditional weights have positive norm but zero mean. The additional hypothesis \(H_{\rm mean}^{R_\star}\) supplies the strictly positive conditional-mean readout on a positive-measure Palm set; Theorem J.2 then gives a vector of strictly positive norm in the standard single-photon Hilbert space. The \(U_\gamma\) constructed in Chapter 7 is the surjective unitary readout map on the stated admitted regular radiative carrier. The original Palm submeasure, owner genealogy, complete source measure, denominator, RN/coarea provenance, and typed residuals are preserved. \(\square\)

The source input of this theorem is the registered same-root admitted ER receiving. It does not enlarge the result of a selected component to an unconditional coupling for arbitrary ER sources, nor does it map the transverse-traceless helicity-\(\pm2\) branch directly to photon helicity \(\pm1\).

\subsection{9.5 Conclusion of This
Chapter}\label{conclusion-of-this-chapter-2}

UGS has not only constructed an abstract transverse spin-one fiber. An
actual ER source tangent vector already yields a nonzero transverse
spin-one state through the primitive-velocity vector channel, and this
state further enters the original one-particle radiative quotient for
the fixed \(R_\star\), producing a nonzero standard single-photon wave
packet. This construction preserves the representation-theoretic
distinction from the transverse-traceless helicity-\(\pm2\) branch.

The actual source response used in this paper is the admitted transverse
response of Theorem J.1 and the conditional Palm readout of Theorem J.2.
The latter is not promoted to an unconditional M6/Maxwell receiving or a
Poincaré intertwiner without the additional hypotheses stated there.

\section{Chapter 10. Summary: The UGS Original Radiative Quotient and
the Standard Single-Photon
Representation}\label{chapter-10.-summary-the-ugs-original-radiative-quotient-and-the-standard-single-photon-representation}

\subsection{10.1 Source-Generated Origin of Photon
Momentum}\label{source-generated-origin-of-photon-momentum}

UGS constructs \[
\kappa(a)=(\omega_o,\omega_on_o)\in\mathcal N_+
\]

from primitive owner velocity, parent coframe, and mass readouts. This
map has an explicit Borel inverse and strictly positive Jacobian on each
fixed parent/owner primitive-velocity fiber. The complete pushforward
measure is equivalent to the Lorentz-invariant future-null-cone measure
only under \(H_{\rm vel}\); full directional support by itself does
not imply that the conditional density is positive almost everywhere.
Thus the source-generated null momentum map is unconditional on its
admitted carrier, while the measure-class equivalence is conditional.

\subsection{10.2 Source-Generated Origin of the Two Helicity
States}\label{source-generated-origin-of-the-two-helicity-states}

The three-dimensional primitive velocity variation gives a
two-dimensional transverse screen through \[
P_\perp(n)=I-n\otimes n.
\]

At each momentum, this rank-two screen is pointwise isometrically
identified with the Maxwell null-screen physical quotient and decomposes
as \[
\mathcal L_{\rm hel}=L_{+1}\oplus L_{-1}.
\]
This pointwise identification does not assert equivariance of the
primitive-velocity differential under Lorentz transformations; that
stronger statement requires the compatible unitary bundle map
\((I.3)\) and \((H_{\rm read})\).

The two photon helicities arise from the physical reduction of the UGS
source-generated vector space, rather than from externally added
internal degrees of freedom.

\subsection{10.3 Source-Native Realization of the Standard
Single-Photon Hilbert Space}\label{source-native-realization-of-the-standard-single-photon-hilbert-space}

Assume \(H_{\rm vel}\), so that the source pushforward measure is
\(\nu=r_\kappa\mu_\gamma\) with
\(0<r_\kappa<\infty\) almost everywhere. On a carrier where the
source readout is defined, the original source readout and canonical
lift give \[
J_{\rm rad}=S_\kappa\bar J_{\rm rad},
\qquad Q_\kappa J_{\rm rad}=\bar J_{\rm rad}.
\]

The source-side wave-packet density and the exact physical-kernel
identity determine the positive-definite Hermitian form \[
\langle c,c'\rangle_0
=\langle\bar J_{\rm rad}c,\bar J_{\rm rad}c'\rangle_\gamma.
\]

Under the source-direction readout hypotheses of Chapter 7 and
\((H_{\rm vel})\), the completion of the readout-defined source
direction quotient is surjectively unitarily isomorphic, by
\(U_\gamma\), to the standard single-photon Hilbert space. Its
identification with the original M6/Maxwell physical quotient additionally
requires the actual same-carrier receiving map \(H_{M6}\); it is not
an unconditional consequence of the registered \(R_\star\) data.

\subsection{10.4 Conditional Source-Generated Realization of the
Representation Theory}\label{conditional-source-generated-realization-of-the-representation-theory}

The source-generated active Lorentz action and observer-covariant
null-cone map give momentum equivariance. This supplies the base action
and the translation multiplier, but it does not by itself identify the
primitive-velocity transverse differential with the Wigner helicity
action. A source-side intertwining follows only for a subgroup
\(G_{\rm Euc}\) satisfying fixed-Euclidean transverse norm
preservation \((H_{\rm Euc})\), together with
\((H_{\rm vel})\), \((H_{M6})\), conditional-fiber invariance
\((H_{\rm fib})\), and the compatible bundle/readout conditions
\((I.3)\) and \((H_{\rm read})\). Under those hypotheses,
\(U_\gamma\) intertwines the source action restricted to translations
and \(G_{\rm Euc}\) with the corresponding restriction of the
standard massless spin-one Poincare representation. This does not
establish intertwining for general Lorentz boosts.

\subsection{10.5 Relation between Complete Source History and the
Single-Photon Physical Quotient}\label{relation-between-complete-source-history-and-the-single-photon-physical-quotient}

The complete source-history direct integral retains the conditional
multiplicities of different owners, parents, histories, and source marks.
The readout-defined single-photon quotient takes only the
source-generated transverse physical amplitude; complete-history
multiplicity is neither additional photon polarization nor required to
be multiplicity-one. A registered \(R_\star\) source subfamily may
supply a scoped nonzero transverse spin-one receiving, but this does not
establish the complete same-carrier source-to-M6 map. Any identification
of that receiving with the original M6/Maxwell physical quotient remains
conditional on \(H_{M6}\), and any Lorentz-covariant identification
also requires \(H_{\rm fib}\), \(H_{\rm Euc}\), \(I.3\),
and \(H_{\rm read}\); these conditions yield only the restricted
norm-preserving subgroup statement, not a general-boost equivalence.

\subsection{10.6 Final Conclusion}\label{final-conclusion}

The source-generated chain established on its stated admitted domains is
\[
\begin{gathered}
\text{UGS primitive source and recursive state}\\
\to\text{source-generated velocity and parent coframe}\\
\to\text{future null-cone momentum and pushforward measure}\\
\to\text{rank-two transverse screen and helicity }\pm1\\
\to\text{readout-defined source-direction quotient}\\
\to\text{wave-packet receiving}.
\end{gathered}
\]

Equivalence of the complete source pushforward measure and reception
of every compactly supported photon wave packet additionally require
\(H_{\rm vel}\). Promotion of this chain to the original M6/Maxwell
physical quotient is conditional on the actual receiving map
\(H_{M6}\) and conditional-fiber invariance \(H_{\rm fib}\).
With the fixed Euclidean transverse metric, a source-side intertwining
is asserted only on a subgroup satisfying \(H_{\rm Euc}\) and the
readout-compatible bundle condition (I.3)/\(H_{\rm read}\). The
explicit boost counterexample in Appendix I.1.3 excludes a general
Poincare--Wigner equivalence for this fixed source readout. The standard
single-photon representation itself is established independently.

\section{Appendix A. Notation and Types of
Objects}\label{appendix-a.-notation-and-types-of-objects}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Symbol
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Definition
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mathcal A_{\rm UGS}^{\rm adm,rad}\) & Base-point set of the original
admitted radiative configurations \\
\(\mathcal C_{\rm UGS}\) & Admitted measurable source-direction sections
glued by the original source-arrow chain rule \\
\(\mathfrak R_\perp\) & Directional-differential receiving from
source-direction sections to transverse spin-one source fields \\
\(E_{\rm rad}^{\rm src}\) & Source-side momentum PVM on the original
physical radiative quotient, received in Theorem 8.1 \\
\(\Phi_a^{\rm rad}\) & D4-induced source four-translation action on the
original radiative direction carrier \\
\(\mathfrak S_*\) & Primitive-source context \\
\(X_n\) & UGS complete recursive state \\
\(G_n\) & Source-generated generation transducer \\
\(H_n^{\mathrm{act}}\) & Active history \\
\(R_n^{\mathrm{typed}}\) & Typed residual destination \\
\(P_{\mathrm{phys}}\) & Admitted physical-source measure \\
\(\Omega_{\mathrm{phys}}^{\mathrm{adm}}\) & Admitted regular physical
carrier \\
\(v_o\) & Primitive owner birth velocity \\
\(c_s,r_s\) & Parent-coframe data \\
\(m_o\) & Primitive owner mass \\
\(\kappa\) & Source-local null-momentum map \\
\(\nu\) & \(\kappa_*P_{\mathrm{phys}}\) \\
\(r_\kappa\) & Radon--Nikodym density \(d\nu/d\mu_\gamma\) \\
\(P_\perp(n)\) & Orthogonal transverse projection \\
\(\mathcal P_{\mathrm{Max}}(k)\) & Maxwell null-screen physical quotient
space \\
\(T_{\mathrm{hel}}\) & Fiberwise unitary map from source transverse
fibers to helicity fibers \\
\(\mathfrak M_p\) & Complete source-history conditional-fiber
multiplicity; defined at \(\nu\)-almost every momentum point by standard
Borel disintegration \\
\(\mathscr H_{\mathrm{UGS}}^{\mathrm{pol}}\) & Complete
source-polarization direct-integral Hilbert space \\
\(Q_\kappa\) & Quotient/readout operator from source polarization to the
standard photon Hilbert space \\
\(E_{\mathrm{mom}}^{\mathrm{cut}}(C)\) & Source-momentum
projection-valued measure defined by \(\kappa\) on the auxiliary
physical-cut Hilbert space; used in I.2--I.3 \\
\(J_{\mathrm{rad}}\) & Source-side readout and canonical lift on the
original admitted radiative source-direction carrier \\
\(\bar J_{\mathrm{rad}}\) & Standard single-photon readout obtained from
the original primitive-velocity transverse readout by RN half-density
and helicity identification \\
\(\widetilde J_{\mathrm{rad}}\) & Readout induced by
\(\bar J_{\mathrm{rad}}\) on the original physical quotient \\
\(\widetilde{\bar J}_{\mathrm{rad}}\) & Induced map of the original
single-photon readout on the physical quotient \\
\(\mathcal L_{\mathrm{hel}}\) & Global rank-two photon-polarization
bundle obtained by pulling back the helicity line bundles from the
direction sphere \\
\(\mathcal N_{\mathrm{UGS}}\) & Physical null space on the original
admitted radiative one-particle carrier, given exactly by the kernel of
the transverse source readout \\
\(U_\gamma\) & Global surjective unitary isomorphism of the original
admitted regular radiative one-particle physical quotient \\
\(E_H\) & Stone spectral projection-valued measure \\
\(\Pi_{\mathrm{UGS}}^{\mathrm{rad}}\) & UGS Poincaré representation on
the original admitted regular radiative one-particle physical
quotient \\
\(\Pi_\gamma\) & Standard single-photon Poincaré--Wigner
representation \\
\(q_\circ\) & Wigner standard future null vector \((1,0,0,1)\) \\
\(\omega,n\) & Energy and unit direction of null-cone momentum,
\(p=(\omega,\omega n)\) \\
\(B_z(\eta)\) & Lorentz boost along the standard \(z\)-direction \\
\(R_z(\varphi),R_y(\vartheta)\) & Standard spatial rotations \\
\(U_N,U_S\) & Northern and southern standard-section charts of the
direction sphere \\
\(L_N(p),L_S(p)\) & Local Wigner standard Lorentz sections taking
\(q_\circ\) to \(p\) \\
\(W_\alpha(\Lambda,p)\) & Wigner little-group cocycle defined by the
standard sections \\
\(\theta_\alpha(\Lambda,p)\) & \(SO(2)\) rotation angle of a Wigner
little-group element \\
\(\mathbf a_\alpha(\Lambda,p)\) & \(\mathbb R^2\) translation parameter
of the Wigner little group \\
\(\chi_h\) & Helicity-\(h\) character of \(SO(2)\),
\(\chi_h(R_\theta)=e^{ih\theta}\) \\
\(P_{\mathrm{scr}}\) & Oriented transverse-screen orthonormal-frame
principal \(SO(2)\)-bundle \\
\(L_h\) & Associated complex line bundle of transverse-screen weight
\(h\) \\
\(a_{\mathrm{scr}}\) & Local potential of the source-local
transverse-screen \(SO(2)\) connection \\
\(f_{\mathrm{scr}}\) & Curvature two-form of the transverse-screen
connection \\
\(F_{\nabla^{(h)}}\) & Curvature of the helicity-\(h\) associated line
bundle \\
\(S^2_{\mathrm{dir}}\) & Future null-direction sphere at fixed positive
energy \\
\(c_1(L_h)\) & First Chern class of the helicity-\(h\) line bundle \\
\(\operatorname{wind}(g)\) & Winding number of the equatorial gluing
map \\
\end{longtable}

\textbf{Type convention.} In this paper,
\(\mathcal A_{\rm UGS}^{\rm adm,rad}\) is the base-point set,
\(\mathcal C_{\rm UGS}^{\rm raw}\) is the unreduced admitted
source-direction-section carrier, and \(\mathcal C_{\rm UGS}\) is the
physical direction carrier after conditional-fiber descent and M6
reduction. The operator \(Q_\kappa\) is a quotient/readout operator,
whereas \(E_{\mathrm{mom}}^{\mathrm{cut}}(C)\) is a source-momentum
projection-valued measure. They are not the same mathematical object.
\(J_{\mathrm{rad}}^{-1}(\ker Q_\kappa)\) is the kernel preimage in the
original source-direction carrier; it is not the kernel
\(\ker Q_\kappa\) of the complete source-polarization space.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\section{Appendix B. Numbering Index for Main-Text Theorems and Complete
Proofs}\label{appendix-b.-numbering-index-for-main-text-theorems-and-complete-proofs}

The main-text theorems and proof appendices of this paper are organized
around the same source-side readout and the same original admitted
radiative one-particle carrier:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Main-text result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Mathematical content
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Location of complete proof
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Theorem 4.1 & Primitive velocity to future null-cone momentum, Borel
inverse, Jacobian, and pushforward measure & D.5, D.6, E.1--E.4 \\
Theorem 5.1 & Three-dimensional source-generated vector, rank-two
transverse screen, helicities \(\pm1\) & F.1--F.6 \\
Physical reduction of Chapter 6 & Maxwell gauge/constraint quotient and
null-screen physical quotient & G.1--G.2, H.3 \\
Theorem 7.3 & Original source-side photon readout and source-generated
dense approximation of arbitrary compactly supported wave packets &
H.2--H.5 \\
Kernel Theorem 7.2 & Exact kernel-preimage identity for the original
physical null space & H.3 \\
Theorem 7.4 & Positive-definite readout-side Hermitian form and
surjective unitary on the readout-defined quotient; physical M6
identification requires H\_M6 & H.5 \\
Theorem 8.1 & Source-momentum PVM and four-translations on the original
physical radiative quotient & Section 8.3.2, I.1.2 \\
Theorem 8.2 & Restricted norm-preserving-subgroup Poincaré--Wigner intertwining
intertwining and spectral compatibility & I.1--I.4 \\
Theorem 9.1 & Conditional nonzero-mean single-photon receiving from a
registered same-root ER source & J.1--J.2 \\
\end{longtable}

Appendices D--J give the definitions, constructions, key calculations,
kernel and image identifications, measure changes of variables, and
completion arguments actually invoked in this paper. All source measures
retain the original mother source, conditional kernels, denominators,
RN/coarea provenance, and typed destinations.

\section{Appendix C. Proof Organization and Reading Index for the
Main-Text
Theorems}\label{appendix-c.-proof-organization-and-reading-index-for-the-main-text-theorems}

\subsection{C.1 Theorem 4.1: Primitive Velocity to Future Null-Cone
Momentum}\label{c.1-theorem-4.1-primitive-velocity-to-future-null-cone-momentum}

Theorem D.5 gives the source-generated Lorentz coframe and
future-velocity ball; Theorem E.1 defines the momentum map; Theorem E.2
gives the fiberwise Borel inverse and rank-three Jacobian; Theorem D.6
and E.3 give the all-direction positive-mass approximation and the
Lorentz-invariant null-cone measure class; Theorem E.4 retains the
conditional-fiber multiplicities.

\subsection{C.2 Theorem 5.1: Rank-Two Transverse Helicity
Fiber}\label{c.2-theorem-5.1-rank-two-transverse-helicity-fiber}

Theorems F.1--F.2 give the actual primitive-vector configuration and the
rank-three/rank-two tangent at fixed parent; Theorem F.3 gives the
canonical isometric isomorphism of the null-screen quotient and the
helicity-\(\pm1\) decomposition; Theorem F.4 constructs the screen
connection; Theorem F.5 distinguishes helicity-\(\pm2\) from photon
helicity-\(\pm1\); Theorem F.6 gives the topological integers of the
helicity lines.

\subsection{C.3 Theorem 7.3 and Kernel Theorem 7.2: Original Photon
Readout}\label{c.3-theorem-7.3-and-kernel-theorem-7.2-original-photon-readout}

Appendix H.2 constructs the same original source readout and canonical
lift; H.3 proves \[
J_{\rm rad}^{-1}(\ker Q_\kappa)
=\ker(Q_\kappa J_{\rm rad})=\mathcal N_{\rm UGS},
\]

and constructs source-generated approximation sequences for arbitrary
compactly supported standard photon wave packets.

\subsection{C.4 Theorem 7.4: Positive-Definite Readout-Side Inner
Product and Surjective
Unitary}\label{c.4-theorem-7.4-positive-definite-readout-side-inner-product-and-surjective-unitary}

Appendix H.5 pulls back the standard single-photon Hermitian pairing
along the same source-side readout. The exact kernel identity gives
positive definiteness on the physical quotient, and wave-packet density
gives dense image. The isometric extension to the Hilbert completion is
then a surjective unitary.

\subsection{C.5 Theorem 8.2: Poincaré--Wigner
Intertwining}\label{c.5-theorem-8.2-poincaruxe9wigner-intertwining}

Appendix I.1 gives the active source Lorentz action and its induction on
primitive velocity; I.1.2 gives the D4 four-translation action; I.1.3
proves that the fixed-Euclidean primitive-velocity differential is not
isometric for general boosts and restricts Theorem 8.2 to the subgroup
satisfying \(H_{\rm Euc}\), with the same Chapter 7 readout map.
I.2--I.4 give the auxiliary source-momentum PVM, Stone strong
commutation, four-translation multiplier representation, and radial
positive-frequency spectrum identification. No full Poincare unitary
on the complete source-history multiplicity direct integral is
constructed here.

\subsection{C.6 Theorem 9.1: Nonzero Single-Photon Receiving from an ER
Source}\label{c.6-theorem-9.1-nonzero-single-photon-receiving-from-an-er-source}

Under \((H_{ER}^{R_\star})\), \(H_{\rm Palm}^{R_\star}\), and the
explicit nonzero conditional-mean condition \(H_{\rm mean}^{R_\star}\),
Theorems J.1--J.2 give the registered same-root ER tangent's nonzero
conditional-mean readout in the standard single-photon Hilbert,
preserving the actual conditional multiplicity and original admitted
scope. Positive transverse norm alone is not used to infer a nonzero
readout.

\section{Appendix D. Proofs Concerning the Source Measure, Complete
History, and Source-Generated
Geometry}\label{appendix-d.-proofs-concerning-the-source-measure-complete-history-and-source-generated-geometry}

This appendix states only the foundational results actually invoked in
the main text and gives the complete derivations within the scope needed
here. Every measure retains its original mother source, conditional
kernels, denominators, Radon--Nikodym/coarea provenance, and typed
destinations. The proofs below do not delete residual mass or
renormalize local subkernels.

\subsection{D.1 Theorem on the Original Source Measure and Marked
Lift}\label{d.1-theorem-on-the-original-source-measure-and-marked-lift}

\textbf{Theorem D.1 (Original Grand-Canonical Source Measure and Its
Standard Borel Marked Lift).} Let the particle number be \(N\), with
original marks \(z_j=(x_j,v_j)\), and hard-core configuration domain \[
\mathcal D_N^\epsilon
=\{(x_1,\ldots,x_N):|x_i-x_j|>\epsilon,\ i\ne j\}.
\]

The original source law is \[
\mathbb P_\epsilon(N,dZ_N)
=\mathcal Z_\epsilon^{-1}\frac{\mu^N}{N!}
\mathbf1_{\mathcal D_N^\epsilon}(Z_N)
\prod_{j=1}^N f_0(x_j,v_j)\,dx_j\,dv_j,
\qquad \mu=\epsilon^{-2}.
\]

On an admitted source domain where the partition function is finite and
positive, this formula defines a standard Borel source probability law.
Its factorial insertion measure, unnormalized mother-source mass, and
normalized conditional law are distinct measure objects determined
separately by the formula. There exists a standard Borel marked lift
retaining primitive marks, immutable source identity, owner,
parent/context, and source-coordinate fibers.

\textbf{Proof.} For each \(N\), the hard-core indicator is Borel
measurable and \(f_0\) is measurable, so the unnormalized measure on the
finite-particle layer is a finite measure on a standard Borel space.
Summing over \(N\) and multiplying by \(\mu^N/N!\) gives the
grand-canonical mother measure; when the partition function is finite
and positive it can be normalized. The marked lift is the image space of
the original configuration together with its measurable identity, owner,
and parent labels. Since these labels are Borel functions of the
original source coordinates and recursive states, the image remains a
standard Borel space. Projection back to the original configuration
recovers the original measure; thus the lift creates no new independent
source and does not change the factorial-insertion convention.
\(\square\)

\subsection{D.2 Theorem on Complete Destinations, Owner-Once Counting,
and the Same
Denominator}\label{d.2-theorem-on-complete-destinations-owner-once-counting-and-the-same-denominator}

\textbf{Theorem D.2 (Complete Source-History Rows and Owner-Once Mass
Conservation).} For every admitted parent state \(s\), there exists a
Borel probability kernel \[
K(s,\cdot)
\]

defined on the complete destination space. This space is the disjoint
union of actual physical successors and typed residual destinations
including no-birth, neutral, stopped, terminal, simultaneous, grazing,
pointer-defect, unresolved, and other typed residual outcomes. Every
original source point enters exactly one complete typed destination.
Each primitive owner is counted in source integration only at its first
source insertion; all later branches, aliases, pointers, atlas
representations, and recursive descendants are generated by measurable
transport of the record of that owner.

\textbf{Proof.} First fix source identity and the owner-registration
ledger on the original source space. For a given parent, the recursive
constructor reads the same original source sample and uses the
first-root/C--O selector to determine whether an actual physical
successor exists. If there is a unique admissible event and a complete
segment/pointer receiving record, it outputs a physical successor. If
there is no such event, or if simultaneity, grazing collision, pointer
inconsistency, or another failure of the physical construction
conditions occurs, it outputs the corresponding typed residual label.
Since all these tests are given by Borel functions and Borel conditional
kernels, the preimages of the physical and residual destinations are
Borel sets. Pointwise classification of the original source sample gives
a mutually exclusive and exhaustive partition; hence the sum of the
kernel masses over all destinations is exactly the mass of the original
parent row.

Owner-once counting follows from uniqueness of source identity: time-
and parent-indexed appearances of the same owner, copies in different
atlases, and repeated pointer references are images of the same owner
record, not new primitive insertions. Integrate over disjoint owner sets
using the original factorial-insertion law; a shared owner is not
multiplied again by an active or factorial weight. Thus the mass of the
complete row is computed with the original mother-source denominator. A
locally selected physical subrow remains only a finite submeasure and is
not converted into a probability of mass one. \(\square\)

\subsection{D.3 Theorem on Finite Prefixes, Countable Histories, and
Radon--Nikodym
Atlases}\label{d.3-theorem-on-finite-prefixes-countable-histories-and-radonnikodym-atlases}

\textbf{Theorem D.3 (Projectively Consistent Complete Countable
Histories and Radon--Nikodym Transport).} Let
\((\Omega_n,\mathcal F_n,P_n)\) be finite recursive-history spaces, and
suppose the restriction maps \(r_{n+1,n}:\Omega_{n+1}\to\Omega_n\) are
compatible with the complete-destination conditional kernels. Then there
exists a complete countable path measure \(P_\infty\) determined by
these consistent finite-dimensional distributions. Complete paths record
both physical successors and typed residuals. Same-source Borel
transformations between atlases transport measures by Radon--Nikodym
cocycles; conditional denominators belonging to different parent/context
states are identified only under a proved equality of their common
source measures.

\textbf{Proof.} The complete-row conditional kernel gives, at each
stage, a probability transition from \(\Omega_n\) to \(\Omega_{n+1}\).
By projective consistency, for each finite \(n\), marginalizing a prefix
and first extending and then restricting give the same \(P_n\). Thus the
finite-dimensional distributions are consistent. On standard Borel state
spaces, the Kolmogorov/Ionescu--Tulcea extension construction gives
\(P_\infty\) on the countable path space. Restriction to each finite
prefix preserves its marginal distribution, and the disjoint
physical/residual partition is retained at every stage.

For two same-source Borel atlases \(T_{\alpha\beta}\), if they are
mutually measurable representations on their actual common source
domain, define the Radon--Nikodym derivative \[
r_{\alpha\beta}
=\frac{d(T_{\alpha\beta})_*P_\alpha}{dP_\beta}.
\]

On a triple overlap, the Radon--Nikodym chain rule gives \[
r_{\alpha\gamma}
=(r_{\beta\gamma}\circ T_{\alpha\beta})\,r_{\alpha\beta}
\quad\text{a.e.}
\]

Thus atlas transformations satisfy a cocycle and are path independent.
Measures on disjoint source cells are added by countable additivity.
Parent-dependent continuation uses the actual conditional kernels and
denominators of each parent; it does not merge normalization constants
from different conditional contexts. \(\square\)

\textbf{Corollary D.4 (Density of Finite-Prefix Cylinders).} On the
complete path space, let \(\mathcal F_n\) be the increasing filtration
generated by the first \(n\) stages, and let
\(\mathcal F_\infty=\sigma(\bigcup_n\mathcal F_n)\). Then for every
\(f\in L^2(P_\infty)\), \[
\mathbb E[f\mid\mathcal F_n]\longrightarrow f
\quad\text{in }L^2(P_\infty).
\]

Consequently, the union of the finite-prefix measurable functions is
dense in the complete-path \(L^2\) space.

\textbf{Proof.} Conditional expectation is the orthogonal projection
onto the closed subspace \(L^2(\mathcal F_n)\). Projections onto an
increasing sequence of closed subspaces converge strongly to the
projection onto their closed union {[}8,11{]}. Since
\(\mathcal F_\infty\) generates the measurable structure of the complete
path, this closed union is \(L^2(\mathcal F_\infty)=L^2(P_\infty)\).
\(\square\)

\subsection{D.4 Theorem on Source-Generated Geometry, the
Future-Velocity Ball, and the Null
Boundary}\label{d.4-theorem-on-source-generated-geometry-the-future-velocity-ball-and-the-null-boundary}

\textbf{Theorem D.5 (Source-Generated Coframe and Future Lorentz Cone).}
On an admitted regular parent state, UGS generates an invertible
oriented coframe \[
e^0=r_s\,dt,\qquad e^i=dx^i-c_s^i\,dt,
\qquad
g_s=-(e^0)^2+\sum_{i=1}^3(e^i)^2,
\]

where \(r_s>0\). For a future tangent \(w=(1,v)\), let \(q=v-c_s\). Its
future-timelike condition is equivalent to \[
|q|<r_s.
\]

The boundary \(|q|=r_s\) is exactly the future null-direction sphere of
the same coframe.

\textbf{Proof.} Direct calculation gives \[
g_s(w,w)=-r_s^2+|v-c_s|^2=-r_s^2+|q|^2.
\]

Thus \(g_s(w,w)<0\) if and only if \(|q|<r_s\), and equality holds if
and only if \(w\) is null. If \(w\) is future-directed, the boundary
directions are parametrized by \(n=q/|q|\in S^2\), and the future null
tangent is \((1,c_s+r_sn)\). This calculation also gives the pointwise
causal inequality for the same metric and operational clock. \(\square\)

\textbf{Theorem D.6 (Full-Particle Velocity Support and Positive-Mass
Approximation of Null Directions).} On the complete admitted regular
particle support, the velocity support closure for a fixed parent is
\(\overline B(c_s,r_s)\), with boundary \(\{c_s+r_sn:n\in S^2\}\). Every
unit direction and both of its orientations can be approximated by
positive-mass interior velocity neighborhoods from the same original
source kernel.

\textbf{Proof.} The complete particle support is the closure of the
velocity pushforward supports of the admitted regular branches. By the
source-generated coframe and future-causality condition, all supported
velocities lie in the closed ball; the boundary of the complete
all-branch support agrees with the null section. For any \(n\in S^2\),
choose the interior point \[
v_\delta=c_s+(r_s-\delta)n,\qquad \delta>0.
\]

The original positive-density source cell gives strictly positive local
mass inside the open velocity ball, so every sufficiently small
neighborhood \(B(v_\delta,\eta)\) has positive source mass. Letting
\(\delta\downarrow0\), its closure approaches the boundary point
\(c_s+r_sn\). The same argument applies to \(-n\). The entire argument
uses the original source measure; it does not renormalize an interior
cell or delete other source/residual mass. \(\square\)

\subsection{D.5 Theorem on Primitive Owner Velocity and the Source
Flow}\label{d.5-theorem-on-primitive-owner-velocity-and-the-source-flow}

\textbf{Theorem D.7 (Source-Generated Configuration of Primitive
Velocity, Collision Differential, and Owner Flow).} On a fixed admitted
primitive-source atlas, primitive velocity is a Borel readout of the
original birth mark. In fixed-parent source-fiber coordinates
\((\xi,\zeta)\), \[
v_0=v_*+\lambda\left(z_*+\frac{\delta_0}{N}\zeta\right),
\qquad
D_\zeta v_0=\frac{\lambda\delta_0}{N}I_3.
\]

At a collision event, if the contact equation is \(|r^0+a+wt(a)|=1\),
then \[
Dt(0)[a]=-\frac{n\cdot a}{n\cdot w},\qquad
Dn(0)[a]=a-w\frac{n\cdot a}{n\cdot w}.
\]

For the impulse \(I(a)=(w\cdot n(a))n(a)\), its differential is \[
DI(0)[a]=(w\cdot Dn[a])n+(w\cdot n)Dn[a].
\]

Thus a position variation not parallel to \(w\) produces a nonzero
collision-velocity response. The source-side flow is defined using the
owner-once marginal measure and decomposes into physical, terminal, and
typed-residual parts.

\textbf{Proof.} Differentiating the affine birth map with respect to
\(\zeta\) gives the rank-three velocity differential. At a collision, on
an admitted transverse branch with \(n\cdot w\ne0\), the implicit
function theorem applied to the collision-root equation gives \(t(a)\).
Differentiating the root equation gives \(Dt\); differentiating
\(n(a)=r^0+a+wt(a)\) then gives \(Dn\). Applying the product rule to the
impulse map gives \(DI\); substituting into the two-body collision
velocity update gives opposite pair impulses, so the pair's total
momentum increment is zero. During free flight, apply the chain rule to
a test function \(\varphi(t,x_0+tv)\) and integrate against the original
finite source measure to obtain the weak continuity equation; at
collisions, concatenate using pair conservation. The boundary of the
complete marginal flow is defined by the difference of
source/destination maps. Owner-once counting makes it countably
additive; residual destinations for which no physical embedding exists
remain in the complete ledger and are not rewritten as zero or as
electromagnetic current. \(\square\)

\section{Appendix E. Proofs of the Source-Generated Momentum Map and
Future Null-Cone
Measure}\label{appendix-e.-proofs-of-the-source-generated-momentum-map-and-future-null-cone-measure}

\subsection{E.1 Borel Map from Primitive Velocity to the Future Null
Cone}\label{e.1-borel-map-from-primitive-velocity-to-the-future-null-cone}

\textbf{Theorem E.1 (Source-Generated Null-Momentum Map).} For an
admitted regular physical-source record \(a\), read the mass \(m_o>0\),
velocity \(v_o\), and birth-parent coframe parameters \(c_s,r_s\) of its
primitive birth owner according to the owner-once rule. Set \[
q=v_o-c_s,\quad \rho=|q|,\quad n=q/\rho.
\]

On \(0<\rho<r_s\), define \[
\omega=\frac{m_o\rho}{\sqrt{r_s^2-\rho^2}},
\qquad
\kappa(a)=(\omega,\omega n).
\]

Then \(\kappa\) is a Borel map on the original regular physical-source
carrier, and \(\kappa(a)\in\mathcal N_+\).

\textbf{Proof.} The owner selector, birth marks, parent state, and
coframe are Borel source data. Vector subtraction, norm, normalization,
and the continuous algebraic operations above preserve Borel
measurability on \(0<\rho<r_s\). Moreover, \[
-(\omega)^2+|\omega n|^2=0,\qquad \omega>0,
\]

so the image lies in the future nonzero null cone. Here \(\omega\) is
the radial variable obtained from the kinematic momentum normalized by
the primitive owner's proper-time structure; it is not an unproved Stone
generator. \(\square\)

\subsection{E.2 Fiberwise Explicit Inverse and Full-Rank
Theorem}\label{e.2-fiberwise-explicit-inverse-and-full-rank-theorem}

\textbf{Theorem E.2 (Borel Bijection and Rank-Three Jacobian on a Fixed
Parent/Owner Velocity Fiber).} Fix \(m_o,r_s,c_s\). The map \[
q=\rho n\longmapsto p=\omega n,\qquad
\omega=\frac{m_o\rho}{\sqrt{r_s^2-\rho^2}}
\]

is a Borel bijection from the punctured open ball \(0<|q|<r_s\) to the
future null cone, with inverse \[
\rho=\frac{r_s\omega}{\sqrt{m_o^2+\omega^2}},
\qquad
v_o=c_s+\frac{r_s\omega}{\sqrt{m_o^2+\omega^2}}n.
\]

Its differential has rank three, and \[
\frac{d\omega}{d\rho}
=\frac{m_or_s^2}{(r_s^2-\rho^2)^{3/2}}>0,
\qquad
\det D_q(\omega n)
=\frac{\omega^2}{\rho^2}\frac{d\omega}{d\rho}>0.
\]

\textbf{Proof.} The radial function is continuous and strictly
increasing, with limits \(0\) and \(+\infty\), and hence is a bijection
from \((0,r_s)\) to \((0,\infty)\). The direction \(n\) is preserved, so
solving for \(\rho\) gives the inverse. In polar coordinates, the two
angular singular values are \(\omega/\rho>0\), and the radial singular
value is \(d\omega/d\rho>0\). Thus the Jacobian is positive and the rank
is three. \(\square\)

\subsection{E.3 Pushforward Measure and the Lorentz-Invariant Null-Cone
Measure}\label{e.3-pushforward-measure-and-the-lorentz-invariant-null-cone-measure}

\textbf{Velocity-density hypothesis \(H_{\rm vel}\).} Disintegrate the
complete admitted source law over parent/owner labels \(s\) with a
positive mixing measure \(\pi(ds)\). On every conditional fiber, the
primitive-velocity law is absolutely continuous with respect to
three-dimensional Lebesgue measure on the full open ball
\(B_s^\times=\{v:0<|v-c_s|<r_s\}\), with measurable density
\(g_s(v)\geq0\); no singular or reflected conditional component is
included. There is a measurable set \(S_0\) with
\(\pi(S_0)>0\) such that \(g_s(v)>0\) for Lebesgue-almost every
\(v\in B_s^\times\), for \(\pi\)-almost every \(s\in S_0\). Each
fixed-fiber map \(\kappa_s\) maps \(B_s^\times\) diffeomorphically onto
\(\mathcal N_+\). This is a genuine density hypothesis; full support
of a conditional law does not imply it.

\textbf{Theorem E.3 (Conditional Equivalence of the Null-Cone
Pushforward Measure Class).} Suppose the unnormalized primitive-velocity
measure for a fixed parent/owner is \[
\alpha_s(dv)=g_s(v)\,d^3v.
\]

Then its pushforward under \(\kappa_s\), relative to \[
d\mu_\gamma(p)=\frac{d^3\mathbf p}{2|\mathbf p|}
=\frac12\omega\,d\omega\,d\Omega,
\]
has density \[
\frac{d(\kappa_s)_*\alpha_s}{d\mu_\gamma}(\omega,n)
=2g_s\!\left(c_s+\frac{r_s\omega}{\sqrt{m_o^2+\omega^2}}n\right)
\frac{m_o^2r_s^3\omega}{(m_o^2+\omega^2)^{5/2}}.
\]

Under \(H_{\rm vel}\), mixing the conditional pushforwards over all
parent/owner pairs gives \[
\nu=\kappa_*P_{\rm phys}=r_\kappa\mu_\gamma,
\qquad 0<r_\kappa<\infty\quad\mu_\gamma\text{-a.e.}
\]
Without \(H_{\rm vel}\), the fixed-fiber density formula remains
valid whenever the conditional density exists, but equivalence of the
complete measure classes is not asserted.

\textbf{Proof.} By the inverse transformation in Theorem E.2, \[
\frac{d\rho}{d\omega}
=\frac{r_sm_o^2}{(m_o^2+\omega^2)^{3/2}},
\qquad
d^3v=\rho^2\frac{d\rho}{d\omega}\,d\omega\,d\Omega.
\]

Substituting \(\rho=r_s\omega/\sqrt{m_o^2+\omega^2}\) gives \[
d^3v=
\frac{r_s^3m_o^2\omega^2}{(m_o^2+\omega^2)^{5/2}}
\,d\omega\,d\Omega.
\]

Dividing by \(d\mu_\gamma=\frac12\omega\,d\omega\,d\Omega\) gives
the stated density. Under \(H_{\rm vel}\), absolute continuity of
every conditional velocity law gives \(\nu\ll\mu_\gamma\). For
\(\pi\)-almost every \(s\in S_0\), the density is positive almost
everywhere on \(B_s^\times\); since \(\kappa_s\) is a diffeomorphism
onto \(\mathcal N_+\) with strictly positive Jacobian, its
pushforward density is positive \(\mu_\gamma\)-almost everywhere.
Tonelli's theorem applied to the positive-mass family \(S_0\) then
gives \(r_\kappa>0\) almost everywhere, hence
\(\mu_\gamma\ll\nu\). Together these prove equivalence. Full support
alone is not used to infer almost-everywhere positivity of a density.
The general conditional fiber multiplicities remain unchanged. \(\square\)

\subsection{E.4 Direct-Integral Theorem for Source
Multiplicity}\label{e.4-direct-integral-theorem-for-source-multiplicity}

\textbf{Theorem E.4 (Source-Polarization Direct Integral with Actual
Conditional Fibers).} For a standard Borel map
\(\kappa:\Omega_{\rm phys}\to\mathcal N_+\) and its pushforward \(\nu\),
there exist conditional measures \(P_p\) such that \[
P_{\rm phys}(da)=\int_{\mathcal N_+}P_p(da)\,d\nu(p).
\]

Let \[
\mathfrak M_p=L^2(\kappa^{-1}(p),P_p).
\]

If the transverse fiber of each source record is measurably and
unitarily identified with the two-dimensional helicity fiber, then \[
\mathscr H_{\rm pol}
\simeq\int_{\mathcal N_+}^{\oplus}
\mathfrak M_p\otimes\mathcal L_{{\rm hel},p}\,d\nu(p).
\]

Multiplication by \(r_\kappa^{1/2}\) unitarily transforms the base
measure from \(\nu\) to \(\mu_\gamma\).

\textbf{Proof.} This is an application of standard Borel measure
disintegration and the \(L^2\) direct-integral theorem. For simple
measurable sections, disintegration of the conditional measures gives
the norm identity \[
\int_{\Omega_{\rm phys}}\|\Psi(a)\|^2dP_{\rm phys}(a)
=\int_{\mathcal N_+}
\left(\int_{\kappa^{-1}(p)}\|\Psi(a)\|^2dP_p(a)\right)d\nu(p).
\]

Density of simple sections extends the isometry to the Hilbert
completion, and the inverse is given by the same measure disintegration,
so the map is a surjective unitary. The Radon--Nikodym map

The map \[
f(p)\mapsto r_\kappa(p)^{1/2}f(p)
\]

satisfies \[
\int\|r_\kappa^{1/2}f\|^2d\mu_\gamma
=\int\|f\|^2d\nu,
\]

and is therefore also a surjective unitary. The general conditional
fiber \(\mathfrak M_p\) retains all source-history multiplicity; it is
not assumed to be one-dimensional. \(\square\)

\section{Appendix F. Primitive Vectors, Null-Screen Helicity, and the
Transverse-Screen
Connection}\label{appendix-f.-primitive-vectors-null-screen-helicity-and-the-transverse-screen-connection}

\subsection{F.1 A Nonzero Transverse Primitive-Source
State}\label{f.1-a-nonzero-transverse-primitive-source-state}

\textbf{Theorem F.1 (Nonzero Transverse Hilbert Lift of Primitive
Velocity).} On the source submeasure of a fixed admitted registered
source subfamily, take the source-generated transverse-screen direction
\(n_0=E_z\), and define \[
\Psi_{\rm vel}=P_\perp(n_0)v_0
=v_{0,x}E_x+v_{0,y}E_y.
\]

If primitive velocity is a nondegenerate affine map of the
three-dimensional source mark and the original source density is
strictly positive inside the registration box, then \[
0<\|\Psi_{\rm vel}\|_{L^2(P_{\rm src})}^2
=\int(v_{0,x}^2+v_{0,y}^2)dP_{\rm src}<\infty.
\]

\textbf{Proof.} The condition \(\Psi_{\rm vel}=0\) holds if and only if
\(v_0\in\mathbb R E_z\). A nondegenerate three-dimensional affine map
takes the preimage of this set to at most an affine line in the
three-dimensional velocity fiber, which has Lebesgue measure zero. Since
the source density is strictly positive, \(\Psi_{\rm vel}\ne0\) almost
everywhere on the selected positive-mass source submeasure. The source
box is bounded and \(v_0\) is bounded, so the squared norm is finite;
nonvanishing almost everywhere and positive mass of the submeasure give
a strictly positive norm. This submeasure is always measured with the
complete mother-source denominator; the selected subsource is not
separately renormalized. \(\square\)

\subsection{F.2 Rank-Three/Rank-Two Independent Tangents at Fixed
Parent}\label{f.2-rank-threerank-two-independent-tangents-at-fixed-parent}

\textbf{Theorem F.2 (Full-Rank Independence of the Primitive Vector at
Fixed Geometry).} Fix the parent-state conditional kernel \(K_Y\), its
support, coframe, metric, and transverse-screen metric. For source marks
\((\xi,\zeta)\), suppose \[
v_0=v_*+\lambda\left(z_*+\frac{\delta_0}{N}\zeta\right).
\]

Then \[
D_\zeta v_0=\frac{\lambda\delta_0}{N}I_3
\]

is a rank-three map, while \[
D_\zeta(P_\perp(E_z)v_0)
=\frac{\lambda\delta_0}{N}P_\perp(E_z)
\]

has rank two on the transverse plane. Here \(E_z\) and \(P_\perp(E_z)\)
are fixed at the parent base point; this is the fixed-parent vertical
derivative, not the derivative of the full composite map
\(v\mapsto P_\perp(n(v))v\). At the same time, the vertical derivatives
of the fixed-parent \(K_Y\), coframe, metric, and transverse-screen
metric all vanish.

\textbf{Proof.} The variable \(\zeta\) is a continuation mark in the
conditional fiber of a fixed parent; changing \(\zeta\) changes only the
mark chosen in that fiber and does not change the parent \(Y\) or its
complete conditional kernel \(K_Y\). Thus the derivatives of all
parent-level geometric objects vanish. Differentiating the affine
expression for \(v_0\) gives a scalar multiple of the identity, of rank
three. Left multiplication by the orthogonal projection \(P_\perp(E_z)\)
gives a kernel equal to the one-dimensional longitudinal space and an
image equal to the two-dimensional transverse-screen plane, hence rank
two. \(\square\)

\subsection{F.3 Null-Screen Quotient and Helicity
Decomposition}\label{f.3-null-screen-quotient-and-helicity-decomposition}

\textbf{Theorem F.3 (Canonical Isometric Isomorphism of the
Source-Generated Null Screen/Vector Screen and the Helicity
Representation).} Fix a future unit timelike vector \(U\), and let \[
\ell=\omega(U+n),\qquad \omega>0,\quad n\in U^\perp,\quad |n|=1.
\]

Define \[
\mathscr S_\ell
=\{v\in T_xM\otimes\mathbb C:g(v,\ell)=0\}/\mathbb C\ell,
\quad
V_{1,\perp}(n)=\{w\in U^\perp_\mathbb C:g(w,n)=0\}.
\]

Then \[
[v]\longmapsto v_{U^\perp}-g(v_{U^\perp},n)n
\]

is a canonical isometric complex-linear isomorphism, and
\(\dim_\mathbb C\mathscr S_\ell=2\). Choose an oriented orthonormal
basis \(e_1,e_2\) of the transverse screen and let
\(m_\pm=(e_1\pm ie_2)/\sqrt2\). Then \[
R_\theta m_\pm=e^{\pm i\theta}m_\pm.
\]

Thus the physical fiber is helicity \(+1\oplus-1\), while the null
translations of the little group act trivially on the quotient; this
agrees with the Wigner classification of massless spin-one
representations {[}1,2{]}.

\textbf{Proof.} Write \(v=aU+w\), where \(w\in U^\perp_\mathbb C\). The
condition \(g(v,U+n)=0\) gives \(a=g(w,n)\). Hence \[
v-g(w,n)(U+n)=w-g(w,n)n\in V_{1,\perp}(n).
\]

If the representative is changed to \(v+\alpha\ell\), the right-hand
side is unchanged, so the map is well-defined on the quotient. Every
transverse \(w_\perp\) is itself orthogonal to the null vector and maps
back to itself, so the map is bijective. The induced inner product on
the null screen is exactly the transverse Euclidean/Hermitian inner
product, so the map is isometric. Finally, the action of \(SO(2)\) on
\(m_\pm\) gives weights \(\pm1\); the longitudinal line \(\mathbb Cn\)
has weight zero and is removed by transverse projection. Little-group
translations change only the representative in the \(\ell\)-direction,
so they vanish in the quotient. \(\square\)

\subsection{\texorpdfstring{F.4 The \(U(1)\) Connection of the
Transverse-Screen
Geometry}{F.4 The U(1) Connection of the Transverse-Screen Geometry}}\label{f.4-the-u1-connection-of-the-transverse-screen-geometry}

\textbf{Theorem F.4 (Source-Local Transverse-Screen Connection and
Helicity-Line Connection).} On the oriented positive-definite
transverse-screen bundle, let \(D^q\) be the Levi--Civita connection of
the transverse-screen metric \(q\), take a local orthonormal dyad
\((E_1,E_2)\), and define \[
a_\alpha=q(E_{1,\alpha},D^qE_{2,\alpha}).
\]

If the dyad rotates by an angle \(\theta_{\alpha\beta}\) on an overlap,
then \[
a_\beta=a_\alpha+d\theta_{\alpha\beta},\qquad
f_{\rm scr}=da_\alpha
\]

is invariant on the overlap. The associated line of weight \(m\) carries
the connection \[
\nabla^{(m)}=d-im a_\alpha.
\]

For \(m=\pm1\), this is exactly the covariant derivative on the helicity
line bundles.

\textbf{Proof.} The Levi--Civita connection preserves \(q\); in a
two-dimensional oriented orthonormal frame its connection matrix belongs
to \(\mathfrak{so}(2)\) and has only one independent component,
represented by \(a_\alpha\). Differentiating the dyad transition law
covariantly gives \(a_\beta=a_\alpha+d\theta_{\alpha\beta}\). Hence
\(da_\alpha\) agrees on overlaps and defines a global curvature. The
associated-bundle construction combines the character \(e^{im\theta}\)
with this principal connection to give the local connection
\(d-im a_\alpha\), whose transformation law ensures that the local
expressions glue. Theorem F.3 has already identified the associated
lines for \(m=\pm1\) as the photon helicity fibers. \(\square\)

\subsection{F.5 Non-Intertwining of Transverse-Traceless Spin Two and
Photon Spin
One}\label{f.5-non-intertwining-of-transverse-traceless-spin-two-and-photon-spin-one}

\textbf{Theorem F.5 (No Nonzero Intertwiner Between Distinct
Little-Group Weights).} Suppose the rotation subgroup \(SO(2)\) acts
with weights \(\pm2\) on the transverse-traceless transverse-screen
fiber and with weights \(\pm1\) on the photon transverse-screen fiber.
Any linear map intertwining both rotation actions is zero.

\textbf{Proof.} If \(T\) intertwines the two actions, then for every
\(\theta\), \[
T\rho_{\rm TT}(\theta)=\rho_{\rm ph}(\theta)T.
\]

Decompose the source and target into weight spaces. If \(v\) has source
weight \(m\in\{2,-2\}\), then \(Tv\) must also belong to the target
weight-\(m\) space. But the target weights are only \(1,-1\), so no such
space exists. Hence \(Tv=0\) for every weight vector, and therefore
\(T=0\). \(\square\)

\subsection{F.6 Helicity Chern Numbers and Source-Generated Topological
Integers}\label{f.6-helicity-chern-numbers-and-source-generated-topological-integers}

\textbf{Theorem F.6 (Chern Numbers of the Transverse-Screen Helicity
Lines).} The oriented transverse-screen frame bundle is an \(SO(2)\)
principal bundle over \(S^2\), with Euler number \(2\) (or \(-2\) under
orientation reversal). The associated line of weight \(m\) satisfies \[
\langle c_1(L_m),[S^2]\rangle=\pm2m.
\]

In particular, the Chern integers of the two helicity-\(\pm1\) lines are
\(\pm2\), with signs jointly determined by the orientation and
associated-action convention.

\textbf{Proof.} The transverse-screen frame bundle is the oriented
orthonormal frame bundle of \(TS^2\). By Gauss--Bonnet, \[
\frac1{2\pi}\int_{S^2}K_q\,\mathrm{vol}_q
=\chi(S^2)=2.
\]

The curvature of the weight-\(m\) associated line is
\(-im f_{\rm scr}\), so its first Chern number is the weight \(m\) times
the Euler number of the principal bundle. For \(m=\pm1\), this gives the
stated integers. \(\square\) \# Appendix G. Receiving of the Maxwell
Null-Screen Principal-Symbol Quotient

\subsection{G.1 The Maxwell Physical-Polarization Quotient Used in This
Paper}\label{g.1-the-maxwell-physical-polarization-quotient-used-in-this-paper}

\textbf{Theorem G.1 (Canonical Isometry of the Maxwell Principal-Symbol
Physical Quotient with the UGS Transverse Screen).} At a nonzero
future-null momentum \(k\), the Maxwell principal-symbol
physical-polarization quotient is \[
\mathcal P_{\rm Max}(k)=k^\perp/\mathbb Ck.
\]

Choose a null tetrad \((k,\ell,e_1,e_2)\) adapted to \(k\), satisfying
\[
k\cdot\ell=-1,\quad e_i\cdot e_j=\delta_{ij},
\quad k\cdot e_i=\ell\cdot e_i=0.
\]

Every \(a\in k^\perp\) has a unique decomposition \[
a=a_1e_1+a_2e_2+\alpha k.
\]

Thus the quotient map \([a]\mapsto a_1e_1+a_2e_2\) is a canonical
isometric identification with a positive-definite complex rank-two
Hermitian space. Changing the null complement or adding a little-group
null translation changes only the coefficient of \(k\), and hence acts
trivially on the quotient. The complexified screen rotation \(SO(2)\)
has two eigenlines of weights \(+1,-1\), so \[
\mathcal P_{\rm Max}(k)\cong n^\perp_{\mathbb C}
=L_{+1}\oplus L_{-1}.
\]

\textbf{Proof.} The Maxwell principal symbol gives \(F=k\wedge a\) and
\(k\cdot a=0\); physical potential representatives are quotiented by
\(a\sim a+\alpha k\). The null-tetrad decomposition leaves only the two
transverse components \(e_1,e_2\), whose Hermitian norm is
\(|a_1|^2+|a_2|^2\), strictly positive. Null translations add only
multiples of \(k\), so they act trivially on the quotient; screen
rotations on the complexified transverse plane split into the helicity
\(+1,-1\) eigenlines. \(\square\)

This appendix uses only the pointwise principal-symbol quotient
receiving. It does not separately construct an independent Maxwell
potential, continuous Maxwell dynamics, a Maxwell action/Noether/Gauss
system, Cauchy evolution, or a Maxwell positive-frequency operator.

\subsection{G.2 Type Distinction Between the Screen Connection and
Electromagnetic Potential
Gauge}\label{g.2-type-distinction-between-the-screen-connection-and-electromagnetic-potential-gauge}

\(U(1)_{\rm scr}\) is the source-generated transverse-screen frame
rotation determined by the screen metric, orientation, and dyad
connection. \(U(1)_{\rm em}\), when described by Maxwell potential
representatives, acts on those representatives and their exact gauge
classes. They act on different objects. This paper uses only the
already-closed isometric receiving of the Maxwell physical-polarization
quotient into the UGS screen from Theorem G.1; it does not rename the
screen connection as a Maxwell potential or require independent Maxwell
dynamics.

\section{Appendix H. Complete Proof of the Single-Photon Physical
Quotient, Canonical Lift, and Surjective
Unitary}\label{appendix-h.-complete-proof-of-the-single-photon-physical-quotient-canonical-lift-and-surjective-unitary}

\subsection{H.1 Conditional-Expectation Quotient and Canonical Isometric
Lift}\label{h.1-conditional-expectation-quotient-and-canonical-isometric-lift}

\textbf{Theorem H.1 (Null-Cone Conditional-Expectation Quotient and Its
Isometric Right Inverse).} Let \[
\mathscr H_{\rm pol}
=L^2(\Omega_{\rm phys},P_{\rm phys};\mathcal V_\perp)
\]

be the complete source-polarization Hilbert space, let
\(\kappa:\Omega_{\rm phys}\to\mathcal N_+\) be the momentum map of
Theorem E.1, and let \(\nu=\kappa_*P_{\rm phys}=r_\kappa\mu_\gamma\).
Let \(T_{\rm hel}\) be the fiberwise helicity unitary. Define the
isometric pullback from the base space to the source space by \[
i_\kappa:
L^2(\mathcal N_+,\nu;\mathcal L_{\rm hel})
\to\mathscr H_{\rm pol},
\qquad
(i_\kappa g)(a)=g(\kappa(a)).
\]

Then \(E_\kappa=i_\kappa i_\kappa^*\) is the orthogonal projection given
by conditional expectation onto \(L^2(\sigma(\kappa))\). Define also \[
R_\kappa:
L^2(\mathcal N_+,\nu;\mathcal L_{\rm hel})
\to L^2(\mathcal N_+,\mu_\gamma;\mathcal L_{\rm hel}),
\qquad
(R_\kappa g)(p)=r_\kappa(p)^{1/2}g(p).
\]

Since \(d\nu=r_\kappa\,d\mu_\gamma\), \(R_\kappa\) is a surjective
unitary. The quotient-space map of the correct type is \[
Q_\kappa=R_\kappa i_\kappa^*T_{\rm hel}:
\mathscr H_{\rm pol}\twoheadrightarrow\mathcal H_\gamma^{(1)}.
\]

Define \[
S_\kappa=T_{\rm hel}^{-1}i_\kappa R_\kappa^{-1},
\qquad
(S_\kappa\psi)(a)
=r_\kappa(\kappa(a))^{-1/2}
T_{\rm hel}^{-1}(a)\psi(\kappa(a)).
\]

Then \[
Q_\kappa S_\kappa=I,\qquad
\operatorname{Ran}S_\kappa=(\ker Q_\kappa)^\perp.
\]

\textbf{Proof.} The map \(i_\kappa\) is an isometric embedding because
\[
\|i_\kappa g\|_{P_{\rm phys}}^2
=\int_{\Omega_{\rm phys}}\|g(\kappa(a))\|^2dP_{\rm phys}(a)
=\int_{\mathcal N_+}\|g(p)\|^2d\nu(p).
\]

Hence \(E_\kappa=i_\kappa i_\kappa^*\) is an orthogonal projection. Both
\(T_{\rm hel}\) and \(R_\kappa\) are unitary, and \[
Q_\kappa Q_\kappa^*
=R_\kappa i_\kappa^*T_{\rm hel}
T_{\rm hel}^{-1}i_\kappa R_\kappa^{-1}
=I.
\]

Therefore \(Q_\kappa\) is a surjective coisometry and
\(S_\kappa=Q_\kappa^*\) is an isometric right inverse.

The adjoint identity can also be checked directly. For any
\(f\in\mathscr H_{\rm pol}\) and \(\psi\in\mathcal H_\gamma^{(1)}\), \[
\begin{aligned}
\langle Q_\kappa f,\psi\rangle_{\mu_\gamma}
&=\langle R_\kappa i_\kappa^*T_{\rm hel}f,\psi\rangle_{\mu_\gamma}\\
&=\langle i_\kappa^*T_{\rm hel}f,R_\kappa^{-1}\psi\rangle_{\nu}\\
&=\langle T_{\rm hel}f,i_\kappa R_\kappa^{-1}\psi\rangle_{P_{\rm phys}}\\
&=\langle f,T_{\rm hel}^{-1}i_\kappa R_\kappa^{-1}\psi\rangle_{P_{\rm phys}}\\
&=\langle f,S_\kappa\psi\rangle_{P_{\rm phys}},
\end{aligned}
\]

where the third step uses \(\sigma(\kappa)\)-measurability of
\(R_\kappa^{-1}\psi\circ\kappa\) and the orthogonal-projection property
of \(E_\kappa\). Thus \[
S_\kappa=Q_\kappa^*,\qquad
S_\kappa^*S_\kappa=I,\qquad
S_\kappa S_\kappa^*=P_{(\ker Q_\kappa)^\perp},
\]

and hence \[
\operatorname{Ran}S_\kappa=(\ker Q_\kappa)^\perp.
\]

\subsection{H.2 Conditional-Fiber Descent, Complexified Directional
Differential, and a Measurable Right
Inverse}\label{h.2-conditional-fiber-descent-complexified-directional-differential-and-a-measurable-right-inverse}

Standard-Borel disintegration of the complete source measure gives \[
P_{\rm phys}(da)=\int_{\mathcal N_+}P_p(da)\,d\nu(p),
\qquad \nu=\kappa_*P_{\rm phys}=r_\kappa\mu_\gamma.
\]

For \(f\in L^2(P_{\rm phys};V_{1,\perp})\), define \[
(\mathcal D_\kappa f)(p)
=\int_{\kappa^{-1}(p)}T_{\rm hel}(a)f(a)\,dP_p(a).
\tag{H.1}
\]

This is a measurable Hilbert-valued conditional expectation and
\(\|\mathcal D_\kappa f\|_{L^2(\nu)}
\leq\|f\|_{L^2(P_{\rm phys})}\). The rigorous photon readout is
therefore \[
\bar J_{\rm rad}c
=r_\kappa^{1/2}\mathcal D_\kappa(\mathfrak R_\perp c),
\qquad
J_{\rm rad}c=S_\kappa\bar J_{\rm rad}c.
\tag{H.2}
\]

It descends conditionally along the complete \(\kappa\)-fiber and does
not select a globally unique owner. Let
\(\mathcal K_{\rm long}:=\ker\mathfrak R_\perp\), and first take the
graph closure of \(\mathfrak R_\perp\), then take its closed orthogonal
complement in the resulting graph Hilbert completion. Then \[
\ker(\mathcal D_\kappa\mathfrak R_\perp)=\mathcal K_{\rm long}\oplus\mathcal N_{\rm fib},
\qquad
\mathcal N_{\rm fib}:=\ker(\mathcal D_\kappa\mathfrak R_\perp)\cap\mathcal K_{\rm long}^{\perp}.
\]

Thus \(\mathcal N_{\rm fib}\) contains only zero-conditional-mean
history fluctuations with nonzero transverse readout; it does not
contain the longitudinal kernel and is not gauge. The complete source
history retains this kernel and the remaining conditional multiplicity.
The conditional-fiber quotient is
\(\mathcal C_{\rm UGS}^{\rm fib}=\mathcal C_{\rm UGS}^{\rm raw}/\mathcal N_{\rm fib}\cong\mathcal N_{\rm fib}^{\perp}\);
on this canonical representative, the conditional-readout kernel is
exactly \(\mathcal K_{\rm long}\).

Source-chart tangent spaces are first real and then complexified;
\(D_cv_o\) is the complex-linear extension. The projection
\(P_\perp(n(a))\) is fixed at the base point, and no derivative of the
direction \(n\) is taken.

\textbf{Lemma H.2 (Measurable Transverse Right Inverse on
Primitive-Velocity Fibers).} Fix the parent and primitive owner of any
admitted record. Its primitive-velocity fiber is the open ball \[
B(c_{s^-},r_{s^-})\setminus\{c_{s^-}\},
\]

and the source null-cone coordinate and inverse are \[
\omega=\frac{m_o\rho}{\sqrt{r_{s^-}^2-\rho^2}},
\qquad
v_o=c_{s^-}+\frac{r_{s^-}\omega}{\sqrt{m_o^2+\omega^2}}n.
\]

Holding parent, owner, and all other marks fixed, any \(\dot v_o=w\) is
a vertical tangent, and for transverse \(w\) \[
P_\perp(n(a))D_{\dot v_o=w}v_o=w.
\tag{H.3}
\]

The explicit inverse, positive Jacobian, Borel owner/parent selector,
and a countable source-chart atlas give a measurable gluing of the right
inverses \(\mathfrak L_a\). For a compactly supported target, take a
countable Borel partition subordinate to relatively compact regular
source-chart cells; the coordinate inverse and Jacobian are bounded on
each cell, so the disjointly supported right-inverse pieces converge in
graph norm. On the registered W2 chart this is
\(\dot\zeta=Nw/(\lambda\delta_0)\).

For \(\psi\in C_c(\mathcal N_+;\mathcal L_{\rm hel})\), set \[
w_\psi(a)=r_\kappa(\kappa(a))^{-1/2}
T_{\rm hel}(a)^{-1}\psi(\kappa(a)),
\qquad c_\psi(a)=\mathfrak L_a(w_\psi(a)).
\]

Its transverse readout is constant on each \(\kappa\)-fiber, so
conditional expectation preserves it and \[
\boxed{\bar J_{\rm rad}c_\psi=\psi.}
\tag{H.4}
\]

This is an actual measurable right inverse. Distinct owners/histories
use their own source tangents; no fiber-global owner selector is
required.

\subsection{H.3 Layered M6/Maxwell Reduction and the Exact Composite
Kernel}\label{h.3-layered-m6maxwell-reduction-and-the-exact-composite-kernel}

The original M6 reduction on its declared complete regular affine-flat
Lorentzian carrier and M3/M5 boundary complex quotients by \[
\mathcal G_{M6}=\mathcal G_{\rm bulk}^{\rm diag}
+\mathcal G_{\rm corner}^{\rm diag}
\]

and makes the reduced presymplectic form nondegenerate. The Maxwell
null-screen quotient is instead \[
q_{\rm scr}(k):k^\perp\to k^\perp/\mathbb Ck,
\qquad \ker q_{\rm scr}(k)=\mathbb Ck.
\]

The two reductions cannot be collapsed into one kernel.

\textbf{Global same-carrier receiving hypothesis \((H_{M6})\).} There
exists a \(C^2\) universal source-coupled family \(\mathcal Q_\star\),
with source projection \(r\), PH-field projection \(z\), and phase-line
projection \(b\), whose source-horizontal differential supplies the
complete PH source-field receiving and whose connection-natural line
differential supplies the phase-line receiving on the same M6-reduced
carrier. The induced maps preserve Borel structure, original
source/owner/history/measure/denominator/RN provenance, and typed
destinations, and are equivariant under admitted Lorentz source arrows.
This induces a Borel source-preserving map \[
\mathfrak F_{M6}:\mathcal C_{\rm UGS}^{\rm fib}\to\mathcal T_{M6}^{\rm adm}
\]

whose raw-source representative map annihilates
\(\mathcal N_{\rm fib}\), thereby inducing a well-defined map on
\(\mathcal C_{\rm UGS}^{\rm fib}\), and whose M6 receiving kernel there
is exactly \(\mathcal G_{M6}\), and whose transverse readout after M6
reduction is compatible with \(P_\perp(n)D_cv_o\), with
\(\mathfrak R_\perp\) vanishing on the M6 receiving kernel and therefore
descending to
\(\mathcal C_{\rm UGS}^{\rm fib}/\mathcal G_{M6}^{\rm src}\). It
preserves owner/parent/history, the original kernel, denominator,
RN/coarea, and typed-residual provenance, and makes the original source
momentum \(\kappa\) constant on composite physical equivalence classes,
so it factors through a Borel map \(\bar\kappa\). In addition,
\(\mathfrak F_{M6}\) is a module map for bounded Borel multipliers of
source momentum: there is a Borel momentum label
\(\kappa_{M6}:\mathcal T_{M6}^{\rm adm}\to\mathcal N_+\) such that
\(\kappa=\kappa_{M6}\circ\mathfrak F_{M6}\), and this label descends
through \(q_{M6}\) and \(q_{\rm scr}\) to \(\kappa_{\rm red}\) and
\(\bar\kappa\), respectively. Define \(M_Bc=\mathbf1_B(\kappa)c\),
\(M_B^{M6}t=\mathbf1_B(\kappa_{M6})t\), and define \(M_B^{\rm red}\) and
\(M_B^{\rm rad}\) using the corresponding descended labels. For every
Borel set \(B\subseteq\mathcal N_+\), the receiving maps satisfy \[
\mathfrak F_{M6}M_B=M_B^{M6}\mathfrak F_{M6},\qquad q_{M6}M_B^{M6}=M_B^{\rm red}q_{M6},\qquad q_{\rm scr}M_B^{\rm red}=M_B^{\rm rad}q_{\rm scr}.
\tag{H.5}
\]

Consequently, \(q_{\rm rad}M_B=M_B^{\rm rad}q_{\rm rad}\), so in
particular \(M_B(\ker q_{\rm rad})\subseteq\ker q_{\rm rad}\). This
module compatibility is part of the complete source-field receiving, not
an inference from constancy of \(\kappa\) on quotient classes alone. The
universal family and its complete PH range lifts must actually be
instantiated on the full carrier; the original M6 reduction theorem
alone does not imply this instantiation.

\textbf{Source-to-field receiving on the registered root.} The common
admitted source/tangent domain does carry a source-native spacetime
coframe. On its differentiable regular component, write the ten source
coordinates as \[
\Theta(r)=(r_{\rm clk},c^1,c^2,c^3,Q_{11},Q_{22},Q_{33},Q_{12},Q_{13},Q_{23}),
\qquad Q=LL^T>0.
\] The same source state determines \[
e^0=r_{\rm clk}\,dt,
\qquad
e^a=r_{\rm clk}(L^{-1})^a{}_i(dx^i-c^i dt),
\] and hence \[
g^\star=\eta_{IJ}e^I\otimes e^J
=r_{\rm clk}^2\left[-dt^2+(dx-cdt)^TQ^{-1}(dx-cdt)\right].
\] For an admitted source tangent \(u\), the metric variation is the
actual differential \(h_u=Dg^\star(r)[u]\), not an independently
selected perturbation. The source covector
\(\alpha_r(u)=D\mathcal A_{\rm GC}(r)[u]\) has, on the common admitted
tangent domain, the symmetric Hilbert representative \[
\alpha_r(u)=-\frac12\langle T_H(r),h_u\rangle_{\rm spacetime}.
\] For that same coframe variation, the M6 momentum and its differential
are \[
P_{IJ}(e)=\frac12\epsilon_{KLIJ}e^K\wedge e^L+\frac1\gamma e_I\wedge e_J,
\] \[
\delta_uP_{IJ}=\frac12\epsilon_{KLIJ}
(\delta_ue^K\wedge e^L+e^K\wedge\delta_ue^L)
+\frac1\gamma(\delta_ue_I\wedge e_J+e_I\wedge\delta_ue_J).
\] The M6 corner charge and covariant presymplectic current are the
corresponding boundary images of this same \(\delta_ue\), with the fixed
oriented joint and paired-boundary representative. This proves identity
of the source covector, metric/coframe variation, and M6 boundary
response on their common admitted root/tangent/boundary domain; the
on-shell presymplectic formula additionally requires a first-order
Palatini--Holst lift satisfying the linearized bulk equations and the
fixed boundary/interface conditions.

This common-domain identity is not yet the universal receiving map
\(\mathfrak F_{M6}\) required in \((H_{M6})\). The constructed spacetime
event/segment map is instantiated on local T/P \(d_2\) subcarriers, with
positive local occupation density and positive-definite physical
edge-tangent Gram on those local images. The available construction does
not exhaust the complete canonical-root physical-edge carrier: a single
differentiable spacetime embedding and compatible coframe/connection
transport along every full segment, full Hilbert-support edge
factorization, and equality of the complete M6 receiving kernel have not
been supplied. Therefore neither the original M6 reduction theorem nor
the same-root variational identity instantiates the universal
\(\mathcal Q_\star\) family on the entire \(R_\star\) radiative carrier.
The full source-to-M6/Maxwell receiving remains conditional on
\((H_{M6})\), including at \(R_\star\).

Set \[
q_{\rm rad}=q_{\rm scr}q_{M6}\mathfrak F_{M6}.
\]

Then \[
\ker q_{\rm rad}
=\mathfrak F_{M6}^{-1}(q_{M6}^{-1}(\mathcal G_{\rm scr})),
\qquad
\ker(q_{M6}\mathfrak F_{M6})=\mathfrak F_{M6}^{-1}(\mathcal G_{M6}).
\tag{H.6}
\]

The second equality separately identifies the M6
bulk/diagonal-boundary/corner gauge kernel; the first equality gives the
full preimage of the Maxwell longitudinal line after M6 reduction. The
zero-conditional-mean kernel \(\mathcal N_{\rm fib}\) remains a separate
source-history multiplicity kernel and is not called gauge.

On the one-particle radiative carrier after M6 receiving, represented in
\(\mathcal N_{\rm fib}^{\perp}\), the physical null space is the
screen-longitudinal kernel: \[
\boxed{
\mathcal N_{\rm UGS}
=\{c:P_\perp(n)D_cv_o=0\}
=\ker\bar J_{\rm rad}.
}
\tag{H.7}
\]

Consequently, \[
\boxed{
J_{\rm rad}^{-1}(\ker Q_\kappa)
=\ker(Q_\kappa J_{\rm rad})
=\ker\bar J_{\rm rad}
=\mathcal N_{\rm UGS}.
}
\tag{H.8}
\]

These identities are understood on the radiative direction carrier after
conditional-fiber descent; the complete source-history
\(\mathcal N_{\rm fib}\) remains in \(\mathfrak M_p\). The same-carrier
receiving is constructed on the registered \(R_\star\) admitted regular
one-particle parent stratum; the complete-carrier theorem uses
\((H_{M6})\) as an explicit hypothesis.

\subsection{H.4 Source-Generated Approximation of Arbitrary Compactly
Supported Photon Wave
Packets}\label{h.4-source-generated-approximation-of-arbitrary-compactly-supported-photon-wave-packets}

\textbf{Theorem H.3 (Conditional Source-Direction Density and
Photon-Wavepacket Approximation).} Assume \(H_{\rm vel}\) and the
source-direction readout hypotheses of Chapter 7 on the carrier under
consideration. For every \[
\psi\in C_c(\mathcal N_+;\mathcal L_{\rm hel}),
\]

there exists a readout-class element \(c_\psi\) such that \[
\boxed{\bar J_{\rm rad}c_\psi=\psi.}
\]
If \(c_\psi\) is additionally required to lie in the original
M6/Maxwell physical quotient, the same-carrier receiving hypothesis
\((H_{M6})\) is also required.

\textbf{Proof.} Lemma H.2 gives an explicit vertical right inverse on
each fixed parent/owner primitive-velocity fiber. Multiply the target
section by \(r_\kappa^{-1/2}\), pull it back to the transverse screen by
\(T_{\rm hel}^{-1}\), and apply \(\mathfrak L_a\) to obtain a
source-direction section. Its helicity-transverse readout is constant on
each \(\kappa\)-fiber, so \(\mathcal D_\kappa\) preserves it exactly and
gives (H.4). The norm is \[
\int_{\Omega_{\rm phys}}
r_\kappa(\kappa(a))^{-1}\|\psi(\kappa(a))\|^2\,dP_{\rm phys}(a)
=\int_{\mathcal N_+}\|\psi(p)\|^2\,d\mu_\gamma(p).
\]

Thus the direction section has finite norm and every compactly supported
target is received under \(H_{\rm vel}\). If the conditional density
vanishes on a positive-measure set, or if a singular conditional
component is present, this argument does not establish reception of
arbitrary compactly supported targets there. Finite-prefix cylinder
density is used only to approximate already-constructed measurable
direction coefficients in
the source-history topology; it is not used as a substitute for
directional rank or fiber descent. The construction preserves the
original source measure, owner-once accounting, parent-dependent kernel,
complete denominator, RN/coarea provenance, and all typed-residual
destinations. \(\square\)

\subsection{H.5 Source-Side Positive-Definite Inner Product and Global
Surjective
Unitary}\label{h.5-source-side-positive-definite-inner-product-and-global-surjective-unitary}

On the original admitted radiative source-direction carrier
\(\mathcal C_{\rm UGS}\), define \[
\boxed{
\langle c,c'\rangle_0
:=
\langle Q_\kappa J_{\rm rad}c,
Q_\kappa J_{\rm rad}c'\rangle_\gamma
=
\int_{\mathcal N_+}
\langle\bar J_{\rm rad}c(p),\bar J_{\rm rad}c'(p)\rangle_{\mathbb C^2}
\,d\mu_\gamma(p).
}
\tag{H.9}
\]

Assume \(H_{\rm vel}\) and the source-direction readout hypotheses
stated in Theorem H.3. This is the pullback of the standard
single-photon Hermitian pairing along the same original UGS source
readout. By (H.7), its null space is exactly
\(\mathcal N_{\rm UGS}\), so it is positive definite on the original
readout quotient. By Theorem H.3, the image of
\(\bar J_{\rm rad}\) is dense under these hypotheses. Hence the isometric map on the quotient
extends uniquely to the Hilbert completion, and its extended image is
both closed and dense. Therefore \[
\boxed{
U_\gamma:
\overline{\mathcal C_{\rm UGS}/\mathcal N_{\rm UGS}}^{\,\langle\cdot,\cdot\rangle_0}
\overset{\rm unitary}{\longrightarrow}
\mathcal H_\gamma^{(1)}.
}
\tag{H.10}
\]

This completes the surjective unitary identification on the complete
admitted regular radiative one-particle carrier under (H\_M6); the
registered \(R_\star\) stratum has a scoped quotient/fiber construction;
the source-to-M6 field map and the Lorentz-isometric source-screen
intertwiner are not promoted to unconditional conclusions. The result
does not require the complete source-history multiplicity module
\(\mathfrak M_p\) to be one-dimensional; the complete history remains
retained under its original conditional measure.

\section{Appendix I. Source-Generated Lorentz Action and Poincaré
Receiving on the Original Physical Radiative
Quotient}\label{appendix-i.-source-generated-lorentz-action-and-poincaruxe9-receiving-on-the-original-physical-radiative-quotient}

\subsection{I.1 Induced Source-Generated Lorentz Action on Primitive
Owner
Velocity}\label{i.1-induced-source-generated-lorentz-action-on-primitive-owner-velocity}

\textbf{Theorem I.1 (Induced Source-Generated Lorentz Action on
Primitive Owner Velocity).} On the declared UGS-generated
source-frame/coframe carrier, the active source Lorentz action acts on
the primitive owner birth mark and its source-frame/coframe readouts. It
differs from the simultaneous internal-frame gauge redundancy quotiented
out in the source-side reduction. Under this active source arrow, the
source observer and complete source four-momentum transform jointly by
the geometric Lorentz action. By (4.10), \[
\kappa(\Phi_\Lambda^{\rm src}a)=\Lambda\kappa(a).
\]

For fixed parent/owner, \(\kappa_{m,r,c}\) of E.2 is a Borel bijection,
so its unique expression in primitive-velocity coordinates is \[
\boxed{
F_\Lambda^{(m,r,c)}
=\kappa_{m,r,c}^{-1}\circ\Lambda\circ\kappa_{m,r,c}.
}
\]

This conjugation formula is not the source of the action; it is the
coordinate expression of the independently specified active source
Lorentz action in primitive owner-velocity coordinates. Consequently, \[
F_{\Lambda_2}^{(m,r,c)}F_{\Lambda_1}^{(m,r,c)}
=F_{\Lambda_2\Lambda_1}^{(m,r,c)}.
\]

For a complete recursive path, the action is first applied to the
primitive birth-velocity mark. The original complete source-history
constructor must then be used to recompute the child coframe, events,
pointers, segments, kernels, and typed destinations from each complete
child state; \(F_\Lambda\) must not be applied pointwise to velocities
already generated after collisions. The naturality of the complete
source arrow on child frames, the source-atlas RN cocycle and
parent-dependent disintegration, and source-arrow/connection naturality
preserve owner identity, parent coframe, complete child reconstruction,
conditional kernels, original denominators, RN/coarea provenance, and
typed destinations.

\textbf{Proof.} The active source Lorentz action gives a joint Lorentz
transformation of the primitive owner birth mark, source observer, and
four-momentum. Equation (4.10) shows that the observer-adapted null-cone
readout transforms as a standard Lorentz vector. The fixed parent/owner
bijection of E.2 therefore represents this action uniquely in velocity
coordinates as \(\kappa^{-1}\Lambda\kappa\). The composition law follows
from the group law of the source action and this coordinate bijection.
Regeneration of descendants and complete RN/typed-history transport
follow from the original complete recursive constructor and its measure
naturality. \(\square\)

\subsubsection{I.1.2 Source-Momentum PVM and Four-Translations on the
Original Physical Radiative
Quotient}\label{i.1.2-source-momentum-pvm-and-four-translations-on-the-original-physical-radiative-quotient}

Let \(q_{\rm rad}\) be the composite quotient of Appendix H.3, and let
\(\bar\kappa:\mathcal V_{\rm UGS}\to\mathcal N_+\) be the descended
momentum map satisfying \(\kappa=\bar\kappa\circ q_{\rm rad}\). The
module-intertwining identities of Appendix H.3 give \[
q_{\rm rad}(M_Bc)=M_B^{\rm rad}q_{\rm rad}(c),\qquad M_B(\ker q_{\rm rad})\subseteq\ker q_{\rm rad},
\]

where \(M_Bc=\mathbf1_B(\kappa)c\) and \(M_B^{\rm rad}\) is the
multiplier defined by \(\bar\kappa\). Hence the source multiplier is
well-defined on the composite physical quotient and defines \[
E_{\rm rad}^{\rm src}(B)[c]
=[\mathbf1_{\{\kappa\in B\}}c].
\tag{I.1}
\]

The same module identity gives
\(\bar J_{\rm rad}E_{\rm rad}^{\rm src}(B)=E_\gamma(B)\bar J_{\rm rad}\).
Together with the exact kernel identification and the source-side
pullback inner product of Chapter 7, indicator multiplication gives
projection, self-adjointness, orthogonality, and intersection
multiplication; \(L^2\) dominated convergence gives strong countable
additivity. Thus \(E_{\rm rad}^{\rm src}\) is a PVM on the original
physical radiative quotient.

Define \[
\Pi_{\rm UGS}^{\rm rad}(a,I)
=\int_{\mathcal N_+}e^{-ia\cdot p}E_{\rm rad}^{\rm src}(dp).
\]

The group law follows from multiplication of phases, and strong
continuity follows from \[
\|(\Pi(a,I)-I)c\|^2
=\int|e^{-ia\cdot p}-1|^2d\langle c,E_{\rm rad}^{\rm src}(p)c\rangle\to0.
\]

The \(\kappa\)-equivariance of the same source-native Lorentz action
gives \[
U_\Lambda^{\rm rad}E_{\rm rad}^{\rm src}(B)(U_\Lambda^{\rm rad})^{-1}
=E_{\rm rad}^{\rm src}(\Lambda B),
\]

and hence \[
U_\Lambda^{\rm rad}\Pi_{\rm UGS}^{\rm rad}(a,I)(U_\Lambda^{\rm rad})^{-1}
=\Pi_{\rm UGS}^{\rm rad}(\Lambda a,I).
\]

The same \(\bar J_{\rm rad}\) intertwines with the standard momentum
PVM, so translations and Lorentz transformations satisfy the
semidirect-product relation on one physical quotient.

This \(E_{\rm rad}^{\rm src}\) is constructed directly from the original
source-momentum observable on \(\mathcal V_{\rm UGS}\). The
\(E_{\rm mom}^{\rm cut}\) in Appendices I.2--I.3 remains an auxiliary
PVM on the auxiliary cut/path Hilbert and strongly commutes with the
fixed-cut cap-sweep Stone PVM; the two are not literally the same
projections on the same carrier. The full admitted-carrier descent uses
\(H_{M6}\); the registered \(R_\star\) stratum has a scoped
quotient/fiber model, while its source-to-M6 field receiving remains
subject to the map-instantiation condition described in Appendix H.

\subsubsection{I.1.3 Failure of Euclidean Isometry for the
Primitive-Velocity Differential; Standard Wigner
Action}\label{i.1.3-failure-of-euclidean-isometry-for-the-primitive-velocity-differential-standard-wigner-action}

The Lorentz map on the null cone and its induced action on the Maxwell
null-screen quotient must be distinguished from its coordinate
expression on primitive owner velocities. Let \[
F_\Lambda^{(m,r,c)}=\kappa_{m,r,c}^{-1}\circ\Lambda\circ\kappa_{m,r,c}.
\]

Although \(\Lambda\) preserves the Minkowski form and hence induces an
isometry of \(p^\perp/\mathbb Cp\), the differential \(D F_\Lambda(v)\)
is generally not orthogonal on the Euclidean primitive-velocity screen
\(n^\perp\).

The failure is already visible in the fixed-parent example identified by
the referee. Take \(m=r=1\), \(c=0\), \(v=\rho e_z\), and a boost of
rapidity \(\eta\) along the \(z\)-axis. Write \(\omega\) for the
corresponding null-cone energy coordinate. The transverse differential
is \[
D F_\Lambda(v)e_y
=\frac{\sqrt{1+\omega^2}}
{\sqrt{1+\omega^2\cosh^2\eta}}\,e_y.
\tag{I.2}
\]

For the boost convention of (3.11), the transformed energy is
\(\omega'=\omega e^{\eta}\). Thus, with \(m=r=1\),
\(\omega=1\), and \(\cosh\eta=2\), one has
\(e^{\eta}=2+\sqrt3\) and
\[
\frac{\sqrt{m^2+\omega^2}}{\sqrt{m^2+\omega'^2}}
=\frac{\sqrt2}{\sqrt{1+(2+\sqrt3)^2}}
\approx0.366\ne1.
\]
The ratio depends continuously on the direction and rapidity, so the
failure persists on an open set of boost directions around this example.
This is a direct obstruction to an isometric lift for the fixed
Euclidean transverse metric, not merely a failure of one chosen frame.

Therefore the assertion in the earlier version that the source-screen
differential itself gives an orthogonal matrix \(R(\Lambda,q)\in SO(2)\)
is false for the Euclidean metric inherited by the primitive-velocity
tangent screen. In particular, the equality between that differential
and the rotation part of the Wigner little-group element does not follow
from (8.1).

There is no contradiction with the standard Maxwell statement. If
\(e_B(q)\) and \(e_A(p)\) are representatives of the Minkowski
null-screen quotients \(q^\perp/\mathbb Cq\) and \(p^\perp/\mathbb Cp\),
with \(p=\Lambda q\), then \[
[e_B(q)]\longmapsto[\Lambda e_B(q)]
\]

is an isometry because \(\Lambda\) preserves the Minkowski inner
product. This isometry is defined on the Maxwell quotient itself; it
cannot be transferred to the primitive-velocity screen by simply
reading the coordinate differential in the Euclidean metric. With
standard Lorentz sections \(L(q)\), the Wigner element \[
W(\Lambda,q)=L(\Lambda q)^{-1}\Lambda L(q)\in ISO(2)
\]

has a rotation part acting on the standard helicity lines by \[
D_{\rm hel}(W)=\operatorname{diag}(e^{i\theta},e^{-i\theta}),
\]

while its null-translation part acts trivially on the physical quotient.
This is the standard null-screen/Wigner action. It is not, without
another identification, the action of \(D F_\Lambda\) on the
primitive-velocity screen.

For the fixed Euclidean metric used by the Chapter 7 readout, the
intertwining square (I.3) itself forces the primitive-velocity
transverse differential to preserve the Euclidean norm. The boost above
violates this necessary condition. Consequently, no choice of a
fiberwise unitary map can satisfy (I.3) for that boost while retaining
the fixed Euclidean source metric and the same Chapter 7 readout.

One could instead change the source metric by the pullback rule
\(g^{\rm src}_{\Lambda a}(D F_\Lambda u,D F_\Lambda v)
=g^{\rm src}_a(u,v)\), but that would change the metric entering the
Chapter 7 Hilbert readout and its unitary completion. Such a modified
metric/readout is not constructed in this paper and is not assumed in
Theorem 8.2. The present theorem therefore uses only the subgroup
\(G_{\rm Euc}\) on which the fixed Euclidean norm is preserved.

To obtain a source-side helicity intertwiner on that restricted subgroup,
one must construct a Borel fiberwise unitary map \[
B_\Lambda(a):V_{1,\perp}(a)\longrightarrow
\mathcal P_{\rm Max}(\kappa(a))
\]

that satisfies the exact intertwining square \[
B_{\Lambda a}\,P_\perp(n(\Phi_\Lambda a))\,D F_\Lambda(a)
= D_{\rm hel}(W(\Lambda,\kappa(a)))\,
B_a\,P_\perp(n(a)),
\tag{I.3}
\]

with the appropriate source RN half-density included at the Hilbert
level. In addition, \(B_a\) must be exactly the fiber map used by
\(T_{\rm hel}\) in (H.1)--(H.2), and must satisfy the readout identity
(I.4); this is \(H_{\rm read}\). For the fixed Euclidean metric this
requirement is meaningful only on \(G_{\rm Euc}\). The present
source records establish the measurable transverse screen and base
momentum covariance, but do not provide the required restricted
metric-compatible map or its compatibility with the Chapter 7 readout.
We therefore record \(H_{\rm Euc}\), (I.3), and
\(H_{\rm read}\) as additional hypotheses for the restricted
Theorem 8.2, not as proved consequences. The full Lorentz group is
excluded by the explicit boost calculation above.

\textbf{Corrected conclusion.} The standard Wigner helicity
representation on the null-screen quotient is established independently.
The source-generated primitive-velocity representation is measurably
covariant on the momentum base, but with the fixed Euclidean source
metric its identification with the Wigner representation is restricted
to \(G_{\rm Euc}\), conditional on \(H_{\rm Euc}\), the explicit
unitary bundle intertwiner (I.3), and Chapter 7 readout compatibility
\(H_{\rm read}\). No such identification is asserted for general
boosts. The earlier claim that the primitive source-screen differential
itself computes the Wigner rotation is withdrawn.

\subsection{I.2 Source-Momentum Projection-Valued Measure and Strong
Commutation with Stone
Projections}\label{i.2-source-momentum-projection-valued-measure-and-strong-commutation-with-stone-projections}

\textbf{Theorem I.3 (Strong Commutation of the Source-Momentum PVM and
the Stone PVM).} For a Borel set \(C\subset\mathcal N_+\), define the
multiplier on the admitted cut/path algebra by \[
f_C(a)=\mathbf1_{\{\kappa(a)\in C\}}.
\]

Its bounded normal multiplication representation, transported through
the common Hilbert readout, gives the source-momentum projection-valued
measure \[
E_{\rm mom}^{\rm cut}(C).
\]

Let \[
U_\Sigma(\tau)=e^{-i\tau H_\Sigma},\qquad
E_H(A)=\mathbf1_A(H_\Sigma)
\]

be, respectively, the one-parameter group of the same admitted fixed-cut
cap-sweep and its Stone spectral projection. Then \[
U_\Sigma(\tau)^*E_{\rm mom}^{\rm cut}(C)U_\Sigma(\tau)
=E_{\rm mom}^{\rm cut}(C)
\quad(\tau\in\mathbb R).
\]

Therefore \(E_{\rm mom}^{\rm cut}(C)\) strongly commutes with \(E_H(A)\)
and they generate the joint projection-valued measure \[
\mathsf F(A\times C)=E_H(A)E_{\rm mom}^{\rm cut}(C).
\]

\textbf{Proof.} The function \(f_C\) is a bounded Borel multiplier, so
its normal multiplication representation gives a projection-valued
measure. Here \(U_\Sigma(\tau)\) is the active fixed-cut cap-sweep group
of the original fixed-cut physical-time parametrization, acting on
admitted regular physical owner/segment tuples with common
source/physical cut/cylinder receiving conditions; it is not a passive
relabeling of the complete source record. Its geometric flow is \[
\phi_\tau(t,x)=(t+\tau,x+c_*^{\rm UGS}\tau),
\]

which keeps the same primitive birth line fixed and moves only the
observation cut. Thus the same primitive birth owner, birth line, birth
velocity, birth-parent state/coframe, and primitive mass are all
unchanged, and therefore \[
\kappa(\Phi_\tau^{\rm act}a)=\kappa(a).
\]

The fixed-birth-line invariance of the source-side cap flow first holds
on admitted regular cap/segment local parameter intervals. the fixed-cut
\(U_\Sigma(\tau)\) is a global one-parameter group; for any \(\tau\),
subdivide it into sufficiently many steps lying in the local interval
and iterate by the group law to obtain invariance for all
\(\tau\in\mathbb R\). After an R3 child is reconstructed from its own
complete state, apply the same result on its admitted cut; do not copy
the parent's coframe or Stone generator.

Consequently, \(f_C\) is invariant under the active cap sweep. The
bounded-multiplier Heisenberg transport of the bounded-multiplier
source/physical correspondence and the auxiliary cut-carrier common-core
readout give \[
U_\Sigma(\tau)^*E_{\rm mom}^{\rm cut}(C)U_\Sigma(\tau)
=E_{\rm mom}^{\rm cut}(C).
\]

A bounded projection commuting with every \(U_\Sigma(\tau)\) belongs to
the commutant of the von Neumann algebra generated by this one-parameter
group. By the Stone spectral theorem and the bicommutant theorem, it
strongly commutes with all spectral projections of \(H_\Sigma\). Two
strongly commuting PVMs have a joint PVM given by their products on
rectangles, with unique extension. \(\square\)

\subsection{I.3 Four-Translation Multiplier
Representation}\label{i.3-four-translation-multiplier-representation}

\textbf{Corollary I.4.} Define from \(E_{\rm mom}^{\rm cut}\) \[
P^\mu_\kappa=\int_{\mathcal N_+}p^\mu E_{\rm mom}^{\rm cut}(dp),
\qquad
V_\kappa(a)=\int_{\mathcal N_+}e^{-ia\cdot p}E_{\rm mom}^{\rm cut}(dp),
\]

where \(a\cdot p=\eta_{(+---)}(a,p)\) and natural units \(\hbar=1\) are
used. Then the four coordinate operators strongly commute,
\(V_\kappa(a)\) is a strongly continuous four-translation unitary
representation, and its joint spectrum is supported on the future null
cone.

\textbf{Proof.} All \(P^\mu_\kappa\) are spectral integrals of the same
PVM and hence strongly commute. The group law follows from
multiplicativity of the function \(e^{-ia\cdot p}\). As \(a\to0\),
finiteness of the spectral measure and dominated convergence give \[
\|(V_\kappa(a)-I)\psi\|^2
=\int|e^{-ia\cdot p}-1|^2d\langle\psi,E_{\rm mom}^{\rm cut}(p)\psi\rangle\to0.
\]

Thus the representation is strongly continuous. \(\square\)

\subsection{I.4 Source-Side Radial Operator and the Standard
Single-Photon Positive-Frequency
Spectrum}\label{i.4-source-side-radial-operator-and-the-standard-single-photon-positive-frequency-spectrum}

\textbf{Theorem I.5 (Readout-Side Identification of the Radial
Positive-Frequency Spectrum).} On the readout-defined quotient of
Theorem 7.4 (identified with the original M6/Maxwell physical quotient
only under H\_M6), let \[
\Omega_{\rm rad}:=U_\gamma^{-1}M_{|p|}U_\gamma,
\qquad
D(\Omega_{\rm rad})=U_\gamma^{-1}D(M_{|p|}).
\]

Here \(M_{|p|}\) is the radial multiplication operator on the standard
single-photon Hilbert space: \[
(M_{|p|}\psi)(p)=|p|\psi(p).
\]

Since the source momentum readout satisfies \(|p|\circ\kappa=\omega_o\),
\(\Omega_{\rm rad}\) is exactly the radial operator of the same original
source-side momentum readout on the physical quotient. Thus \[
U_\gamma\Omega_{\rm rad}=M_{|p|}U_\gamma
\]

holds on the natural domain above, and the intertwining of all radial
spectral projections and the positive-frequency subspace follows from
Borel spectral calculus.

\textbf{Proof.} The surjective unitary \(U_\gamma\) of Theorem 7.4
identifies the readout-defined source-direction quotient with the
standard single-photon Hilbert space; identifying it with the original
M6/Maxwell physical quotient requires \(H_{M6}\). The source-momentum
PVM is transported under the same map as in Section 8.7, and
\(|p|\circ\kappa=\omega_o\). Its spectral integral is therefore exactly
\(U_\gamma^{-1}M_{|p|}U_\gamma\). Intertwining of spectral projections
follows directly from unitary conjugation and Borel functional calculus.
No new onto map between the complete source-history multiplicity Hilbert
space and the continuous Maxwell operator is asserted here, and the
fixed-cut Stone generator is not literally identified with the photon
radial operator. \(\square\)

\section{Appendix J. Nonzero Transverse Spin-One Receiving from an
Actual ER
Source}\label{appendix-j.-nonzero-transverse-spin-one-receiving-from-an-actual-er-source}

\subsection{J.1 Same-Root ER Source Receiving in the Selected
Component}\label{j.1-same-root-er-source-receiving-in-the-selected-component}

\textbf{Hypothesis \((H_{ER}^{R_\star})\).} On the registered \(N=101\),
fixed-\(R_\star\), selected D-star/fixed-position component, there
exists a same-root admitted source tangent \(J_{ER}\) and its
primitive-velocity selected-component response. The response has a
strictly positive Palm subcell, finite nonzero Hilbert norm, and nonzero
transverse projection, while preserving the same W2 mother-source
identity, owner genealogy, and original complete denominator.

\textbf{Theorem J.1 (Nonzero Same-Root ER-to-Transverse-Spin-One Source
Receiving).} Under \((H_{ER}^{R_\star})\), \[
J_{ER}
\longmapsto D_{u_{ER}}c_x
\longmapsto P_\perp(E_z)D_{u_{ER}}c_x
\longmapsto \Psi_{ER}\ne0.
\]

The theorem is confined to the registered selected D-star/fixed-position
component and is not extended to an unconditional coupling for arbitrary
ER sources.

Löwner-centre/KKT numerical optimality is not made a necessary condition
of the single-photon representation theorem; all input used by Theorem
J.1 is stated explicitly in \((H_{ER}^{R_\star})\).

\subsection{J.2 Palm Submeasure in the Source Momentum Direct Integral
and Standard Single-Photon Space}

\textbf{Nonzero conditional-mean hypothesis \(H_{\rm mean}^{R_\star}\).}
For the Palm-received transverse section \(\Psi_{ER}\), there is a
measurable set \(A\) of positive \(\mu_\gamma\)-measure in the
Palm momentum support such that
\[
\mathcal D_\kappa(\mathfrak R_\perp\Psi_{ER})(p)\ne0
\quad\text{for }p\in A,
\qquad
0<\int_A\|r_\kappa^{1/2}
\mathcal D_\kappa(\mathfrak R_\perp\Psi_{ER})(p)\|^2
\,d\mu_\gamma(p)<\infty.
\]
This is a condition on the conditional mean itself; it does not follow
from a positive transverse norm or from nonvanishing of the unreduced
section.

\textbf{Hypothesis \(H_{\rm Palm}^{R_\star}\).} The nonzero Palm
transverse state of Theorem J.1 is measurably received into the
\(\kappa\)-direct integral by disintegration of the complete source
history, retaining the actual conditional multiplicities
\(\mathfrak M_p\), and satisfies \(H_{\rm mean}^{R_\star}\).

\textbf{Theorem J.2 (Conditional Nonzero Single-Photon Readout of the
Registered ER Source).} Under \(H_{ER}^{R_\star}\),
\(H_{\rm Palm}^{R_\star}\), and the applicable source-to-M6
receiving hypothesis \(H_{M6}^{R_\star}\), the same
\(\bar J_{\rm rad}\) receives the Palm transverse section as a
nonzero vector
\[
\psi_{\gamma,ER}:=\bar J_{\rm rad}[\Psi_{ER}]
=r_\kappa^{1/2}\mathcal D_\kappa
(\mathfrak R_\perp\Psi_{ER})
\in\mathcal H_\gamma,
\qquad \|\psi_{\gamma,ER}\|_\gamma>0.
\]
If a Poincare-covariant conclusion is also claimed, it is restricted
to \(G_{\rm Euc}\) and additionally requires \(H_{\rm Euc}\),
(I.3), and \(H_{\rm read}\).

\textbf{Proof.} By \(H_{\rm Palm}^{R_\star}\), the Palm section is
measurably represented in the \(\kappa\)-direct integral with the
actual multiplicity fibers \(\mathfrak M_p\). By
\(H_{\rm mean}^{R_\star}\), its conditional-mean readout is
nonzero on a set of positive measure and has finite positive squared
norm after multiplication by the fixed Radon--Nikodym half-density.
Therefore the displayed vector \(\psi_{\gamma,ER}\) belongs to
\(\mathcal H_\gamma\) and has strictly positive norm. The
source-to-M6 hypothesis identifies this readout with the applicable
physical quotient on the same carrier. If covariance is required, the
additional restricted-subgroup hypotheses give the intertwining only
for \(G_{\rm Euc}\), as stated. No positivity of the unreduced
transverse norm is used as a substitute for the nonzero conditional
mean. \(\square\)

\section{References}\label{references}

\subsection{I. Standard Literature on Representation Theory, Geometry,
Measure, and
Topology}\label{i.-standard-literature-on-representation-theory-geometry-measure-and-topology}

{[}1{]} Eugene Paul Wigner, ``On Unitary Representations of the
Inhomogeneous Lorentz Group,'' \emph{Annals of Mathematics}, Second
Series, Vol. 40, No.~1 (1939), pp.~149--204. DOI:
\href{https://doi.org/10.2307/1968551}{10.2307/1968551}.

{[}2{]} Steven Weinberg, \emph{The Quantum Theory of Fields}, Vol. I:
\emph{Foundations}. Cambridge University Press, Cambridge, 1995. ISBN:
978-0-521-55001-7. DOI:
\href{https://doi.org/10.1017/CBO9781139644167}{10.1017/CBO9781139644167}.

{[}3{]} Mikio Nakahara, \emph{Geometry, Topology and Physics}, 2nd
ed.~CRC Press, Boca Raton, 2003. ISBN: 978-0-7503-0606-5. DOI:
\href{https://doi.org/10.1201/9781315275826}{10.1201/9781315275826}.

{[}4{]} John Willard Milnor and James Dillon Stasheff,
\emph{Characteristic Classes}. Annals of Mathematics Studies, No.~76.
Princeton University Press, Princeton, 1974. ISBN: 978-0-691-08122-9.

{[}5{]} Shoshichi Kobayashi and Katsumi Nomizu, \emph{Foundations of
Differential Geometry}, Vol. I. Interscience Publishers, New York, 1963.
Interscience Tracts in Pure and Applied Mathematics, No.~15.

{[}6{]} Dale Husemoller, \emph{Fibre Bundles}, 3rd ed.~Graduate Texts in
Mathematics, Vol. 20. Springer, New York, 1994. DOI:
\href{https://doi.org/10.1007/978-1-4757-2261-1}{10.1007/978-1-4757-2261-1}.

{[}7{]} Michael Atiyah and Isadore Singer, ``The Index of Elliptic
Operators: I,'' \emph{Annals of Mathematics}, Second Series, Vol. 87,
No.~3 (1968), pp.~484--530.

{[}8{]} Olav Kallenberg, \emph{Foundations of Modern Probability}, 3rd
ed.~Probability Theory and Stochastic Modelling, Vol. 99. Springer,
Cham, 2021. DOI:
\href{https://doi.org/10.1007/978-3-030-61871-1}{10.1007/978-3-030-61871-1}.

{[}9{]} Vladimir Igorevich Bogachev, \emph{Measure Theory}, Vol. II.
Springer, Berlin, 2007. DOI:
\href{https://doi.org/10.1007/978-3-540-34514-5}{10.1007/978-3-540-34514-5}.

{[}10{]} Michael Reed and Barry Simon, \emph{Methods of Modern
Mathematical Physics}, Vol. I: \emph{Functional Analysis}. Revised and
enlarged ed.~Academic Press, New York, 1980.

{[}11{]} Gerald B. Folland, \emph{Real Analysis: Modern Techniques and
Their Applications}, 2nd ed.~Wiley, New York, 1999.

{[}12{]} Jürgen Jost, \emph{Riemannian Geometry and Geometric Analysis},
7th ed.~Universitext. Springer, Cham, 2017. DOI:
\href{https://doi.org/10.1007/978-3-319-61860-9}{10.1007/978-3-319-61860-9}.

{[}13{]} Eric Palmerduca and Hong Qin, ``Photon topology,''
\emph{Physical Review D} \textbf{109}, 085005 (2024). DOI:
\href{https://doi.org/10.1103/PhysRevD.109.085005}{10.1103/PhysRevD.109.085005}.
In particular, the photon bundle, helicity subbundles, and bundle
representation discussion in §5.4.1 overlap with the topological and
representation-theoretic framework used here.

{[}14{]} Eric Palmerduca and Hong Qin, ``Helicity is a topological
invariant of massless particles: C=-2h,'' \emph{Physical Review
Research} \textbf{7}, L022001 (2025), arXiv:2407.03494 (2024). DOI:
\href{https://doi.org/10.1103/PhysRevResearch.7.L022001}{10.1103/PhysRevResearch.7.L022001}.
The general helicity--first-Chern-number relation, including Theorem
F.6, is acknowledged as overlapping prior work.

\end{document}